\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=29mm,right=29mm,top=26mm,bottom=27mm,headheight=14pt,headsep=9mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype}
\usepackage{enumitem,needspace,titlesec,fancyhdr,xcolor,etoolbox}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{linkink}{RGB}{31,66,92}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdftitle={Directional Gowers norms and their inverse problem},
  pdfsubject={Directional Gowers norms, periodic nilsequences and scalar cocycles},
  bookmarksnumbered=true,pdfdisplaydoctitle=true,pdfstartview=FitH}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\titleformat{\part}[display]{\normalfont\centering\Large}{\normalfont\small\scshape Part \thepart}{4pt}{}
\titlespacing*{\part}{0pt}{12pt}{14pt}
\titleformat{\section}{\normalfont\Large\bfseries}{\thesection.}{0.55em}{}
\titlespacing*{\section}{0pt}{2.5ex plus 1ex minus .2ex}{1.4ex}
\titleformat{\subsection}{\normalfont\large\bfseries}{\thesubsection.}{0.5em}{}
\titlespacing*{\subsection}{0pt}{2.2ex plus .6ex minus .2ex}{.85ex}
\makeatletter
\patchcmd{\l@part}{2.25em}{1.05em}{}{}
\renewcommand*\l@section{\@dottedtocline{1}{1.2em}{2.35em}}
\makeatother
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\dif}{\delta}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\manuscriptpart}[1]{\clearpage\part{#1}}

\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathscr A}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Map}{\operatorname{Map}}

\newcommand{\Prob}{\mathbb P}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Hs}{H_{\mathrm{simp}}}

\newcommand{\BB}{\mathcal B}\newcommand{\II}{\mathcal I}

\newcommand{\sat}{\operatorname{Sat}}

\newcommand{\CE}{\operatorname{CE}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\cu}{\smile}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\calB}{\mathcal B}
\newcommand{\calP}{\mathcal P}

\newcommand{\wed}{\bigwedge}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{An inverse theorem for the directional Gowers norm}{title-page}
\begin{center}
{\LARGE\bfseries An inverse theorem for the directional Gowers norm\par}
{\small \emph{communicated by James Leng}}
\end{center}
\begin{abstract}
Let $H_1, \dots, H_d$ be images of subgroups of $\mathbb{Z}^k$ within $[N]^d$. We prove an inverse theorem for the Gowers norm $\|\cdot\|_{H_1, H_2, \dots, H_d}$. To do so, we reduce the inverse theorem to uniform line arrangements
and integrate scalar cochains on the space of relations among the lines.
\end{abstract}

\section{AI use and methodology}
The proof was found by the contributor (James Leng) via Codex after 5.5 hours of thought. In this article, we shall describe in detail how it was found. Initially, the author asked codex to solve the inverse theorem for 4 generic directions in $\mathbb{Z}^3$, attaching an unpublished manuscript \cite{GLP}, and then prompting: \\\\
Prove that if $\|f\|{e_1, e_2 - e_1, e_3 - e_2, e_3} \ge \delta$, then there exist one-bounded functions $b_1, b_2, b_3, b_4: \mathbb{F}_p^2 \to \mathbb{C}$ and a nilsequence $\chi$ of dimension and complexity $O\delta(1)$ such that\\\\
$$|\mathbb{E}{x, y, z} f(x, y, z)b_1(y, z)b_2(x + y, z)b_3(x, y + z)b_4(x, y) \chi(x, y, z)| \gg\delta 1$$
After a bit of prompting, steering the model to generalize specific arguments within \cite{GLP} (and also attaching \cite{unitary}), the model was able to prove this case in 1.5 hours. The contributor then asked the model to generalize this inverse theorem. It managed to prove the general inverse theorem in 4 hours. I first asked it to prove certain special cases where $d = 4$ and $d = 5$. From these special cases, it learned how to prove the general case.

\section{The inverse problem}\label{ch:main}
Let $X$ be a finite abelian group. A function of the form $f(x)=e(P(x))$,
where $e(t)=\exp(2\pi i t)$ and $P$ is a polynomial of degree less than $k$,
has $U^k$-norm one. Indeed, on any $k$-dimensional additive cube the
alternating sum of the values of $P$ vanishes. Now require the $i$th edge
of the cube to lie in a subgroup $E_i$. A second way to obtain norm one
immediately presents itself. Take any circle-valued $f$ that is constant
on the cosets of $E_i$. Its values cancel in pairs along the $i$th edges,
however irregularly $f$ varies from coset to coset.

The two examples have a common extension. Suppose $T$ contains $m$ of the
prescribed directions. On each coset of $T$ choose a polynomial of degree
less than $m$, choosing the polynomials independently on different cosets.
The corresponding phase has directional norm one. To see this, hold fixed
the other $k-m$ edges. The large cube breaks up into $m$-cubes, each lying
in a single coset of $T$, and on each of these the alternating product is one.
The inverse problem asks how much of this description persists when the
norm is merely bounded below. Even when all the directions are equal,
ordinary polynomial phases have to give way to nilsequences in the
large-characteristic cyclic setting \cite{GTZ,M}.

Austin's thesis posed a related question about joinings of systems with
prescribed subgroup actions. His General Structural Conjecture predicts
that on suitable extensions the dependence between coordinates is
accounted for by pro-nilsystems along larger subgroups
\cite[Ch.~6, Conjecture~6.0.8, pp.~73--74]{AustinThesis}.
For directional norms, Mili\'cevi\'c conjectured the subgroup sums and
the degree $m-1$ on their cosets in fixed characteristic and unbounded
dimension. He also proposed nilsequences on cosets for a cyclic analogue
\cite[Conjecture~1.1 and the paragraph following it]{Milicevic}.

On integer boxes Leng proved the inverse theorem for a family that
combines distinct coordinate directions with one or more
copies of the whole space \cite[Theorem~1.12]{LengStructured}. For a
circle-valued function with $\ell$ coordinate directions and $q$
whole-space increments, his witness is a product of $\ell$ functions,
each omitting its respective coordinate, and a nilsequence of degree
at most $\ell+q-1$. He obtained
quasipolynomial bounds in $1/\delta$. Here we allow arbitrary fixed
lattice directions. The bounds are uniform as the side length of the
box or the prime tends to infinity.

\subsection{Directions and subgroup sums}
Write $L=(E_1,\ldots,E_k)$ and let $\mathcal C z=\bar z$. All averages on
finite sets carry probability measure. Our convention is
\begin{equation}\label{intro:cube}
 N_L(f)^{2^k}=
 \E_{x\in X,\ h_1\in E_1,\ldots,h_k\in E_k}
       \prod_{\omega\in\{0,1\}^k}\mathcal C^{|\omega|}
            f(x+\omega_1h_1+\cdots+\omega_kh_k).
\end{equation}
Taking all $E_i=X$ gives the usual Gowers uniformity average
\cite{Gowers}. The base point and all the increments are independent. This convention
keeps repeated directions distinct. Two copies of a line give two
independent increments along that line. Write $\mathcal F(L)$ for the
distinct sums of nonempty sublists and set
\[
        m_L(T)=\#\{i\in[k]:E_i\subseteq T\}.
\]
We occasionally call $T$ a \emph{flat}; its labels are all the indices
counted by $m_L(T)$. On $[N]^d=\{1,\ldots,N\}^d$ the right-hand side of
\eqref{intro:cube} is the sum over integral tuples with $h_i\in E_i$ and
all vertices in the box, divided by the number of such tuples. In this
case translations and increments are taken in $\Z^d$.

By a nilsequence on a finite vector space we mean $F(g(x)\Gamma)$,
where $g$ is a polynomial map from integer coordinates into a filtered
nilpotent Lie group and the orbit modulo $\Gamma$ is periodic in each
coordinate with period $p$. We give the conventions on complexity below.
A function is \emph{one-bounded} if its modulus is at most one.

% STATUS GENERAL
\begin{theorem}\label{main:general}
Fix positive integers $d,k,H$ and let $0<\delta\le1$. Let
$E_1,\ldots,E_k\le\Z^d$ be generated by vectors of sup norm at most $H$.
Take their reductions in $X=\F_p^d$, or the original groups in $X=[N]^d$.
There are constants $c=c(d,k,H,\delta)>0$ and $M=M(d,k,H,\delta)<\infty$
with the following property. If $f$ is one-bounded and $N_L(f)\ge\delta$,
there is a one-bounded function $W_T$ for each $T\in\mathcal F(L)$ such that
\begin{equation}\label{intro:correlation}
             \left|\E_{x\in X} f(x)\prod_{T\in\mathcal F(L)}W_T(x)\right|\ge c .
\end{equation}
On each coset of $T$ the restriction of $W_T$ agrees, wherever defined,
with a nilsequence of degree at most $m_L(T)-1$ and complexity at most
$M$. Its orbit and its observing function may depend on the coset.
\end{theorem}

The height here is the height of \emph{integral generators}. For instance
$a\Z$ and $\Z$ span the same rational line and can have arbitrarily
different index. At fixed $d,H$ the possible generators form a finite set.
Throughout, $d$ is fixed while $p$ or $N$ may grow. The compactness
arguments below give no explicit functions of $\delta$.

There is an equivalent recursive description. Give the sublist with label
set $J$ one factor of degree $|J|-1$ on each coset of
$T_J=\sum_{j\in J}E_j$, and repeat after omitting each label. If several
nodes of this recursion give the same subgroup, their factors multiply on
a product nilmanifold. For a fixed sum $T$ the largest possible $J$ is
$\{i:E_i\subseteq T\}$, whose cardinality is $m_L(T)$. Every proper sum
appears after some deletion. This proves the equality of the two classes of
products, up to a complexity increase depending only on $k$ and $M$.

\subsection{Three arrangements}
First consider independent directions, with $X=E_1\oplus\cdots\oplus E_k$.
In this case there is a short direct proof. Write the two endpoints on
each axis as $x_i,y_i$. They are all uniform and independent. Fixing
$y_1,\ldots,y_k$ in \eqref{intro:cube} leaves one root factor
$f(x_1,\ldots,x_k)$. Each of the other $2^k-1$ factors omits at least one
$x_i$. Assign it to the least omitted index. The product then has the form
$f(x)\prod_i b_i(x_1,\ldots,\widehat{x_i},\ldots,x_k)$, where
$|b_i|\le1$. Averaging over the frozen endpoints shows that some choice
has correlation at least $\delta^{2^k}$. This elementary operation will
reappear whenever the directions inside a proper flat are independent.

Now take four lines in $\F_p^3$. Austin singled out this same arrangement,
four lines in rank three with every triple independent, in his discussion
of joinings \cite[pp.~75--76]{AustinThesis}.
\begin{corollary}\label{main:four}
For a one-bounded $f$ with $N_{e_1,e_2-e_1,e_3-e_2,e_3}(f)\ge\delta$,
there are one-bounded $b_1,\ldots,b_4:\F_p^2\to\C$ and a one-bounded
periodic nilsequence $\chi$ of degree at most three and complexity
$O_\delta(1)$ such that
\[
 \left|\E_{x,y,z} f(x,y,z)b_1(y,z)b_2(x+y,z)b_3(x,y+z)b_4(x,y)
                    \chi(x,y,z)\right|\gg_\delta 1 .
\]
\end{corollary}
\begin{proof}[Deduction from the general assertion]
The first three vectors sum to the fourth, and each triple is a basis.
For a single line the factor has degree zero on each coset, so it is an
arbitrary function on the quotient. Quotient maps for the four lines are
$(x,y,z)\mapsto (y,z),(x+y,z),(x,y+z),(x,y)$, respectively. The only
other proper sums are planes spanned by two lines. On an affine copy of
such a plane the factor has degree at most one. It is a Lipschitz
function of an affine torus homomorphism. Uniform trigonometric
approximation expresses it, to any fixed accuracy, as a bounded sum of
characters in the two line coordinates. Each character is a product of
a function of the first coordinate and a function of the second.
The lengths and coefficients are bounded uniformly over the parallel
planes. Extend the two one-variable factors plane by plane to functions
on $X$ invariant in the other line, absorbing each coefficient in one
factor. Multiply the six approximations, choose the error smaller than
half the correlation in \eqref{intro:correlation}, and select one term
by the triangle inequality. Only the full-space factor remains, of degree
at most $4-1=3$.
\end{proof}
The next circuit, in $\F_p^4$, has vectors
$e_1,e_2-e_1,e_3-e_2,e_4-e_3,e_4$. The same argument uses the
corner-completion lemma below on independent triples in a proper flat.
It gives five line-invariant functions and one global factor of degree
at most four, subject to the general assertion.

Finally let $D=\langle(1,1)\rangle$ and $L=(\langle e_1\rangle,
\langle e_2\rangle,D,D)$ in $\F_p^2$. Besides the full-space factor
there is now a degree-one factor on each coset of $D$. In coordinates
$s=x-y$, $t=y$, a character of that coset is $e_p(\lambda(s)t)$,
where $e_p(u)=\exp(2\pi i u/p)$. Expanding a torus observation and
selecting one term allows this factor to be written
$a(s)e_p(\lambda(s)t)$. There is no regularity assumption on $\lambda$.
The example $f(x,y)=e_p(xy)$ with just the two equal directions
$\langle e_1\rangle,\langle e_1\rangle$ explains the need for this
freedom. On row $y$ its frequency in $x$ is $y$, so its directional norm
is one. For each fixed linear character $e_p(ax+by)$, a factor depending
only on $y$ can yield correlation at most $1/p$, by orthogonality in $x$.
A fixed bounded-complexity global degree-one observation has the same
obstruction: approximate its Lipschitz function uniformly by a bounded
trigonometric sum, then apply the character calculation term by term.

\subsection{Two arbitrary directions}
The two-direction problem admits an elementary solution even when the
two subgroups intersect. It shows exactly how a frequency can depend
on the coset of the full sum. The argument also gives a quantitative
case of the conjectured general principle.

\begin{proposition}\label{intro:two}
Let $E,F$ be subspaces of a finite vector space $X$ over $\F_p$,
and put $S=E+F$. Every one-bounded $f$ admits one-bounded functions
$a$ on $X/E$, $b$ on $X/F$, and a phase $\chi$ which on each coset of
$S$ is an affine character, such that
\[
 \left|\E_{x\in X}f(x)a(x+E)b(x+F)\chi(x)\right|
                      \ge N_{E,F}(f)^8 .
\]
\end{proposition}
\begin{proof}
First work on one coset identified with $S$. Choose complements
$E=U\oplus H$ and $F=V\oplus H$ to $H=E\cap F$. Thus $S=U\oplus V\oplus H$,
and we may write its coordinates as $(u,v,t)$. For $\xi\in\widehat H$ put
\[
    A_\xi(u,v)=\E_{t\in H}f(u,v,t)\overline{\xi(t)},\qquad
    w_\xi=\E_{u,v}|A_\xi(u,v)|^2 .
\]
Parseval gives $\sum_\xi w_\xi\le1$. In the four terms of the square
in \eqref{intro:cube} the $H$-coordinates are $t,t+h,t+h',t+h+h'$.
Fourier expansion in these three independent $H$ variables forces the
four frequencies to agree. We obtain
\[
 N_{E,F}(f)^4=\sum_\xi B_\xi,\qquad
 B_\xi=\E_{v,v'}\left|\E_u A_\xi(u,v)\overline{A_\xi(u,v')}\right|^2 .
\]
Cauchy--Schwarz in $u$ gives $B_\xi\le w_\xi^2$. Hence
\[
 \sum_\xi B_\xi\le(\max_\xi B_\xi)^{1/2}\sum_\xi w_\xi,
 \qquad \max_\xi B_\xi\ge N_{E,F}(f)^8 .
\]
Choose a maximizing $\xi$. Expand the square defining $B_\xi$. For
fixed $u',v'$ the other three factors multiplying $A_\xi(u,v)$ are
$\overline{A_\xi(u',v)}$, $\overline{A_\xi(u,v')}$ and
$A_\xi(u',v')$. They have modulus at most one and together form a
product of a function of $u$ and a function of $v$. Some choice of
$u',v'$ gives correlation at least $B_\xi$. Restoring the Fourier
coefficient gives the phase $\overline{\xi(t)}$, an affine character
on the original coset.

Perform this construction independently on cosets $C$ of $S$, multiplying
one of the factors by a scalar to make each correlation nonnegative.
An $E$-coset and an $F$-coset each lie in a unique $S$-coset, so all
choices give single functions $a$ and $b$. The global fourth moment is
the mean of the local fourth moments. Jensen's inequality now gives
$\E_C N_{E,F}(f|_C)^8\ge N_{E,F}(f)^8$, as required.
\end{proof}

\subsection{How to read the argument}
Green's Problem~55 asks for an inverse theorem for the horizontal,
vertical and diagonal directions on two copies of an abelian group
\cite{GreenProblems}. Peluse posed the finite-field version in connection
with axis-parallel squares \cite[Problem~4.5 in the preprint]{PeluseSurvey}.
Changing the sign of one coordinate exchanges the
diagonal and antidiagonal formulations. Green, Leng and Peluse use
spectral projections on the fibres over $\F_p^n$ to produce a
matrix-valued function whose
translated products admit low-skew-rank approximations
\cite[\S\S3--5, Theorem~5.9]{GLP}. They use the cocycle identity for
these products to obtain an additive combinatorics problem in a
semidirect product \cite[\S\S6--8, Proposition~7.2]{GLP}.
The translated-frame construction
of \cite{unitary} is used in Section~\ref{ch:frame}. Here the spaces in
which translated products are to be approximated are generated by dual
functions for lists with one direction omitted. The distinction matters
even for the four-line circuit. After quotienting by one line, the three
others form a dependent triple on a plane. After quotienting by two,
the remaining test is the ordinary $U^3$ on a line. Ordinary Fourier
analysis alone would miss this second test.

There are two inductions. The first is on the number of directions.
Sections~\ref{ch:lines}--\ref{ch:arr} reduce a list at a given length
to uniform arrangements, those for which any $r$ lines form a basis of
their $r$-dimensional span. Sections~\ref{ch:law} and~\ref{ch:cover}
explain how estimates for shorter lists control functions on the proper
quotients. The remaining obstruction lives on a group that can be written
down before any analysis is done. It is
\[
             \ker\!\left(\bigoplus_{i=1}^k E_i
                             \xrightarrow{\ \mathrm{sum}\ }\sum_i E_i\right).
\]
For four lines forming a circuit this is one-dimensional: in the stated
coordinates it consists of the multiples of $(1,1,1,-1)$ in the space
of scalar coefficients. For a uniform list of $k$ lines of rank $r$ the
same kernel has dimension $k-r$. The second induction, in
Sections~\ref{ch:symbols}--\ref{ch:stabilizer}, is on the degree of a
cochain on this relation space. It treats the integration problem that
arises when two descriptions on the coordinate cover differ by an
element of the kernel.

\paragraph{Structured extensions and joinings.}
The passage from a finitary inverse theorem to a structure theorem
for Host's directional seminorms \cite{Host} was carried out by Leng
for the coordinate and whole-space family. In two dimensions, his
paper on cubic measures treats the horizontal, vertical and whole-plane
increments. Its finitary witness has the form $b(x)c(y)\chi(x,y)$
with $\chi$ a bilinear nilsequence. The associated Host--Kra factor
admits an extension generated by the two invariant factors and an
inverse limit of bilinear two-step nilsystems
\cite[Theorems~3 and~4]{LengCubic}. In the general coordinate and
whole-space family, Leng transfers the finitary theorem to an ergodic
extension of the Host--Kra factor, generated by the coordinate-invariant
factors and a pro-nilfactor of step at most $\ell+q-1$. His proof uses
the Furstenberg correspondence principle, and the resulting structure
theorem gives the generalized nilsequence and null-sequence decomposition
for multiple correlations \cite[Theorems~1.6, 1.9 and~1.12, \S9]{LengStructured}.

One can see the connection with Austin's conjecture in a finite
translation example. Let $G$ be a finite vector space, $\Gamma_i$ a
subspace, and $f_i$ a one-bounded function on $G/\Gamma_i$ for
$1\le i\le r$. Consider the average of $\prod_i f_i(x+\Gamma_i)$ over
$x\in G$. To test its $i$th factor, apply Cauchy--Schwarz successively
along the $\Gamma_j$ with $j\ne i$. Each step removes one invariant
factor, bounding the average in absolute value by the directional norm
of $f_i$ on $G/\Gamma_i$ with increments in
$(\Gamma_i+\Gamma_j)/\Gamma_i$. If the original four subgroups are the
four lines of Corollary~\ref{main:four}, this test has three directions
on a plane and hence a global term of degree two. The cubic term in the
corollary arises upon testing a function on the original three-dimensional
space against all four directions. Austin's conjecture concerns arbitrary
joinings of suitably sated systems. In its partially invariant case it
asks for relative independence over joins of factors that are
$\Gamma_i$-invariant and pro-nil under specified larger subgroups
\cite[Ch.~6]{AustinThesis}.

Austin also studied exact partial difference equations on compact
abelian groups and their decomposition relative to systems with
directions omitted \cite{AustinI,AustinII}. Concatenation combines
information from different subgroups \cite{TZ}. Kravitz, Kuca and Leng
give a quantitative form for polynomial box norms and apply it to
counting multidimensional polynomial progressions \cite{KKL}. When all
directions equal the ambient space the ordinary inverse theorem applies
\cite{GTZ,CGS}. For the interval norm, Leng, Sah and Sawhney obtained
quasipolynomial bounds \cite{LSS}. The nilspace approach to ordinary
uniformity norms on compact groups is developed in \cite{CSreg}.

There is also a finite-field inverse theorem of Mili\'cevi\'c for the
list $U_1,\ldots,U_m,G,\ldots,G$ when $G=\bigoplus_i U_i$. If there
are $l<p$ whole-space entries, the structured term is a polynomial
phase of degree at most $m+l-1$ times functions omitting one coordinate.
His correlation estimate is quantitative and may depend on $p$;
the spaces $U_i$ can have unbounded dimension \cite{Milicevic}.
This is an instance in which the two kinds of obstruction in our
formulation have already been identified. For the three-direction
problem, Wrigley's preprint \cite{Wrigley} also discusses separating
a finite-dimensional spectral space into scalar phases.

\paragraph{Assembly of the deductions.}
We work first over growing primes. Theorem~\ref{lines-line:red} reduces
subspaces to lines, and Theorem~\ref{arr-main} reduces line arrangements
to uniform ones. Spanning independent lists were treated directly above.
If a uniform list has rank one, all its directions coincide; on each coset
we apply the ordinary periodic inverse theorem. In the remaining ranks
$2\le r<k$, assume the desired assertion at smaller lengths and apply
Theorem~\ref{cover-crit}. The scalar inputs it asks for are precisely
Theorem~\ref{scalar-main} and its consequence at stabilizers,
Theorem~\ref{stabilizer-main}. In particular the proof of the scalar
assertion must be independent of the current directional inverse assertion.
The two inductions meet here. Summing over cosets, with phases aligned,
or applying the deduction separately on them gives the version in the full
ambient space. Finally Proposition~\ref{boxes-prop:box} gives the integer
box statement, retaining the indices of the original subgroups.

We specify the ordinary inverse theorem used here and later in the
arity-two calculation. If $A$ has bounded rank, $|v|\le1$, and
$\|v\|_{U^{s+1}(A)}\ge\epsilon$, then $v$ correlates, by an amount
bounded below in terms of $s,\epsilon$ and the rank, with a Lipschitz
observation of a morphism from $A$ to a degree-$s$ filtered nilmanifold
from a finite list \cite[Theorem 5.1]{CGS}. We use this with $A=\F_p^t$.
Jamneshan and Tao formulated the general nilmanifold conjecture in their
study of the ordinary $U^3$ norm \cite{JT}. For comparison, the subsequent work \cite{CGSall} treats ordinary norms
on arbitrary compact abelian groups.

Here is why the morphism formulation suffices for our convention.
Compose the morphism with $\Z^t\to A$. A morphism from $\Z^t$ into
$G/\Gamma$ lifts to a polynomial map to $G$. In degree one this says
that a homomorphism on a free abelian domain lifts through a torus
cover, after fixing the constant term. In degree $s$ first quotient
by the last central filtration group $G_s$ and apply induction.
Lift the Taylor coefficients of the quotient polynomial into the
corresponding $G_j$. Their ordered product with multi-index binomial
exponents is a polynomial lift of that quotient orbit. The difference
between its coset orbit and the prescribed morphism is now a function
with values in $T_s=G_s/(\Gamma\cap G_s)$. In a degree-$s$ nilspace
extension, differences between two cubes above the same cube are
exactly the degree-$s$ cubes of the structure group; this is the
abelian-bundle description of a filtered coset nilspace \cite{Candela}.
On an $(s+1)$-cube this says that the alternating sum of the
differences is zero. The correction therefore has a multivariate
Newton expansion in $\prod_i\binom{x_i}{a_i}$ of total order at
most $s$, with coefficients in $T_s$. This expansion follows by
applying the one-variable forward-difference formula in each
coordinate, and extends to negative integers by the same difference
recursion. Lift each coefficient to $G_s$ and multiply the resulting
central polynomial into the earlier lift. This gives the prescribed
coset orbit everywhere. In particular its periodicity follows from
the original morphism and places no bound on its Taylor coefficients.
For the cyclic case see also \cite[Proposition 6.3]{CSreg}.

\subsection{Cube averages and approximation}
We record the elementary inequalities that allow one to pass between a
correlation and a statement about directional cubes. We use the inner
product $\langle u,v\rangle=\E\bar u v$, the translation $T_hu(x)=u(x+h)$
and the multiplicative difference $\Delta_hu=u\,\overline{T_hu}$. The
order of the directions in \eqref{intro:cube} is immaterial. For $k=1$,
\[
 N_{(E)}(f)^2=\E_{C\in X/E}\big|\E_{x\in C}f(x)\big|^2 .
\]
For $k>1$, writing $L'$ for $L$ with its last entry omitted gives
$N_L(f)^{2^k}=\E_{h\in E_k}N_{L'}(\Delta_h f)^{2^{k-1}}$. This proves
nonnegativity. More generally write $\Lambda_L((f_\omega)_\omega)$ for
the right-hand side of \eqref{intro:cube} with $f_\omega$ at vertex
$\omega$. The cube Cauchy--Schwarz inequality reads
\begin{equation}\label{intro:gcs}
   |\Lambda_L((f_\omega)_\omega)|\le
               \prod_{\omega\in\{0,1\}^k}N_L(f_\omega).
\end{equation}
Here is a convenient proof. First choose a coset of $\sum E_i$, then write
the root as $x_0+\sum_i t_i^0$, with independent uniform $t_i^0\in E_i$.
Put $t_i^1=t_i^0+h_i$. Conditional on the coset, all $2k$ endpoint
variables are independent. For any fixed axis $i$, split the product into
its two faces. Conditional on all coordinates outside $i$, the averages
over $t_i^0$ and $t_i^1$ factor. Cauchy--Schwarz in the remaining
coordinates and in the coset bounds the square of the absolute value by
the product of the two \emph{reflected} cube averages obtained by
duplicating the lower or upper face, with the alternating conjugations.
Apply this reflection successively on all $k$ axes. A final cube has
copies of a single original input at all its vertices, giving
\eqref{intro:gcs}. In particular a one-bounded test at every non-root
vertex bounds the pairing by the seminorm of the root input.

It is also useful that shrinking one subgroup can only increase the
seminorm. Hold fixed all other increments and put
$g=\prod_{\omega'}\mathcal C^{|\omega'|} f(\,\cdot+\omega'\cdot h')$.
The average over the remaining edge in $H$ and the root is
$\|\E(g\mid X/H)\|_2^2$. Replacing $H$ by $H'\le H$ refines the
partition and increases this squared norm. This observation will let us
replace a higher-dimensional direction by a hyperplane, at the cost of
having to remove the extra invariants that the hyperplane creates.

\paragraph{Polynomial orbits.}
We use connected filtration groups on our nilmanifold models. A filtration of degree at most $s$ is a descending sequence of closed
rational subgroups $G=G_0\supseteq G_1\supseteq\cdots\supseteq
G_{s+1}=\{1\}$ with $[G_i,G_j]\subseteq G_{i+j}$. The ambient $G$ is a
connected, simply connected nilpotent Lie group, and $\Gamma$ a discrete
cocompact subgroup. Rationality means that $\Gamma\cap G_i$ is a
lattice in $G_i$. A map $g:\Z^a\to G$ is polynomial for the filtration
if each of its $j$-fold iterated group differences belongs to $G_j$ at
every point, for arbitrary integral increments. A scalar nilsequence is
$F(g(\cdot)\Gamma)$ with $F$ Lipschitz. We bound the degree separately.
Bounded complexity means a bound for the dimension, the rationality data
of an adapted Mal'cev basis and filtration in lattice coordinates, and
the Lipschitz and supremum norms of $F$ in the associated metric.
One may use the conventions of \cite[\S1]{M} for filtered groups
or the Mal'cev-coordinate conventions of \cite[\S2]{GTdist};
equivalent fixed-complexity bounds give the same qualitative statements.
For clarity, the rationality data can be bounded by placing all Lie
bracket constants and rational filtration data in reduced rational
coordinates with bounded numerators and denominators, in a lattice-adapted
basis. At fixed bounds there are finitely many choices of these data.
The coefficients of the polynomial orbit itself are unrestricted.
Products use the product filtration and the product lattice. Affine
substitutions on the domain preserve the degree. A factor on an affine
coset uses any lattice or finite-field linear coordinates on that coset,
and changing those coordinates amounts to such a substitution.

\paragraph{Why a nilsequence can be tested on a cube.}
Let $Y=G/\Gamma$ have degree at most $s-1$. Its $s$-cubes form a compact
space. Deletion of one vertex is injective on this space: fixing the other
vertices leaves a torsor for the last possible group $G_s$, which is
trivial. The inverse on the image of this deletion is continuous by
compactness. See \cite{Candela} for the corner-completion property in
nilspaces, and \cite[Appendix E]{GTZ} for its use with nilcharacters.
Consequently for any Lipschitz observer $F$ and $\eta>0$ there are
continuous functions $F_{\omega,j}$ on $Y$, $1\le j\le J$, and coefficients
$c_j$ such that on every such cube
\begin{equation}\label{intro:completion}
 \left|F(y_{\mathbf0})-
       \sum_{j=1}^J c_j\prod_{\omega\ne\mathbf0}F_{\omega,j}(y_\omega)
 \right|<\eta,\qquad |F_{\omega,j}|\le1 .
\end{equation}
Indeed the products separate points of the compact set of punctured
cubes and are closed under conjugation. Stone--Weierstrass applies to
the continuous function which first completes the corner and then
evaluates $F$. A finite uniform net for a bounded Lipschitz ball makes
$J$ and $\sum_j|c_j|$ uniform in $F$. In the cosetwise case, pad the
lists with zeros and let the vertex functions depend on the coset
containing the face. This causes no ambiguity since all the vertices
of that face lie in the same coset. For a product of several factors
use one common directional cube, applying \eqref{intro:completion} on
a suitable face for each. Expand the product, group terms at the same
vertex, and apply \eqref{intro:gcs}. This explains the form of the error
term in \eqref{lines-line:cert}.

\paragraph{What compactness supplies.}
Fix a sequence of primes tending to infinity and a nonprincipal
ultrafilter on the index set. An internal set $B=[B_p]$ in the
ultraproduct of the finite spaces has measure
$\lim_{\mathcal U}|B_p|/|X_p|$. Loeb's construction extends this
assignment to a complete probability space \cite{Loeb}. A bounded
internal function has integral the ultralimit of the finite integrals,
and bounded measurable functions can be approximated in $L^1$ by
bounded internal functions. To see the latter, first approximate a
measurable set in measure by an internal set and then approximate the
function by a finite simple function. These facts also apply on the
ultraproducts of the finite \emph{joint} spaces. Joint spaces must be
specified: a set of pairs can carry information invisible to the
product of the two coordinate sigma algebras.

We say that a family has a \emph{degree-$s$ approximation profile} if
for every $\eta>0$ there is a finite $M(\eta)$ giving an $L^2$ error
at most $\eta$ by a degree-$s$ nilsequence of complexity at most
$M(\eta)$, uniformly over the family. When this language is applied
to the algebra of dual functions the approximating class is specified
explicitly. Uniformity in a translating parameter means that $M(\eta)$
works for all translates; the approximant can be selected separately
for each. Compactness allows a finite statement to be recovered by
contradiction. If the complexity at a fixed tolerance could be arbitrarily
large, choose a sequence on which it exceeds the index. A single finite
approximation on an ultrafilter-large set contradicts this choice. An
approximation on the ultraproduct is therefore useful only when its
coordinates have finite representatives of bounded complexity.

We reserve \emph{physical} for functions or identities on the original
finite spaces, or for their specified ultralimits. For example a physical
face of a cube in $X$ is determined by its base point and its increments
inside that face. It may have many descriptions on the direct sum of
the direction spaces. Later each \emph{stage} of a model records the
joint laws of observations up to a specified degree. A spatial
\emph{anchor} is an absolute vertex coordinate adjoined to a system
originally described only by differences. Letters for groups are local:
$E_i$ always denotes a direction in a list, while the kernels and
coefficient groups appearing in the cohomology calculation are defined
at the start of their respective sections.

\clearpage\pdfbookmark[0]{Contents}{contents}\begingroup\small\tableofcontents\endgroup

\manuscriptpart{The subgroup arrangements}
\section{Reduction from subspaces to lines}\label{ch:lines}
For a list $L=(E_1,\ldots,E_k)$ in a finite vector space $X$ let
$N_L$ be the directional cube seminorm with independent uniform increments in the indicated subspaces. A flat is a sum $T$ of a nonempty sublist, and $m_L(T)=\#\{i:E_i\subseteq T\}$. A witness is a product over the distinct flats, whose $T$-factor restricts on each $T$-coset to a one-bounded periodic polynomial nilsequence of degree at most $m_L(T)-1$. The complexity is bounded on all cosets, while the individual orbits and Lipschitz observations may vary. Rational hosts of bounded complexity range over a fixed finite catalogue. Write $\operatorname{Inv}(L)$ for the implication from $N_L(f)\ge\delta$ to correlation at least $c(\delta)>0$ with such a witness of complexity at most $M(\delta)$ for one-bounded $f$, uniformly in the prime.

\begin{theorem}\label{lines-line:red}
Fix the ambient dimension $d$ and an upper bound $k$ for the length. Suppose $\operatorname{Inv}$ holds for each rational list of at most $k$ lines, reduced modulo growing primes in ambient dimension at most $d$. Then it holds for every list of at most $k$ rational subspaces in those dimensions. At fixed generator height all resulting bounds are uniform in the list. Together with periodic-to-box transference the same implication holds for the corresponding bounded-height lattice lists on boxes.
\end{theorem}
We prove the finite-field statement. The choice of two hyperplanes inside a single direction is the essential point. A witness for one hyperplane may carry arbitrary data on its quotient. Testing it against the witnesses for the other hyperplane forces exactly the lower-dimensional structure needed to descend that data.

\subsection{Two properties of the witness class}
By \eqref{intro:completion} a bounded family of periodic degree-$(s-1)$ nilsequences on cosets of $T$ has, on a face with $s$ directions contained in $T$, a uniform approximation of its root value by a sum of products of one-bounded functions at non-root vertices. Indeed completion of a corner of dimension $s$ on the degree-$(s-1)$ host is unique and continuous on the image of its cube space. Approximate the resulting continuous function on this compact image by finite sums of products using Stone--Weierstrass. The bounded Lipschitz ball on each host has a finite uniform net. Choose one expansion for each member of this net and pad each expansion to a common length, incorporating coefficients in one vertex function and rescaling by a common bound. Since each of the relevant vertices lies on the root coset, these vertex functions can be pasted over cosets. This includes an invariant factor, which is evaluated exactly at the adjacent vertex. Multiplication of these approximations on a single cube, followed by Gowers--Cauchy--Schwarz, gives
\begin{equation}\label{lines-line:cert}
 |\langle v,W\rangle|\le a\|v\|_1+C(a)N_{L'}(v)
\end{equation}
for a product $W$ of a bounded number of such factors, provided each has the requisite face among the directions of $L'$. The constant also depends on the factor complexities and the length.

We use the probability ultraproduct along any sequence of increasing primes. All sigma algebras below are Loeb completed. Let $\BB_L$ be generated by the ultralimits of uniformly bounded-complexity witnesses for $L$. These witnesses contain the constants and are closed under conjugation and multiplication, allowing an increase in complexity. Their span is consequently dense in $L^2(\BB_L)$. The assertion $\operatorname{Inv}(L)$ implies $N_L(v)=0$ for every bounded $v\perp\BB_L$. For an internal $v$ this is just selection from the finite inverse theorem. For a Loeb function approximate by uniformly bounded internal functions in $L^1$, using the uniform inverse modulus if the limiting norm is positive. Cube moments and bounded correlations change by $O_L(\|v-v'\|_1)$ on each bounded ball. Conversely, if on every such ultraproduct every bounded multilinear $L$-dual belongs to $L^2(\BB_L)$, then $\operatorname{Inv}(L)$ holds. Otherwise take a sequence $|f_p|\le1$ with fixed $N_L(f_p)\ge\delta$ and all witness correlations tending to zero for every fixed complexity. Its ultralimit is orthogonal to $\BB_L$ but pairs with its own multilinear dual to at least $\delta^{2^{|L|}}$. We may define mixed duals by the usual multilinear cube form against the root test; the estimate $|\langle v,D\rangle|\le N_L(v)$ for one-bounded vertex tests extends to the limit by approximation.

\begin{lemma}\label{lines-line:private}
Suppose $S=U\oplus A$, $U\ne0$, and $J$ consists of $s\ge1$ subspaces spanning $U$. If $\operatorname{Inv}(J)$ holds, then for $J^+=(J,A)$ every one-bounded degree-$s$ nilsequence on $S$ with complexity at most $M$ can, to any fixed $L^2$ accuracy, be approximated by a bounded linear combination of products of (i) an arbitrary $A$-invariant factor and (ii) $J$-flat factors on their cosets in $S$ with their original degree allowances. Bounds depend only on $M,s$, the accuracy and the inverse modulus for $J$.
\end{lemma}
\begin{proof}
First derive an inverse theorem with precisely factors (i) and (ii). For $v_a(u)=v(u+a)$,
\[
 N_{J^+}(v)^{2^{s+1}}=\E_{a,a'\in A}N_J(v_a\overline{v_{a'}})^{2^s}.
\]
Fix $a'$ with large average over $a$, apply the inverse theorem to the good $a$, and align phases. The common factor $v_{a'}$ is $A$-invariant. The factors chosen for each $a$ paste over distinct $J$-flat cosets in $S$. This proves the stated inverse assertion for $J^+$.

Let $w$ be the nilsequence in the lemma. Beginning with the trivial partition, put $r=w-\E(w\mid\mathcal P)$. If $N_{J^+}(r)$ exceeds a fixed threshold, the inverse assertion applied to $r/2$ supplies a product of types (i) and (ii) with correlation $\ge c>0$ against $r$. Refine $\mathcal P$ by a disk quantization of this witness at mesh $c/4$. Orthogonality gives a gain $\gg c^2$ in the squared norm of the conditional expectation. In boundedly many steps we obtain $N_{J^+}(r)\le\eta$. Then
$\|r\|_2^2=\langle r,w\rangle\le 2a+C(a,M)\eta$ by \eqref{lines-line:cert} for the single full face. To turn the resulting step function into a uniform finite linear combination in $L^2$, choose the grid offsets at every refinement so that the mass within width $b$ of a boundary is $O(b/c)$, by averaging both real grid offsets. Choose $b$ sufficiently small at the outset in terms of the desired accuracy, mesh and step bound. Smooth each indicator outside those strips, approximate it uniformly by a polynomial in its input and conjugate, and expand the bounded number of cells. The coefficients and degrees are bounded in the parameters and the factors are closed under products and conjugation. The mesh correlation estimate holds for all offsets. This proves the uniformity asserted in the lemma, also for simultaneous applications on arbitrarily many disjoint cosets.
\end{proof}

\paragraph{An example of the two enlargements.}
Suppose the last entry is a plane $E$ and we replace it by a line
$A\subset E$. The new quotient permits an arbitrary function on $X/A$.
There is no reason for this function alone to have a simple restriction
to an $E$-coset. Choose a second line $B\subset E$ with $A+B=E$.
An arbitrary function simultaneously invariant under $A$ and $B$ is
$E$-invariant, since every $e\in E$ is the sum of an $a$ and a $b$.
In the proof one has two sigma algebras, each enlarged by the
structured factors already present. Intersections do not generally
distribute over such enlargements. The conditional-expectation
calculation below proves the requisite identity for these particular
factors. This is the reason for keeping both hyperplanes.

\subsection{Choosing the two hyperplanes}
Induct lexicographically on $(|L|,\sum_i\dim E_i)$. A zero entry gives a point-flat and hence an unrestricted test. Length one also follows by phase alignment on cosets. The all-line case is the hypothesis. Otherwise write $L=(E_1,\ldots,E_{k-1},E)$ with $\dim E\ge2$. Over $\Q$ take two distinct hyperplanes $A,B$ of $E$. For each sublist sum $U$ of the first $k-1$ entries, including $0$, impose the following conditions on $A$ and on $B$.
\begin{itemize}
\item If $E\cap U\ne0$, the hyperplane does not contain $E\cap U$.
\item If $E\not\subseteq U$, the hyperplane is not contained in $U$.
\item If $E\cap U=0$, require the hyperplane to omit some vector in the projection to $E$ of every $E_j\subseteq U+E$ with $E_j\not\subseteq U$.
\end{itemize}
Each exclusion removes a proper closed subset of the dual projective space. In the second condition $E\cap U$ is proper, so at most one hyperplane can be ruled out. In the third all the projected spaces are nonzero. The finite union of all forbidden subsets leaves two distinct rational choices. These conditions, together with $A+B=E$, persist modulo all sufficiently large primes by the rank criterion. Fixed dimension and bounded generator height give finitely many inputs, hence bounded height choices and a common cutoff.

Write $L_A,L_B$ for the two lists obtained by replacing $E$ by the indicated hyperplane. Set $\BB=\BB_L$ and let $\II_A$ be the sigma algebra of functions of $X/A$ (the Loeb quotient, pulled back to $X$). We have
\begin{equation}\label{lines-line:contain}
 \BB_{L_A}\subseteq \BB\vee\II_A,\qquad
 \BB_{L_B}\subseteq \BB\vee\II_B.
\end{equation}
Indeed, a flat $U$ generated by old entries alone has unchanged multiplicity, since $A\subseteq U$ precisely when $E\subseteq U$. For a flat $U+A$ with $U\cap E\ne0$ we have $U+A=U+E$, with unchanged multiplicity. Finally, if $E\cap U=0$, then $U+A$ contains just those old entries in $U$, by the projection condition. For $U=0$ the new factor is $A$-invariant. For $U\ne0$ apply Lemma~\ref{lines-line:private} with $J=(E_j:E_j\subseteq U)$, whose inverse theorem is available by induction on length. Every $J$-flat is an original flat with the same multiplicity. Patch the approximations independently across $(U+A)$-cosets, padding to uniform length. The coefficients may be made common by absorption into an $A$-invariant factor constant on each such coset. This proves the first inclusion, and the second follows with $B$ in place of $A$.

\subsection{Eliminating the quotient data}
Write $\pi:X\to X/A$ and $\bar L=\pi L=\pi L_B$; the last identity uses $A+B=E$. The rank sum of this list is smaller than that of $L$, since $\pi E$ is a line. A quotient witness pulls back into $\BB$. In fact, for any quotient flat $\bar F$ put
\[
 F=\pi^{-1}\bar F,\qquad T=\sum_{E_j\subseteq F}E_j,
\]
where the last sum ranges over all the entries of $L$, including $E$. The defining sublist of $\bar F$ supplies at least one summand. The multiplicity of $T$ equals that of $\bar F$, since the indices contained in $F$ are exactly the indices contained in $T$. On each $T$-coset the pullback is an affine restriction of the prescribed factor on its single $\bar F$-coset. Thus it has the required degree and complexity. Several quotient factors assigned to one original flat may be multiplied on a product host.

For a bounded $g$ on $X/A$ put $g_0=\E(g\mid\BB_{\bar L})$. By induction $N_{\bar L}(g-g_0)=0$. If $W,W'$ are genuine witness products on $X$, and $h$ is bounded on $X/B$, then
\[
 \big\langle (g-g_0)\circ\pi\,W,\ (h\circ\pi_B)W'\big\rangle=0.
\]
Indeed, apply \eqref{lines-line:cert} on the common $L_B$-cube. Each original $T$-factor has at least $m_L(T)$ directions there, since $B\subset E$; the quotient function of $X/B$ is invariant on the new direction. The seminorm of the pulled-back residual is exactly $N_{\bar L}(g-g_0)$ by pushforward of the base point and the independent increments. The limiting inequality holds for Loeb tests by bounded internal approximation. As $g_0\circ\pi\in\BB$, the two sides of \eqref{lines-line:contain} after enlargement satisfy
\[
 \E\big((g\circ\pi) W\mid\BB\vee\II_B\big)=(g_0\circ\pi)W,\qquad
 (\BB\vee\II_A)\cap(\BB\vee\II_B)=\BB\quad\bmod 0.
\]
For the intersection assertion use density of the displayed product tests and continuity of orthogonal projection in $L^2$.

Finally $N_L(v)\le N_{L_A}(v),N_{L_B}(v)$. Fixing all the other increments expresses the remaining average as the squared norm of a coset conditional expectation; shrinking the subgroup can only increase it. The induction hypothesis for $L_A$ and \eqref{lines-line:contain} imply that every bounded $v$ orthogonal to $\BB\vee\II_A$ has $N_L(v)=0$. Every bounded mixed $L$-dual therefore belongs to that join, and likewise to the join for $B$. The intersection identity places all these duals in $\BB$, proving Theorem~\ref{lines-line:red}. Section~\ref{ch:boxes} transfers the result to lattice boxes.

\section{Two presentations of one periodic observation}\label{ch:orbit}
In the reduction to lines one meets the following elementary difficulty.
An observation on $X$ has a prescribed presentation on a fixed
nilmanifold. An inverse theorem applied on each slice gives a second
presentation of smaller degree. Those second presentations may bear
no relation to one another. We need a smaller-degree factor whose
observations still come from the prescribed orbit; otherwise the
subsequent recombination across slices has lost its uniformity.
The model case is a pair of torus rotations. The joint orbit closure
is a subtorus of a product, and a continuous function which can be
read from either coordinate is constant on the kernel of either
projection. It therefore descends to their common quotient. The next
two lemmas implement the same argument on nilmanifolds, keeping track
of the lattices and of the effect of replacing $x$ by $bx$ modulo $p$.
We use Kuca's periodic form of the quantitative equidistribution theorem
\cite[Theorem~2.9]{Kuca}. For the multiparameter theorem see
\cite{GTdist,GTerr}, and for sharper estimates for periodic
nilsequences see Leng \cite{LengPeriodic}.

\begin{lemma}\label{orbit-orb}
For any fixed input complexity and dimension, a periodic polynomial orbit has a presentation $a h(y)\Gamma$ with $a$ in a bounded fundamental region and $h$ a polynomial orbit in a connected rational subgroup $K$, with the intersection filtration and lattice. Its orbit in $K/(K\cap\Gamma)$ may be required to be $\rho(K)$-equidistributed for any prescribed positive function of the subgroup complexity. The cost is uniform over sufficiently large primes.
\end{lemma}
\begin{proof}
Normalize the initial point by a bounded left translation and a lattice change of representative. If the normalized orbit fails the required equidistribution, the periodic equidistribution criterion \cite[Theorem 2.9]{Kuca} gives a bounded nonzero horizontal character constant modulo one. Its primitive divisor $\eta$ is still zero modulo one on the normalized orbit for all sufficiently large primes: its values belong to a finite cyclic group of bounded order, while its restriction to each scalar input line is a bounded-degree periodic polynomial. Such a polynomial on $\F_p$ in a group of order prime to $p$ is constant, by induction on degree using its differences. Varying the coordinates proves the assertion in several variables.

Here is the reduction of the orbit itself to $\ker\eta$. The integer-valued polynomial $\eta g(y)$ has zero constant term. For each $j$ on which $\eta(G_j)\ne0$, the image $\eta(\Gamma\cap G_j)$ has finite index in $\Z$. Choose $b$ divisible by the product of these indices times the degree factorial. The binomial Taylor coefficients of $\eta g(by)$ of order $j>0$ are then divisible by the index at $j$; they vanish when $\eta(G_j)=0$. This follows by expanding the ordinary rational polynomial in monomials before taking integer differences. Choose lattice coefficients in $\Gamma\cap G_j$ with precisely those images. Their ordered binomial Taylor product $\gamma(y)$ is lattice valued and filtered polynomial. Thus $g(by)\gamma(y)^{-1}$ is polynomial in $\ker\eta$ with the intersection filtration. It is periodic modulo the intersection lattice. Composing with an integer inverse of $b\bmod p$ gives on the original group the very same orbit points in $G/\Gamma$. Each unsuccessful test reduces dimension. All choices at any one step use bounded rational data, and the test accuracy at the next step is chosen from those data. This proves the claim.
\end{proof}

\begin{lemma}\label{orbit-common}
Suppose a function on $A^j$ has two exact periodic presentations $F(g(y))=B(h(y))$ of bounded complexity, with the second of degree at most $s$. At any fixed uniform accuracy it is an observation of a periodic orbit $k(y)$ of degree at most $s$ on a bounded host such that \emph{every} bounded Lipschitz observation of $k$ is also a bounded Lipschitz observation of $g$. The latter representation holds pointwise. The same conclusion holds for the pullbacks by any fixed linear substitutions in $y$.
\end{lemma}
\begin{proof}
We give the compactness proof of uniformity. On any candidate sequence of growing primes stabilize the two hosts. Apply the dimension descent in Lemma~\ref{orbit-orb} to the joint orbit, continuing whenever its limiting distribution differs from Haar: a continuous test witnessing the difference gives a fixed positive equidistribution threshold and a fixed rational horizontal character along a subsequence. At its end the normalized joint orbit is contained in a fixed connected rational $K\subset G\times H$ and converges to Haar on $K/\Lambda$, $\Lambda=K\cap(\Gamma_G\times\Gamma_H)$. The argument applies also to periodic maps whose displayed initial points vary. The bounded left translates are included in the observers. By compactness take uniform limits of the two translated observers. They agree on all of $K/\Lambda$ by the equality on the joint orbit and the full support of Haar probability.

Write $G'=p_G K$, $H'=p_H K$ and $J=K/(\ker p_G\,\ker p_H)$, where the kernels are taken in $K$. These are connected rational nilpotent groups. Both $G'$ and $H'$ map onto $J$. The common continuous function factors on $K$ through $J$, because it is invariant under both kernels. It is right invariant under the images in $J$ of both $G'\cap\Gamma_G$ and $H'\cap\Gamma_H$: lift an element of the appropriate lattice to $K$ and use the presentation from that side. These two image lattices generate a lattice $\Lambda_J$. Indeed in rational triangular coordinates their generators lie in a fixed rational grid, and multiplication and inversion generate only bounded denominators by nilpotence (equivalently embed the rational unipotent group in unitriangular matrices). The generated group contains a cocompact lattice. The descended function on $J/\Lambda_J$ is Lipschitz, as is seen from local smooth sections of either compact submersion.

Give $J$ the images of the filtration $H'\cap H_i$. The projected normalized orbit from $K$ is polynomial for this filtration and periodic modulo $\Lambda_J$. The filtration has degree at most $s$. On the $G$ side the map from $G'/(G'\cap\Gamma_G)$ to $J/\Lambda_J$ is well defined and smooth. Any Lipschitz observer pulled back by this map extends to the original compact nilmanifold: the rational subnilmanifold is embedded, and real and imaginary parts admit Lipschitz extensions. Translate back by the original bounded initial point. This proves exact visibility of each new observer, including after restricting the argument. The limiting descended observation approximates the physical functions uniformly along the selected sequence, since their observers converged uniformly. This contradicts failure at a fixed accuracy and proves the uniform assertion. The bounds for extensions can depend on the requested observer norm and the fixed data selected at that accuracy.
\end{proof}

\subsection{Bias and dilation of a periodic nilcharacter}
At degree $s\ge2$ we use norm-one vector nilcharacters. For these, addition of symbols denotes tensor product, subtraction denotes tensor product with a conjugate. Two symbols agree if all coordinates of their comparison tensor have a degree-$(s-1)$ periodic presentation of controlled complexity. All uses below involve fixed finite tensor products. Transitivity and cancellation follow from the identity $\sum_j|\chi_j|^2=1$. An arbitrary bounded observation is uniformly approximable by bounded sums of coordinates of nilcharacters: use Fej\'er truncation on the top central torus, and complete each vertical mode to a norm-one vector on its host by a finite smooth partition of squares. The original coordinate can be scaled below $1/2$ before completion. For fixed host and Lipschitz bound, all these bounds are uniform.

We record two periodic facts to justify restriction of symbol identities even to a line of zero limiting density.
\begin{enumerate}
\item A degree-$s$ norm-one nilcharacter with a coordinate of mean of modulus at least $c>0$ has an exact degree-$(s-1)$ presentation of its entire vector with controlled complexity. Use Lemma~\ref{orbit-orb} with equidistribution finer than $c$ for the Lipschitz observer on the eventual subgroup. Its integral there is nonzero. The central character therefore annihilates $K\cap G_s$, by translation invariance of Haar. The translated observer on $K$ factors through $K/(K\cap G_s)$ with its image filtration, which has degree at most $s-1$. This proves the claim including uniform bounds. On our connected filtration models, rational filtrations can be normalized to $G=G_1$ on a translated orbit component, as usual.
\item For a fixed integer $b\ne0$ and any fixed number of input coordinates,
$[\chi(bz)]=b^s[\chi(z)]$, with simultaneous dilation of all coordinates. On the pair orbit $(g(z),g(bz))$ use at level $i\ge1$ the subgroup of $(a,a')\in G_i^2$ satisfying $a'\equiv a^{b^i}\bmod G_{i+1}$. The commutator rule on graded layers gives a rational filtration. The binomial Taylor coefficients satisfy the indicated congruences: the leading order-$i$ term of $\binom{bz}{i}$ is $b^i\binom zi$ and terms of higher filtered order vanish modulo $G_{i+1}$. For a multi-index $\alpha$ the same calculation expands
$\prod_j\binom{b z_j}{\alpha_j}$. Its term of order $|\alpha|$ is
$b^{|\alpha|}\prod_j\binom{z_j}{\alpha_j}$. Every other term has
lower total order and a coefficient from the higher filtration level.
When the Taylor product is reordered, commuting a term of excess
filtration past a term of any order retains positive excess by the
commutator rule. Thus such corrections vanish modulo $G_{i+1}$ in
order $i$. The top pair subgroup is killed by the comparison character. Quotienting gives a periodic lower-degree presentation. A zero scalar pullback is constant.
\end{enumerate}

\section{Reduction to uniform arrangements}\label{ch:arr}
\subsection*{Uniformity and line lists}
All vector spaces and subspaces are rational and are then reduced over $A=\F_p$, excluding finitely many primes when necessary. A flat of $L=(E_1,\ldots,E_k)$ is a nonempty sublist span, and $m_L(T)$ counts all entries contained in $T$. Write $\Inv(L)$ for the following assertion. A one-bounded $f$ with directional cube seminorm $N_L(f)\ge\delta$ correlates by at least $c(\delta,L)>0$ with a product of factors, one per flat $T$. The factor at $T$ has a periodic nilsequence presentation of degree at most $m_L(T)-1$ on every $T$-coset; complexities are bounded in terms of $\delta,L$, uniformly over the cosets and the prime. A list of lines in a space of rank $r$ is uniform if every sublist of size at most $r$ is independent. In rank one repetitions are allowed.

\begin{theorem}\label{arr-main}
Assume $\Inv$ for every uniform rational line list of length at most $k$ in its span. Then $\Inv$ holds for every rational subgroup list of length at most $k$ reduced modulo primes. For bounded ambient rank and generator height the deduction is uniform. The same reduction applies to lattice boxes via periodic-to-box transference.
\end{theorem}
Thus the hypothesis ranges over all ranks up to $k$ and all projective parameters of uniform lists. In a uniform list every proper flat is independent. Its admissible factors can be replaced in a correlation by individual line invariants and a global nilsequence of degree at most $k-1$. Indeed on a direct sum of $b$ independent directions, a degree-$(b-1)$ orbit admits the compact missing-root expansion on its coordinate $b$-cube. Fixing the opposite endpoints in these direct-sum coordinates leaves only functions omitting an individual direction. The construction has uniform error and a uniform number of terms, and can be pasted over cosets.

We use the common-cube replacement estimate throughout. A controlled factor supported on cosets of $T$ of degree $d$ needs $d+1$ of the test increments in $T$. A bounded function invariant in one direction needs just that increment. Insert all the resulting missing-root expansions on one cube and apply directional Cauchy--Schwarz. The cost for a residual $r$ at the distinguished vertex is at most $\epsilon\|r\|_1+C(\epsilon)N(r)$. Whenever the inverse for $N$ is available, disk projection after a correlation increment and uniform polynomial approximation to the resulting finite continuous recipe allow the distinguished function to be replaced by a bounded sum of witnesses. In a count one can select a term retaining a controlled positive correlation. These estimates and the handling of host catalogues are given in Sections~\ref{ch:orbit} and~\ref{ch:lines}.

\subsection{Splitting a full-space entry inside a specified subspace}
Call a sublist independent if the addition map from the direct sum of its entries is injective. Let $P$ be a nonzero subspace of a space $Z$ and suppose that
\begin{equation}\label{arr-pr}
      \text{every sublist whose span does not contain $P$ is independent.}
\end{equation}
Suppose that at least $b$ entries are contained in $P$ and that all entries outside $P$ are lines.
\begin{lemma}\label{arr-split}
Subject to lower-length inverse inputs, this list reduces to line lists having at least $b$ entries in a common subspace contained in every dependent span. Uniform lists are included as possible endpoints.
\end{lemma}
\begin{proof}
Apply the hyperplane and quotient induction of Section~\ref{ch:lines} only to an entry $E\subseteq P$ of dimension at least two. Its same-length calls replace $E$ by either of two generic hyperplanes $B\subset E$, or project the original list modulo one of those hyperplanes. Other calls have smaller length. Among its rank requirements, for each span $S$ of other entries with $E\cap S\ne0$ take $B$ not containing $E\cap S$, so $S+B=S+E$. For a replacement sublist with $P\not\subseteq S+B$, $S$ is independent. If $E\cap S\ne0$, then $S+E$ is a dependent span, so contains $P$, contradicting $S+B=S+E$. Thus $S+B$ is itself direct. In the quotient use $(P+B)/B=P/B\ne0$. For a sublist containing $E$, independence below $P$ survives quotienting inside $E$. For a sublist omitting $E$, a nonzero intersection $B\cap S$ would force $S+B=S+E\supseteq P$. Otherwise the quotient is injective on $S$. These observations preserve \eqref{arr-pr} in all calls and keep every marked entry inside the marked subspace. An actual zero entry has an unrestricted point-flat witness and terminates immediately. The sum of dimensions decreases. At a line endpoint with a proper dependent flat every one of the marked indices belongs to it. If no such flat exists, every nonspanning sublist is independent, which is equivalent to uniformity.
\end{proof}
In particular an arrangement of uniform lines together with any number
of copies of its whole ambient space reduces to uniform line lists at
the same length and shorter inputs. Set $P=Z$ and observe that the
marked subspace in each call is still the whole ambient space. For
coordinate lines the corresponding box problem is the one treated
quantitatively in \cite[Theorem~1.12]{LengStructured}. The reduction
here also applies when the original lines are dependent.

\subsection{A relative integral for a uniform list}\label{arr-relative}
Let $Y$ have dimension $h+1$, with lines $L_0,\ldots,L_m$ forming a uniform arrangement on $Y$, where $m\ge h+1$. Write $\pi_i:Y\to X_i=Y/L_i$. The $m$ images $\pi_0 L_i$ for $i>0$ form a uniform list on $X_0$. Let $q$ be an unrestricted exterior parameter. Consider a count
\begin{equation}\label{arr-count}
        \left|\E_{q,y} f(q,\pi_0 y)\,\Phi_q(y)
                 \prod_{i=1}^m a_i(q,\pi_i y)\right|\ge c .
\end{equation}
All inputs are one-bounded. Write $\Phi_q$ as a bounded Lipschitz observation of a periodic polynomial orbit $g_q(y)$ of degree at most $D$. Bounds are uniform in $q$.
\begin{proposition}\label{arr-rel}
Suppose the inverses for uniform lists augmented by whole-space copies are available through length $\max(D+1,m)$. Then $f(q,x)$ correlates with a product of
\begin{enumerate}
\item true invariants in the $\pi_0 L_i$ directions on each $q$-slice and a degree-$(m-1)$ observation on $X_0$ on each such slice;
\item bounded Lipschitz observations of the known orbits $g_q(Bx)$, for finitely many fixed rational maps $B:X_0\to Y$.
\end{enumerate}
The external masks depend only on $q$. The observers in the second item can be taken independent of $q$ on each member of the bounded host catalogue.
\end{proposition}

\begin{proof}
Induct on the degree $s$ of a presentation of the current known weight. In addition require that every observer of that presentation be obtainable by bounded Lipschitz observations of finitely many $g_q(My)$ for fixed rational endomorphisms $M$ of $Y$. This holds at the start and may be imposed after a change of uniform accuracy. If $s\le m-1$, use the $m$ source line directions on $Y$. They test $f(q,\pi_0 y)$ against the $m$ source rows and the known weight on the same cube. On a positive proportion of $q$ the projected seminorm of the distinguished input is large. The inverse for the uniform list on $X_0$ and the direct-sum expansion on its proper flats give item (1). Paste and align the tests across those slices.

Suppose $s\ge m$. Discard $q$ where the absolute conditional correlation is below a fixed fraction of the current signal. Decompose the weight by vertical Fourier truncation and norm-one completion, keeping a coordinate with positive correlation, with choices padded and pasted in $q$. All coordinates of the completed character are visible on the specified host. For each retained $q$ we approximate all $m+1$ arbitrary rows including the distinguished one; this calculation only detects the symbol of the known weight and leaves the original count available.

A row of type $I\ne\varnothing$ depends on the quotient by $S_I=\sum_{i\in I}L_i$. Process types in order of increasing cardinality, merging equal types. For a proper $S_I$ identify its labels with all lines it contains (uniformity makes these exactly $I$). Use the line increments $L_j$ for $j\notin I$ and $s-m+|I|$ copies of the whole space. There are $s+1$ directions, and each other unresolved row is invariant in one of them. Previously obtained degree-$s$ observations and the known weight use the whole common cube. Modulo $S_I$ the projected lines are uniform; at rank one all increments project to the full line. The assumed inverse supplies a global degree-$s$ factor and factors on proper independent spans, which expand into individual projected-line invariants. The former is attached to the distinguished row and is a controlled degree-$s$ observation on one of the original $X_i$, $i\in I$. Every latter term creates a row of type $I\cup\{j\}$. A zero-dimensional quotient gives just a scalar. The process terminates. Select a term and expand into pure modes to obtain on this same $q$ a biased coordinate of
\[
                 \Phi_q(y)\otimes\bigotimes_{i=0}^m C_{i,q}(\pi_i y)
\]
for controlled degree-$s$ nilcharacters $C_{i,q}$, whose orbit data can be arbitrary on each $q$. Periodic equidistribution on the subgroup supporting the joint orbit shows that a biased coordinate of a pure tensor gives zero top symbol, with exact controlled degree-$(s-1)$ presentations of its coordinates. This is the periodic bias argument of Section~\ref{ch:orbit}. In particular $[\Phi_q]$ belongs to the sum of the images of the $\pi_i^*$ on degree-$s$ symbols.

Here it is essential to recover representatives from $\Phi_q$ alone. For clarity, the following finite rational operation works for every $q$. Let $V=Y_{\Q}^*$ and $V_i=\pi_i^*X_{i,\Q}^*$, and choose a rational right inverse for
\[
               \bigoplus_i V_i^{\otimes s}\ \longrightarrow\
                      \sum_i V_i^{\otimes s}\subseteq V^{\otimes s}.
\]
Extend it linearly to all of $V^{\otimes s}$ and average over slot permutations to make it equivariant. The polarized top symbol is a symmetric tensor with coefficients the separately additive $s$-argument scalar symbols, with the simultaneous permutation action (Section~\ref{ch:symbols}). Tensor the right inverse with the identity on these coefficients. All symbol calculations may be read on a common ultralimit of any putative failure sequence of primes and slices, with uniform bounds at the stated input complexity. It expresses $[\Phi_q]=\sum_i\pi_i^*[P_{i,q}]$ for characters $P_{i,q}$ obtained by fixed tensor products and conjugations of $\Phi_q$ evaluated at rational linear maps from $X_i$ to $Y$. Explicitly polarize by the $s$-fold cross-effect, restrict each polarized slot to a basis vector, apply the rational coefficient array, and take the diagonal on $X_i$. Dividing by an integer $b$ on symbols is performed by precomposing every variable with $b^{-1}\bmod p$ and taking $b^{s-1}$ tensor copies, using the degree-$s$ dilation law. The cross-effect of order $s+1$ factors through the quotient of the rational cube group by its top group. Thus all polynomial identities used in polarization hold modulo actual periodic lower-degree presentations, including on the indicated fixed linear subspaces. There is no assumption about linear independence of the quotient symbol spaces.

The comparison tensor $\Phi_q\otimes_i\overline{P_{i,q}(\pi_i y)}$ has degree at most $s-1$ coordinatewise. It is also an observation of the visible orbits. By the common-quotient lemma (Lemma~\ref{orbit-common}), at any prescribed uniform accuracy each such coordinate has a degree-$(s-1)$ presentation whose entire orbit remains visible on finitely many of the original $g_q(My)$. Bounds are uniform on the selected $q$. To recover the old coordinate, contract with the $P_{i,q}$ using their pointwise unit-vector norms. In the \emph{original} count, a coordinate of $P_{i,q}$ for $i>0$ can be multiplied into the corresponding arbitrary $a_i$. A coordinate of $P_{0,q}$ at $\pi_0 y$ is a permitted factor of item (2), and multiplies the distinguished input. Select a term retaining positive correlation, with a scalar $q$-mask for the retained set. Induct on $s$. The comparison did not change the arbitrary original rows before this absorption. The final visible observers can be chosen from a uniform finite net on the product hosts, absorbing the finite choices into $q$-masks. Products of different raw hosts may be separated by Stone--Weierstrass. This proves the proposition.
\end{proof}

\paragraph{Why the lift has one more coordinate.}
For the repeated-diagonal list in the introduction, lift the two
equal vectors to $(1,1,a)$ and $(1,1,b)$ with $a\ne b$. Their
difference is $(0,0,a-b)$, so the plane they span now contains the
kernel of projection. A pair that was independent before lifting
remains independent, and its span misses that kernel. In general a
single extra coordinate distinguishes exactly the same two cases:
a sublist supports an old relation precisely when its lift spans the
kernel. It increases rank by one even if the old sublist carried
several relations. The induction below counts the remaining defects
after this one rank increase.

\subsection{The induction on configurations}
First induct on length. By the subspace-to-line theorem Section~\ref{ch:lines} it suffices at the current length to treat line lists. Work on their span $X$ and paste uniformly over its cosets. If no proper flat is dependent the line list is uniform. Otherwise put
\[
 C=\{i:v_i\text{ lies in every dependent proper flat}\},\quad
 F=\langle v_i:i\in C\rangle,\quad m=|C|,\quad n=k-m .
\]
The span $F$ can be zero. Every dependent sublist spans a space containing $F$, since this holds also for a spanning sublist. The labels of the original lines in $F$ are exactly $C$. If $C$ is dependent then its restriction to $F$ is uniform: a dependent nonspanning sublist of $C$ would generate a dependent proper flat missing a line of $C$. At fixed length induct lexicographically on $(n,k-\dim X)$, with uniform lists available separately.

\paragraph{Lifting relations.} Take the generic one-coordinate lift $Y=X\oplus K$, $K$ a line, $\pi:Y\to X$, and let $u_i$ lift $v_i$ so that for every nonempty $J$
\[
 \dim\langle u_j:j\in J\rangle
       =\min(|J|,1+\dim\langle v_j:j\in J\rangle).
\]
Exclude the finitely many proper coefficient subspaces on which every relation on a particular dependent $J$ would remain zero. Thus $K$ is contained in a lifted sublist span exactly when the original sublist is dependent. Write $P=\pi^{-1}F$. Every dependent sublist of the lifted lines together with $K$ spans a space containing $P$: if the lifted lines themselves are dependent, their span contains $K$ and projects onto a dependent original span; if a dependence first appears on adjoining $K$, the same reasoning applies to the span which already contained $K$. Consequently all proper dependent flats of the lifted list contain every lifted label from $C$. Its ambient rank is one larger and its number of labels outside the common intersection is at most $n$. Its inverse follows by the induction. The physical norm is preserved under pullback.

\paragraph{Factors retained under projection.} Every lifted witness factor whose supporting flat contains $P$ is retained. Its support is $\pi^{-1}T$ for an original flat $T\supseteq F$ with the same multiplicity: take the images of the generators. Every other supporting flat is independent, so its factor splits into individual lift invariants. Keep the invariants for the $m$ lines in $C$. A remaining outside factor of type $I$ is a function on $Y/S_I$, $S_I=\langle u_i:i\in I\rangle$, for a nonempty set $I$ of outside indices. Factors whose type contains an internal lift can be assigned to that internal invariant, and types containing $P$ are already admissible retained factors. We now remove the remaining outside rows in order of increasing $a=|I|$. On a remaining type $P\not\subseteq S_I$, the outside lines in $I$ are independent even physically: otherwise $K\subseteq S_I$ and its physical span contains $F$, forcing $P\subseteq S_I$. No other lift, nor $K$, belongs to $S_I$ by the same extended-list independence property.

\paragraph{The test at an outside quotient.} On $Z=Y/S_I$ use the projected test list
\begin{equation}\label{arr-test}
  (u_j:j\notin I),\qquad K,\qquad
                 \underbrace{P,\ldots,P}_{a-1},
\end{equation}
with all entries understood modulo $S_I$. It has length $k$. The physical input is fixed by $K$. Every competing unresolved row is invariant along some $u_j$, $j\notin I$. Every retained factor on $\pi^{-1}T$ has at least $m_L(T)$ increments there: the $a$ new increments all lie in $P$, and all labels outside $I$ in $T$ are present. The marked subspace $\bar P$ of $Z$ is nonzero. For the fixed projected lines in \eqref{arr-test}, any dependence lifts to a dependence among the original extended list after adjoining the labels in $I$, so its span contains $\bar P$. A sublist involving one of the $\bar P$ entries already contains $\bar P$. Hence \eqref{arr-pr} holds. There are at least $m+a$ entries inside $\bar P$, namely the original internal lifts, the kernel, and the $a-1$ copies. Lemma~\ref{arr-split} reduces its inverse to shorter lengths and same-length line lists with at most $k-m-a<n$ outside labels, or uniform lists. Its inverse is therefore available.

If a resulting child flat contains $\bar P$, its preimage is $\pi^{-1}T$ for an original flat $T$ containing $F$ and all $v_i$ in $I$. Indeed its image is generated by $F$, those $v_i$, and the physical lines corresponding to the other generators of the child flat. Its multiplicity is exactly $m_L(T)$: the $a$ missing indices match $K$ and the $a-1$ marked copies. Retain its factor. A child flat missing $\bar P$ is spanned by independent lines, by \eqref{arr-pr}; expand on its direct-sum coordinates. A resulting $K$-invariant descends physically and is invariant along any one of the outside indices in $I$. Absorb it in the physical input. An internal-line invariant is absorbed in its protected row. Each other factor gives a strictly larger outside type $I\cup\{j\}$. Thus the process terminates after a bounded number of regularizations. The fixed $P$ increments in \eqref{arr-test} serve both to certify every earlier retained factor and to increase the number of internal entries in every inverse call.

\paragraph{Returning to the original space.} If $C$ is independent, choose a linear section of $\pi$ carrying each $v_i$ for $i\in C$ to its own lift. Fix a translate by $K$ retaining positive correlation. The protected rows become genuine line invariants and all retained observations restrict to the required physical cosets; this proves the conclusion in this case, including $C=\varnothing$.

Finally let $C$ be dependent, $h=\dim F$. Then the $m$ internal entries are uniform of rank $h$ and $m\ge h+1$. The $m$ protected lifts in $P$, together with $K$, form a uniform list of rank $h+1$: a set of at most $h+1$ lifts has the asserted rank by the lift formula, and $K$ with at most $h$ lifts projects onto independent internal lines. Split $X=Q\oplus F$ and lift the $Q$ coordinates by a fixed linear section. On each fixed $q$ the remaining count has exactly the form of \eqref{arr-count}, with $Y$ there equal to the present $P$ and $L_0=K$. All retained factors are controlled degree at most $k-1$ on this whole slice, since every supporting $\pi^{-1}T$ contains $P$. For each retained factor choose its host, orbit, and observer once on each original supporting coset, before restricting to any fixed $q$. Use the restricted product orbit as the known host. The whole-space-augmented uniform inverse inputs of Proposition~\ref{arr-rel} follow from the paragraph after Lemma~\ref{arr-split} and the uniform hypotheses. Its internal line invariants and degree-$(m-1)$ field on $F$ are admissible in $X$. Every raw map $(q,x)\mapsto(q,Bx)$, from the physical coordinates into the lift, preserves $q$. Thus it sends every physical $T$-coset, $T\supseteq F$, into a coset of $\pi^{-1}T$. After separating the raw observers on their product hosts this recovers the proper degree bound for each individual physical $T$. All $q$-masks are admissible in the $F$ factor. Choose the errors from the current positive signal and select one product. This proves Theorem~\ref{arr-main}.

All algebraic maps and exceptional primes can be chosen rationally before reduction. For bounded height and rank the initial family is finite, the recursion decreases the stated integer parameters, and only finitely many rational choices at each node are required. The periodic-to-box passage with the saturation index is Section~\ref{ch:boxes}.

\section{The joint law on a star of quotient spaces}\label{ch:law}

Let $G=\sum_{i=1}^kE_i$, where $k\ge3$. Write $I_K=\{i:E_i\subseteq K\}$
for a nonempty sublist span $K$. In this section assume that the
addition map $\bigoplus_{i\in I_K}E_i\to K$ is injective whenever
$K\ne G$. Reductions of a uniform rational line arrangement have this
property for all sufficiently large primes. We use the probability
ultraproduct over any sequence $p\to\infty$. All functions below may
equivalently be tested on common subsequential limits of the countably
many finite distributions used in a given application.

For a proper flat $K$, let $Q_K=G/K$, let $\calB_K$ be its Loeb
$\sigma$-algebra, and let $\calP_K$ be the factor generated by
the global periodic degree-$(k-2)$ observations on $Q_K$ and the
pullbacks of $\calB_T$ for $K\subsetneq T\subsetneq G$. The word
``global'' here concerns all the variables of the space on which the
observation is defined. Polynomial coefficients may vary with $p$;
each generating observation has a uniform complexity bound.

Choose a finite set of levels $S_i$ on each axis. Sample
$a_{i,t}\in E_i$ independently and uniformly for $i\in[k],\,t\in S_i$.
A node of type $K$ is specified by the tuple of levels outside $I_K$.
Its argument is
\[
 z_{K,\mathbf t}=\sum_{i\notin I_K}a_{i,t_i}\pmod K .
\]
Different faces using the same type and the same tuple use the
\emph{same node}. For example, on a two-level cube a colour on $G/E_i$
appears at both ends of an $i$-edge with a single value. When a third
level on an axis is added to glue two cubes, this convention applies
across the two constituent cubes and their union.

\begin{theorem}\label{law-thm:law}
Suppose the inverse assertion holds on each $Q_K$ for the length-$(k-1)$
list
\[
 \big((E_j+K)/K:j\notin I_K,\;
              \underbrace{Q_K,\ldots,Q_K}_{|I_K|-1}\big).
\]
Consider a product of bounded single-node functions and a bounded
weight in the global degree-$(k-2)$ factor of the star parameters.
In its integral a distinguished $u(z_{K,\mathbf t})$ may be replaced
by $\E(u\mid\calP_K)(z_{K,\mathbf t})$ provided that every other node
either has type $K$ and a different tuple, or has a type $L$ with
$I_L\not\subseteq I_K$.

For any prescribed finite lists of colours at the nodes, their joint
law, also tested against the global factor, has the following
description. Retain the joint physical global data. In order of
decreasing flat dimension, decode each node colour from its
$\calP_K$-conditional probabilities, using the already decoded
larger-flat data at the incident nodes and an independent uniform
seed at each distinct node. Countably many auxiliary colours on
the larger flats suffice.
\end{theorem}

\begin{proof}
Each proper flat of the contracted list is $T/K$. Its generators
are independent because a relation would lift to a relation among
the original directions in the proper flat $T$. The degree-$(b-1)$
factor on a coset of $b$ such independent directions expands, to
arbitrary error, into a bounded sum of products omitting one of
the directions. Indeed, in direct-sum coordinates fix one opposite
endpoint per coordinate and apply the compact missing-root expansion
on the resulting $b$-cube. Each non-root evaluation then omits a
coordinate. Uniformity over the cosets follows by finite approximation
on the bounded host catalogue, as in \eqref{lines-line:cert}. These
functions live on larger physical quotients. The full-space factor
has degree at most $k-2$, so every contracted witness is $\calP_K$-
measurable. By the assumed inverse theorem a bounded function
orthogonal to $\calP_K$ has zero contracted seminorm in the limit.
For Loeb functions this follows by bounded internal approximation
in $L^1$; on a bounded ball both cube moments and witness pairings
are continuous in this metric.

Put $r=u-\E(u\mid\calP_K)$ and freeze the levels other than
$a_{j,t_j}$ for $j\notin I_K$. Every competing node omits at least
one of the surviving variables. Use the $k-|I_K|$ surviving coordinate
axes together with $|I_K|-1$ copies of their entire product space.
Each competitor is invariant in one test direction. The global
weight admits a missing-root expansion on the same $(k-1)$-cube,
uniformly in the frozen variables. The resulting Cauchy--Schwarz
bound is $\alpha\|r\|_1+C_\alpha\|r\|_{\rm contracted}$:
addition to $Q_K$ pushes the independent increments onto exactly the
listed subgroups. Let $\alpha\downarrow0$. Approximation in $L^1$
by bounded functions of finitely many global observations extends
the estimate to the stated measurable weights.

To derive the joint law, start in a moment calculation with the
smallest flat dimension present. Replace the indicators of the
colours at its distinct nodes successively. Approximate each
resulting conditional probability in $L^1$ by bounded functions
of finitely many global observations and larger-quotient colours.
Those quotient arguments are determined by deleting further level
indices. After grouping coincident nodes, the same replacement applies
at the next dimension. This gives the iterated conditional-probability
formula in all joint moments. Apply it at every dyadic accuracy and
include countably many determining tests for each auxiliary colour
at the next level. There are finitely many levels. The resulting
countably generated conditional distributions are ordinary probability
kernels and may be sampled with independent uniforms. This proves
the stated law. The same replacement identity continues to hold
when multiplied by any one further bounded global test; no
independence between the global observations themselves is required.
\end{proof}

\section{Uniform arrangements and the scalar primitive criterion}\label{ch:cover}

Write $A=\F_p$ and $e(t)=\exp(2\pi i t)$ for $t\in\T$. For
$a\ge3,\ t\ge1$, let $I_a(t)$ denote the following scalar assertion.
On $A^t$, an exact bar $a$-coboundary within chordal $L^2$ distance
$u<u_a$ of a globally unit periodic degree-$(a-2)$ observation
of complexity $M$ has an exact primitive within $C_au+\epsilon$
of a globally unit degree-$(a-1)$ observation of complexity
$O_{a,t,M,\epsilon}(1)$. The threshold and the coefficient of the
input error are independent of $M,\epsilon,p$.

\begin{theorem}\label{cover-crit}
Let $L=(L_1,\ldots,L_k)$ be uniform of rank $r$, where $2\le r<k$,
and assume the inverse assertion at every smaller length. Put
$h=k-r$. The assertions $I_{k-j}(h-j)$ for $0\le j<h$ imply
$\Inv(L)$. Its witness consists of one bounded $L_i$-invariant
factor for each $i$ and a single periodic degree-$(k-1)$ factor.
Consequently these scalar assertions in all bounded ranks imply
the general directional inverse theorem.
\end{theorem}

Rank one uses the ordinary periodic inverse theorem. In rank $k$
all directions are independent; fixing opposite endpoints in the
cube average already gives the missing-coordinate factors. We work
on the span, with bounds uniform for pasting on exterior cosets.
The final implication then follows by length induction and
Theorem~\ref{arr-main}.

\subsection{A table on the directional cube}
Let $G=\sum_i L_i$, $P=\bigoplus_i L_i$, $\pi:P\to G$ be addition,
and $N=\ker\pi$. Write $\mathcal D$ for the factor on $G$ generated
by functions on the line quotients and by global degree-$(k-2)$
observations. We first work along any candidate sequence of
counterexamples. Corollary~\ref{frame-as:cor:fixed-phase} gives one
phase $q$ such that $|\langle f,q\rangle|$ and the directional
moment of $q$ are bounded below in terms of the initial signal.
At every accuracy all $\Delta_b q$ have uniform approximation
profiles in the algebra generated by the omitted-list duals.
Each such dual is in $\mathcal D$: the shorter inverse and cube
Cauchy--Schwarz identify its orthogonal complement, and the proper
factors of an omitted list on independent spans have the
missing-coordinate expansion used above. This argument also gives
finite approximations uniformly in $b$, by contradiction along
any bad sequence of displacements.

For independently chosen $a_i^0,a_i^1\in L_i$, write
\[
 x_\omega=\sum_i a_i^{\omega_i},\qquad
 F(a)=\partial_Lq(a)=
       \prod_{\omega\in\{0,1\}^k} q(x_\omega)^{(-1)^{|\omega|}} .
\]
All physical cubes have their usual uniform law under this
parametrization. Put $m=\E F=\|q\|_L^{2^k}>0$. For an independent
cube $b$, with physical vertices $b_\omega$, the translate $a+b$
is again uniform. Thus
\[
 mF(a)=
 \E_b\prod_\omega\big(\Delta_{b_\omega}q(x_\omega)\big)^{(-1)^{|\omega|}} .
\]
Sample this bounded expectation in $L^2$, approximate the finitely
many derivatives, and quantize the invariant functions. One obtains
a unit table $C$ approximating $F$ to any prescribed error. The
inputs of $C$ are finite colours at the line-quotient nodes and
finitely many global observations of the physical cube
$(x_{\boldsymbol0},a_i^1-a_i^0)$. A nearest-circle projection and
a bounded real-argument approximation can be used for a unit output.
All subsequent tables use these physical variables and their affine
pullbacks, or quotient arguments. In particular they are invariant
under the simultaneous translations
\[
                  a_i^t\longmapsto a_i^t+n_i\quad(n\in N)
\]
of every endpoint on a given axis.

On a three-level star in direction $s$, denote by $C_{ab}$ the
same table evaluated at the two indicated levels, in that order.
For $F$ one has $F_{02}=F_{01}F_{12}$. If $C$ approximates $F$
within $e$ on a cube, its gluing defect
$\|C_{02}-C_{01}C_{12}\|_2$ is at most $3e$, since each face has
the physical cube marginal. We now describe a step which uses
only the current gluing defects, so it can be repeated after the
initial comparison with $F$.

\subsection{Removing the colours of one flat dimension}
Process the dimensions $a=1,\ldots,r-1$ in this order. A proper
flat of this dimension is $H_I=\sum_{i\in I}L_i$ for a unique
$I$ with $|I|=a$. The test list in Theorem~\ref{law-thm:law} on
$G/H_I$ has $k-a$ projected outside lines and $a-1$ full copies.
It has length $k-1$. In the four-direction circuit a line quotient
therefore uses the three remaining plane lines; a two-line quotient
uses three copies of the whole quotient line. These are respectively
a three-direction test and an ordinary $U^3$ test.

Group all current colours at a node into one finite symbol. For
each type take its conditional kernel over the incident larger
quotients and its global data as in Theorem~\ref{law-thm:law}.
Use the same decoding rule at every node of that type: partition
$[0,1]$ into consecutive intervals of the prescribed conditional
lengths. We require reference fields that are themselves measurable
using larger quotients and global observations. They must have the
correct law also when only \emph{some} of the formal nodes in a
gluing identity are replaced.

Here is the physical construction. On $Q=G/H_I$ take independent
uniform characters $\xi_b\in\widehat Q$ and independent uniform
$\theta_b\in\T$. At $z\in Q$ form
\[
      V_B(z)=\sqrt{2/B}\sum_{b=1}^B
                 \cos(2\pi(\xi_b(z)+\theta_b)).
\]
For any fixed $d$ distinct arguments the summands, before normalization,
are independent centered vectors with identity covariance and bounded
third moments depending only on $d$. Their joint normal limit is
uniform over the arguments and $p$: the characteristic function
has the same second-order expansion and a uniform cubic remainder.
Consequently the joint distribution functions after applying the
standard normal distribution function converge uniformly to those
of independent uniforms. Uniformity for boxes follows from weak
convergence, continuity of the limit, and a finite grid. This
also gives uniform control for the interval thresholds of the
colour kernels. Distinct formal nodes of a type collide with
probability $O_k(p^{-1})$: condition on all coordinates except
one differing outside level, whose projection is a nonzero line.
Use independent random fields for different types.

Conditional on the complete physical star, averaging these random
fields therefore supplies fresh independent seeds for the designated
distinct nodes, to any fixed accuracy. By the ordered replacement
law, retaining the actual colours on the complementary nodes and
using the fresh kernels on the designated nodes gives the same
tested law as the original table. This statement concerns each
\emph{hybrid} separately. Within each hybrid the designation is
made on the entire star: a shared node has a single choice on all
three faces. Taking a sum of squared defects over the finitely many
hybrids and stars and then freezing the fields gives bounds
$C_k e+\xi$ when the original gluing defects are at most $e$.
Here and below $\xi>0$ may be arbitrarily small. Indeed the
test is bounded and one may approximate the conditional kernels
in $L^1$ after the target error is fixed. The number of hybrid
tests depends on the number of formal nodes, hence on $k$ rather
than on the number of colours. Once frozen, the reference value
at $z$ is a function of finitely many linear characters and the
$\calP_{H_I}$-measurable kernel. It belongs to $\calP_{H_I}$.
Finite larger-quotient tables and global observations approximate
it in measure, for instance by a small independent rotation of
the uniform input before fixing the fields. The rotation preserves
its limiting uniform law and gives regular threshold cuts. We use
the same frozen reference rule on every later restriction of the
current cube.

\subsection{Which components can survive gluing?}
Let $\mathcal V$ denote the nodes of the current dimension on a
two-level cube. If $D\subseteq\mathcal V$, let $C[D]$ be the table
with actual values at $D$ and reference values elsewhere. Larger
colours and all global arguments are kept. The multiplicative
inclusion--exclusion components are
\[
       C_J=\prod_{D\subseteq J} C[D]^{(-1)^{|J|-|D|}},
       \qquad C=\prod_{J\subseteq\mathcal V}C_J .
\]
This identity uses only that the outputs are phases. On a three-level
star apply the same component operator to
$C_{02}\overline{C_{01}C_{12}}$. It respects multiplication.
For a face omitting any node of $J$, pair the subsets differing
at that node: its contribution is exactly one. For a face containing
$J$ it gives the ordinary face component. The hybrid defect bounds
and the triangle inequality now bound the error in every component
identity by $C_k e+\xi$.

Call a support $J$ inconsistent if on some axis $s$ its nodes
specify both endpoints. Relabel those levels $0,2$ and insert
level $1$. Only face $02$ contains the support, so
$\|C_J-1\|_2\le C_ke+\xi$. For any other nonempty support let
$\mathscr I$ be its set of types and put $J_0=\bigcap_{I\in\mathscr I}I$.
Each axis $s\notin J_0$ has a single specified endpoint
$\epsilon_s$. An axis in $J_0$ has none. There can be only one
node of each type: its tuple is determined by the specified
endpoints outside that type. Conversely each choice of the
$\epsilon_s$, $s\notin J_0$, gives exactly one consistent
support of this family.

Fix $\mathscr I$. For $s\notin J_0$ put its specified endpoint
at level zero on a three-level star. Faces $02$ and $01$ contain
the support. Their components agree within the stated error, and
their unused endpoints along $s$ are independent. Conditional
expectation over that unused endpoint changes the component by
at most the same $L^2$ error. Repeat over all outside axes by
commuting coordinate expectations and the triangle inequality,
then take the nearest unit phase with an additional factor at
most two. Putting the specified endpoint at level one instead
leaves faces $01,12$. Their surviving components are inverses,
so the conditional phases for the two orientations differ only
by conjugation, up to the accumulated error. These comparisons
cost constants depending only on $k$.

We spell out why the resulting function is defined on the
\emph{physical} $J_0$-face. Retain the specified point
$a_i=a_i^{\epsilon_i}$ outside $J_0$ and both $a_j^0,a_j^1$
inside $J_0$. Their physical face is parametrized by
\[
      x=\sum_{i\notin J_0}a_i+\sum_{j\in J_0}a_j^0,\qquad
      h_j=a_j^1-a_j^0\quad(j\in J_0).
\]
Two retained tuples have the same $(x,(h_j))$ exactly when their
starting levels differ by $n\in N$, with both levels shifted by
$n_j$ inside $J_0$. The full table is invariant under this
translation. The conditional integration over an outside unused
endpoint is invariant under its simultaneous translation by $n_i$.
Thus the conditional phase descends to $(x,(h_j))$. Equivalently,
one may directly average independent \emph{differences} from the
specified outside endpoints. Setting them to fixed absolute
cover coordinates instead would not justify the descent.

For example, suppose two types at this dimension are
$I=\{1,2\}$ and $I'=\{1,3\}$ in a uniform arrangement of rank
at least four. If their tuples disagree on an axis outside
$\{1,2,3\}$, the component disappears by gluing on that axis.
Otherwise the two nodes jointly specify one endpoint on every
axis except axis one: $I'$ specifies the endpoint on axis two
and $I$ specifies that on axis three. The surviving data are
the physical $L_1$-edge $(x,x+h_1)$. Gluing on axis one then
expresses its component as $u(x)\overline{u(x+h_1)}$ to the
stated error. The varying choices of the other endpoints
produce the parallel edges of the full cube.

We have consequently found a physical unit phase
$H_{\mathscr I}(x,(h_j)_{j\in J_0})$, corresponding to all outside
orientations zero. For every outside orientation the analogous
component is $H_{\mathscr I}^{(-1)^{\sum_i\epsilon_i}}$ on its
physical face, up to $C_ke+\xi$. For $j\in J_0$ all three faces
in the $j$-gluing contain the same support. Their components
therefore obey the original gluing identity, with the same order
of error after the preceding replacements. This gives all the
gluing identities for $H_{\mathscr I}$ on its own physical face.

Since $J_0$ is contained in a proper-flat index set, its
directions are independent. Choose coordinates
$G=G'\oplus\bigoplus_{j\in J_0}L_j$. On each $G'$-coset write
$H(a,b)$ for the pure coordinate box with ordered endpoints
$a_j,b_j$. Choose one auxiliary endpoint $t_j$ independently
on each axis. In a single direction the identity is
$H(a,b)\simeq H(a,t)\overline{H(b,t)}$, with all other coordinates
held as pairs. Apply it successively in the $|J_0|$ directions.
In the product measure of $(a,b,t)$ the total error is at most
$(2^{|J_0|}-1)(C_ke+\xi)$. Fix $t$ by averaging, retaining
the estimates also over $G'$. The result is the $J_0$-derivative
of $u_{\mathscr I}(x)=H(x,t)$, where this notation keeps the
$G'$-coordinate of $x$. If $J_0$ is empty, $H_{\mathscr I}$
was already a vertex function.

The phase $u_{\mathscr I}$ may be taken in $\mathcal D$, to any
further prescribed $L^2$ accuracy. To verify this before fixing
auxiliary endpoints, express the outside conditional expectation
by sampling differences from the retained levels. The empirical
error goes to zero in $L^2$ on the full face. Phase projection can
be implemented by bounded measurable functions and approximated
on a finite factor; where the conditional expectation is small
the original unit component already pays for this in its resampling
error. In the evaluation at $(x,t)$ each physical vertex has the
form
\[
       x-\sum_{j\in D}P_jx+c,\qquad D\subseteq J_0 ,
\]
where $P_j$ is the coordinate projection and $c$ is a fixed
combination of sampled differences and auxiliary endpoints. If
$D\ne\varnothing$, a colour evaluated there is invariant under
every $L_j$ with $j\in D$. If $D=\varnothing$, the colour retains
the invariance of its own quotient, whether actual or reference.
Every global table argument is an affine substitution into its
physical cube parameters and retains degree at most $k-2$.
Bounded functions and finite products preserve measurability in
$\mathcal D$. All errors can first be estimated in the joint
measure containing $t$, then $t$ fixed; this avoids restriction
of an uncontrolled exceptional set to a single face.

Multiplying over outside orientations now gives the full directional
$k$-derivative of $u_{\mathscr I}$. Indeed these orientations
index all the parallel $J_0$-faces and give exactly the alternating
sign in the other axes. Multiplying over the finitely many type
families and discarding the inconsistent components leaves
$C_\varnothing$, which uses reference colours only. Its gluing
defect is bounded by the hybrid argument. Replace its reference
fields by larger-flat and global tables within any additional
tolerance. This completes the dimension step. The cumulative
error is $C_k e+\xi$ (with a new $C_k$) and the number of steps
is $r-1$. After the last step there is no proper quotient left.
Thus, for any $\eta>0$, there is a phase $U\in\mathcal D$ for
which $\partial_L(q\overline U)$ is within $\eta$ of a globally
unit degree-$(k-2)$ observation in the joint physical cube
parameters. A bounded real argument of the final measurable
global phase can be approximated on a finite product host before
exponentiating. In the finite formulation take a phase-valued
finite table for $U$ at this stage, to sufficient accuracy.
One may subsequently expand this same table to any further
accuracy, with complexity depending on the table.

\paragraph{The cochain notation.}
Suppose an abelian group $N$ acts by automorphisms on an abelian
coefficient group $B$, written additively. A cochain of arity $q$ is a
function $c:N^q\to B$. Its bar differential is
\[
\begin{split}
 (\delta c)(s_1,\ldots,s_{q+1})
   ={}&s_1\cdot c(s_2,\ldots,s_{q+1})\\
     &+\sum_{i=1}^q(-1)^i
         c(s_1,\ldots,s_i+s_{i+1},\ldots,s_{q+1})\\
     &+(-1)^{q+1}c(s_1,\ldots,s_q).
\end{split}
\]
Equivalently a homogeneous cochain on $(v_0,\ldots,v_q)$ is determined
by the successive increments $s_i=v_i-v_{i-1}$ and equivariance under
simultaneous translation. In these coordinates $\delta$ just deletes
one vertex at a time, with alternating signs. Deleting the same pair
of vertices in the two possible orders proves $\delta^2=0$. A cocycle
has $\delta c=0$. It is exact if $c=\delta b$ for some $b$, called a
primitive. For constant circle coefficients, for example,
\[
       (\delta b)(s,t)=b(t)-b(s+t)+b(s).
\]
Even when one primitive is known to exist, it need not be close to an
observable of the desired degree. All primitives differ by a cocycle,
and the problem is to choose one with controlled complexity.

Two products below use different coefficient rings. For scalar cochains
with trivial action and coefficients in a ring, the ordered cup product
is
\[
   (a\smile b)(s_1,\ldots,s_{i+j})
       =a(s_1,\ldots,s_i)b(s_{i+1},\ldots,s_{i+j}).
\]
The bar differential satisfies
$\delta(a\smile b)=\delta a\smile b+(-1)^ia\smile\delta b$.
Integer cochains can also multiply circle cochains by this rule.
If $c$ is a circle cocycle, choose a real representative $\widetilde c$
with values in $[0,1)$. Then $\delta\widetilde c$ is integer-valued and
closed. Changing the representative changes this integer cocycle by
an integral coboundary. Its class is the \emph{Bockstein} of $c$ for
the exponential sequence $0\to\Z\to\R\to\T\to0$. This is the
connecting map used in the measured computations. It is distinguished
in Section~\ref{ch:anchor} from the mod-$p$ Bockstein.

\subsection{Descent along the relation space}
Write $e(\beta)=q\overline U$. On the coordinate cover $P$, replace
the endpoints opposite the root by independent uniform anchors and
then fix them by averaging the preceding error. Every non-root vertex
on that cover omits at least one root coordinate. Rearranging the
exact cube identity yields
\[
               \beta\circ\pi=T_0+dV,\qquad
         \operatorname{dist}_2(e(T_0),\mathcal N_{k-2})\le\eta ,
\]
where $dV$ is a signed sum of functions of coordinate facets and
$\mathcal N_d$ denotes unit periodic observations of degree $d$.
The equality is exact: define $T_0$ by the actual cube derivative,
and use the observation only to approximate it.

Let $M_j=\bigoplus_{|I|=j}\Map(\prod_{i\in I}L_i,\T)$, with
$M_0=\T$. Let $d:M_j\to M_{j+1}$ be the alternating sum of
the coordinate pullbacks, using the order of the indices. Let
$\delta$ be the ordinary bar differential for the translation
action of $N$ on these modules. Then $d^2=\delta^2=0$ and
$d\delta=\delta d$. The coordinate complex is exact below its
top image. To see this, fix one point per coordinate and expand
each function by inclusion--exclusion according to its anchored
set of variables $D$. For fixed $D$ the coordinate maps identify
the copies of that component with the augmented simplex on
$[k]\setminus D$. Contraction by a complementary index gives
an explicit lift for every element in the image. The contraction
uses boundedly many evaluations of anchored coordinate faces.
For approximation estimates use independent uniform anchors
first and freeze them after adding the squared errors. Each
evaluation then has its original marginal.

Starting with $b_0=T_0$, solve
\[
    d b_i=\delta b_{i-1},\qquad b_i\in C^i(N,M_{k-i}),
                    \quad 1\le i\le k .
\]
Initially $\delta T_0=-d\delta V$; subsequently
$d\delta b_i=0$ by the two differential identities. The anchored
lifts give joint degree-$(k-2)$ approximants to each $b_i$,
with chordal errors $O_k(\eta)$. Here additions of cochains
are products of phases and translations of a coordinate by a
bar increment are affine substitutions. The uncontrolled facet
sum also proves that $b_k$ is bar exact. Indeed put $w_{-1}=-V$,
choose lifts
\[
          b_i-\delta w_{i-2}=dw_{i-1}\quad(1\le i\le k-1),
\]
using coordinate exactness, and then obtain
$b_k=\delta w_{k-2}$ by injectivity of $d$ at $M_0$.

Apply $I_k(h)$ to $b_k$. To follow the equations backwards the
choice of the cohomology class of a primitive matters. Choose a
primitive with a bounded-complexity approximant and add a structured representative of its
difference class from $w_{k-2}$ so their difference is exact.
At each subsequent level one has a bar-exact cochain $b_i-dz$ and
an uncontrolled reference primitive $z^\circ$ from the preceding
display. If $z'$ is a controlled primitive, add a representative
of $[z^\circ-z']$. Then $z^\circ-z'=\delta s$ after this change,
and $d\delta s=\delta ds$ supplies the next reference primitive.
This proves inductively that each bar equation to be solved is
exact; smallness of a differential alone would not give this
compatibility.

For a component of $M_j$, the action of $N$ on its $j$ coordinates
is transitive if $j<h$: the remaining $k-j$ directions still span
$G$. Its stabilizer $H$ has rank $h-j$. For $j\ge h$ the action
on each orbit is free because the remaining directions are
independent. In the transitive case use the averaged restriction
and homotopy of Section~\ref{ch:shapiro}. In homogeneous coordinates
the restriction uses independent offsets, one per face dimension,
and its signed subdivision is a chain map. Together with the
homotopy from its pullback to the identity it represents Shapiro
restriction while sampling full-measure tuples in expectation. In
particular it takes an exact cochain to an exact scalar one; its
restriction and homotopy preserve the degree under affine
substitutions and multiply the averaged error by $O_k(1)$. A
scalar primitive pulls back along the projection to $H$; adding
the homotopy term gives the required module primitive. For
$1\le j<h$ the scalar equation has arity $k-j$, with input and
output degree $k-1$. Theorem~\ref{stabilizer-main} supplies this
from $I_{k-j}(h-j)$. In the free case insert an independent
uniform orbit vertex to contract the homogeneous complex, using
a linear section for the orbit parameter. Fix all samples only
after averaging both restriction and homotopy errors.

The cohomology corrections have controlled representatives as well.
For a positive degree $b$, every class in $H^b(H,\T)$ has a
representative given by a finite sum of angular mod-$p$ cup
monomials. The mod-$p$ ring is exterior on the coordinate
characters in degree one and polynomial on their carries in
degree two. The integral Bockstein is onto the next positive
integral group, which has exponent $p$. An exterior product on
distinct bar slots gives an ordinary phase polynomial of degree
at most $b$; the carry factors are bounded integers with linear
profiles and may be inserted using their finite level sets.
There are boundedly many monomials for fixed $b,h$.
Pull these representatives to the induced modules using the
homogeneous linear stabilizer projection. Their joint degree is
at most $k-1$. Positive classes on each free orbit vanish.

The backwards construction terminates with $T_0-dz_0$ exactly
$N$-invariant and within $O_k(\eta+\xi)$ of a globally unit
degree-$(k-1)$ observation; choose the scalar primitive tolerances
at each of the finitely many levels before forming that sum.
Restrict to a fixed linear section of $\pi$ translated by a
uniform element of $N$ and fix the translate after averaging.
This gives the same degree bound on the physical quotient.
After subtraction the remaining physical phase pulls back exactly
to a sum of coordinate facets. Its full directional difference
therefore vanishes: take any physical cube, lift its base point,
and lift each direction along its own coordinate axis.

Section~\ref{ch:endpoint} factors this exact phase on a translate
of a fixed positive-mean cutoff. Apply the factorization to each
translate of the phase and translate back; the cutoffs average
to their fixed positive mean. This preserves a controlled fraction
of the correlation against the original test. The starting
correlation $|\langle f,Ue(\beta)\rangle|=|\langle f,q\rangle|$
was fixed before $\eta,\xi$. Choose them in terms of this signal
and the fixed cutoff mean. Expand the same $U$ at the accuracy
now required into bounded sums of products of line invariants and
global degree-$(k-2)$ observations. Select a term of the resulting
positive correlation, combine its global factors on a product
host, and expand the independent proper-flat factors as before.
This proves Theorem~\ref{cover-crit}.

\manuscriptpart{The cochain model}
\section{Polarization and the joint simplex model}\label{ch:symbols}
\subsection{From an observable to an exact primitive}
The arithmetic problem has three different levels of exactness.  On
$A=\mathbb F_p^r$ an exact $(n+1)$-cochain has the form $\delta b$,
where $b$ is an arbitrary function to $\mathbb T=\mathbb R/\mathbb Z$.
The hypothesis of Theorem~\ref{scalar-main} concerns an approximation
to $e(\delta b)$ by a periodic observation of degree $n-1$.  Its
conclusion allows us to change $b$ by a cocycle and asks for an
approximation to the resulting phase by an observation of degree $n$.
The degree of an observation, the number of arguments of a cochain,
and its integral cohomological degree each enter this assertion.
For example a degree-$n$ circle coordinate on an $n$-face gives
an integral fibre class in degree $n+1$.  Its circle twist is an old
$(n+1)$-cochain and the Bockstein of that twist has degree $n+2$.
This accounts for the two-degree offset in Lemma~\ref{scalar-range}.

Here and below a profile to all accuracies allows a separate finite
host at each prescribed error.  We first use small-cocycle repair to
pass from a single nearby observation to an exact cocycle with such
a profile.  We then calculate the obstruction to obtaining a
primitive with a degree-$n$ profile.  There are three sources of
classes in the calculation.  Ordered cup words give physical
primitives for the classes visible on the fibre of the spatial
characters.  Alternating products of spatial lifts give primitives
for the remaining boundaries over that fibre.  The other classes
have representatives in ordinary finite-group cohomology, where
the assumed physical exactness tests them.  Sections~\ref{ch:raw}
and~\ref{ch:lie} construct the first primitives.
Section~\ref{ch:anchor} constructs and identifies the second ones.
Section~\ref{ch:scalar} proves that these three sources exhaust
the obstruction.  Section~\ref{ch:stabilizer} uses that critical
degree calculation when the given observation has higher degree.

\paragraph{The first face relation.}
In degree two an ordered triangle has one terminal label $t_{012}$.
On a tetrahedron it has three independent root-incident parameters
$t_{012},t_{013},t_{023}$.  The fourth is prescribed by
\[
 t_{123}-t_{023}+t_{013}-t_{012}=\Omega_{0123}.
\]
The right hand side depends on the old simplex.  In contrast, a
free edge coordinate has six independent values on a tetrahedron.
These are the two summands in the normalization calculation of
Theorem~\ref{symbols-symbols}.  A generator paired with its bar
boundary gives unrestricted face coordinates.  A representative
of symbol cohomology gives the terminal coordinate with its one
boundary relation.  Conditional Haar law is tested against the
nontrivial characters of the resulting compact group of parameters.
In a factorial tower of roots the test $w^m\bar u$ is the trivial
character whenever $w^m=u$.  The injectivity of the symbol
calculation is applied after imposing all these root relations.

\subsection{The top symbol complex in any degree}
Fix $d\ge2$, bounded spatial rank $r$, and an ultralimit with $p\to\infty$. Write $A=\F_p^r$. Let $S_d^n$ be a countable rational catalogue of degree-$d$ nilcharacter symbols in $n$ independent $A$-arguments. The catalogues form a system under integer linear substitutions, including setting any slot to zero. For the periodic version of symbol equivalence we identify $u,v$ when the comparison tensor $u\otimes\bar v$ has bounded-complexity periodic degree-$(d-1)$ presentations of all its coordinates on an ultrafilter set. The pointwise unit-vector identity gives transitivity, and a zero-symbol comparison can therefore be restricted even to a coordinate subspace. If a pure periodic tensor correlates with a bounded lower observation, apply the bias argument in Section~\ref{ch:orbit} to the joint orbit; the entire tensor, viewed on that joint host, then has a lower presentation. This is the periodic form of the bias criterion in \cite[Appendix E]{GTZ}.

The group of symbols is torsion-free. If $m[u]=0$, a coordinate of $u^{\otimes m}$ has positive squared mean norm bounded below in terms of its fixed dimension. Its exact lower presentation supplies a lower test with that correlation. On the connected rational subgroup of the joint orbit in Section~\ref{ch:orbit}, $m$ times the top character therefore vanishes on the last filtration group. That group is connected, so the top character itself vanishes there and $[u]=0$. The periodic dilation identity in the same section gives $b^d[u(b^{-1}x)]=[u(x)]$ for every fixed positive integer $b$ at sufficiently large primes. Hence $b^{d-1}$ copies of this pullback divide $[u]$ by $b$. We adjoin these divisions at every arity.
    
Write $M$ for the subspace of $S_d^d$ additive separately
in all $d$ vector arguments, with its permutation action.
The cosimplicial rational vector space $V^n=\Q^n$ is the
space of formal linear forms in $n$ successive increments,
with substitutions given by the bar faces and degeneracies.
\begin{theorem}\label{symbols-symbols}
There are natural identifications
\[
 S_d^n\simeq\big(M\otimes(V^n)^{\otimes d}\big)^{\mathfrak S_d},
 \qquad
 H^j(S_d^\bullet)=
 \begin{cases}
  (M\otimes {\rm sgn})^{\mathfrak S_d},&j=d,\\
  0,&j\ne d.
 \end{cases}
\]
In the nonzero degree one can use the alternating,
separately additive symbols as representatives.
\end{theorem}
\begin{proof}
The alternating tensor of a degree-$d$ nilcharacter under
erasing subsets of $d+1$ independent argument blocks has zero
symbol. The tuple of orbit evaluations is a $(d+1)$-cube on
its rational filtered host. Equip its rational cube group $H$
with filtration $H\cap (G_i)^{\{0,1\}^{d+1}}$. The top
subgroup acts trivially on the alternating tensor of observers:
the alternating sum of central coordinates of a $(d+1)$-cube
vanishes in degree $d$. For instance, in the usual
increasing-face product coordinates for a cube all its group
coefficients lie in the central top group if every entry does;
any coefficient on a full $(d+1)$-face is then the identity,
and each remaining face cancels in its alternating sum.
The tensor thus factors through a rational degree-$(d-1)$
quotient of the cube group. This argument holds for arbitrary
fixed block dimensions and for composition with fixed
integer linear substitutions.

Polarize $c\in S_d^n$ by
\[
 P(x_1,\ldots,x_d)
  =\frac{1}{d!}\sum_{B\subseteq[d]}(-1)^{d-|B|}
       c\left(\sum_{j\in B}x_j\right),
       \qquad x_j\in A^n ,
\]
as a symbol. Its difference from additivity in any one slot
is the preceding $(d+1)$-fold cross-effect, so $P$ is
separately additive and symmetric. Its diagonal recovers $c$,
using $c(kx)=k^d c(x)$ and the finite difference of $k^d$.
Expand each block into its $n$ coordinate axes by additivity.
The resulting $n^d$ coefficients $P(e_{i_1}t_1,\ldots,
e_{i_d}t_d)$ lie in $M$ and form a symmetric array with
the simultaneous permutation of coefficients and slots.
Conversely for any such array form its separately additive
symmetric $d$-block sum and take the diagonal. Polarization
recovers that entire sum by separate additivity and symmetry;
restriction to the labelled axes therefore recovers the
original array. These constructions commute with all
integer linear maps of the $n$ arguments. They give the
first isomorphism.

The normalized cochain complex of the algebraic cosimplicial space $V^\bullet$ is a single
copy of $\Q$ in degree one. Degree zero vanishes; a linear
form of two or more variables vanishing when each individual
variable is deleted is zero. By the Eilenberg--Zilber theorem \cite[\S8.5]{Weibel}
for cosimplicial vector spaces, the normalized complex of
the diagonal $d$-fold tensor power is quasi-isomorphic to
the tensor product of the normalized complexes. Under this
identification on cohomology the permutations use the
graded sign. Equivalently a degree-one linear class cups
with its independent tensor factors and permuting factors
changes its class by the permutation sign. Thus this
cohomology is $\Q$ in degree $d$ with the sign action.
Taking finite-group invariants is exact over $\Q$ by
averaging. The usual antisymmetrization of the top bar
cochain realizes the resulting alternating copy of $M$.
\end{proof}

\subsubsection{Constructing the labels and transferring their functions}
We describe the passage from the symbol calculation to the measurable model. A $q$-simplex consists of independent vertices of $A$ modulo common translation, or equivalently $q$ independent consecutive vector increments. All ordered-face projections preserve probability. Start with countably many families of bounded-complexity periodic observations and close under the operations below at all finite arities and dyadic accuracies. At degree one, take a countable rational algebra $R$ of scalar frequencies containing the coordinates of the participating characters, with fixed rational divisions represented modulo $p$. Character orthogonality gives the Haar law of $q$ independent increments in the dual of $R\otimes\Q^r$. The group is compact connected and metrizable. Products and continuous functions of its finite coordinates give the linear-stage approximations. Subsequent stages are built in increasing nilsequence degree.

For degree $s\ge2$, vertically Fourier approximate each prescribed observation on its compact host. A finite collection of local sections for one frequency, multiplied by a partition of unity and normalized to have pointwise norm one, gives a vector nilcharacter; taking its inner product with any observation of this frequency leaves lower-factor coefficients. One can replace the vector by a scalar phase times a norm-one lower-profile vector: choose the phase of a coordinate bounded away from zero, selecting the coordinate using regular thresholds of the vertical-invariant squared moduli. Products of these scalarizations with zero symbol have lower profiles, by contraction of the corresponding comparison tensor with the lower vectors. For a nonzero symbol, correlation of a scalarization with any lower-profile input on an ultrafilter set would give a biased coordinate of the tensor of the nilcharacter with a lower input, contradicting the periodic bias criterion of Section~\ref{ch:orbit}. Thresholds and branches throughout may be chosen regular simultaneously for any finite or countable specified list of marginals.

Write $N^q$ for the normalized symbol complex. The tensor calculation above also gives $N^q=0$ for $q>s$: a normalized monomial has positive degree in every one of its slots. Over $\Q$ split the exact parts of this complex into pairs $D_j\to\delta D_j$, $1\le j<s$, and its cohomology into the chosen alternating representatives in arity $s$. Place $D_j$-coordinates on all increasing $j$-faces and terminal coordinates on all increasing $s$-faces with the signed flat relation on their symbolic boundaries. The resulting formal cosimplicial vector space maps isomorphically to the actual symbol space. For one unrestricted $j$-face label its dimension in arity $q$ is $\binom{q+1}{j+1}=\binom qj+\binom q{j+1}$, giving one normalized generator in degree $j$ and its boundary in $j+1$. A flat $s$-label has $\binom qs$ root-face parameters by simplex coning, giving one normalized generator in degree $s$. The normalization splitting for cosimplicial vector spaces therefore proves the isomorphism degree by degree. The decomposition into pairs remains valid for arbitrary bounded block rank by the polarization proof above.

Take scalarizations on rational bases and a factorial-denominator tower for each. These can be made exactly compatible under powers. If $w$ scalarizes a division by $m$ of the symbol already represented by $u$, then $u/w^m$ has a lower profile. A regular branch of its $m$th root also has a lower profile. Multiply $w$ by that branch. Continue down the countable towers. The terminal labels then have an old twist $\Omega$ since their signed boundary has zero symbol. Include that twist and its lower comparisons in the catalogue, as well as the mismatches between catalogue elements and their chosen basis representations. The equality $\delta\Omega=0$ holds in the lower model from $\delta^2=0$ physically.

Conditional on the lower data, the unrestricted faces and the root-incident terminal faces have joint Haar law. The independent parameter group here is the group obtained after imposing the relations among all chosen roots. For every nontrivial character of this group the corresponding Fourier word has nonzero symbol by the cosimplicial isomorphism; it has zero correlation with every bounded lower test by the bias criterion. Conditional Fourier uniqueness proves the assertion first for finitely many coordinates and then for their countable inverse limit. The other terminal faces are recovered by the cone formula and $\delta t=\Omega$. This identifies the joint law of all data, not only individual marginals. In particular each measurable cochain at a fixed stage is approximable in $L^2$ by continuous functions of finitely many coordinates. Each such coordinate came from an actual scalarization, so the approximants transfer to bounded physical observations of that degree, with simultaneous error bounds for any finite list of face pullbacks. For a globally unit observation first approximate a bounded real argument and then exponentiate. Conversely every function in the prescribed catalogue is measured on this model by the vertical decomposition and the included comparisons. All these assertions are relative to the countably generated catalogue used in the argument. Its enlargements retain previously required physical laws and identities. Section~\ref{ch:scalar} gives the additional closure rule used to detect exact classes.

\section{Joined-vertex resolutions}\label{ch:join}
A measured simplex system here has probability laws on its finite
ordered simplices; deleting vertices preserves the smaller laws.
Its cochains are measurable functions modulo null sets, with
the alternating face differential. The following hypothesis
describes the systems obtained from independent Haar base
vertices modulo common translation, independent marks on faces,
and finitely many successively twisted flat compact abelian
face-label layers. All groups are metrizable. In each layer,
conditional on all earlier data, the labels form a probability
Haar torsor for the closed labels of that degree on the entire
simplex; the twist depends only on earlier data. The face maps
restrict the labels in their inherited order. Independent face
marks take values in standard probability spaces.

For any nonempty ordered subset of anchor vertices and its
fixed old simplex, the old labels involving any other vertices
can be parametrized by independent free marks, each supported
on a nonempty subset of the other vertices. The parametrization
must commute with deletion of those vertices. We refer to this
explicit property as the anchor hypothesis. In the systems just
described, choose any one of the fixed vertices as root:
the base gives independent vertex differences from that root,
and in every twisted $j$-face layer take its root-incident
labels. They are independently Haar at every lower configuration
because restriction from flat labels to a rooted basis is an
isomorphism of compact groups, even if the root is interior
in the total order. Every other label follows by the simplex
cone identity from these labels and the prescribed twist.
The fixed simplex fixes exactly its own rooted basis. Regroup
all remaining root labels and all free marks by the subset
of unfixed vertices that they meet. This proves the anchor
hypothesis, with conditional laws independent of the values
of the anchor simplex.

Let $D^d(F)$ denote flat compact abelian $d$-face labels, with
the rooted Haar laws. Let $X'$ extend an old system $X$ by
$d$-face labels $t$ with $\delta t=\Omega$, a measurable old
$F$-valued $(d+1)$-cocycle. We use $d\ge2$. Any additional
independent face marks may be adjoined to $X$.

\subsection{Measured cochains and the two augmentations}
Let $X_q$ be the probability space of ordered $q$-simplices.  In
degree $q$ put $C^q(X,B)=L^0(X_q,B)$ with convergence in measure,
where $B$ is one of the Polish coefficient groups in use.  The face
maps preserve the simplex laws, so their pullbacks and the alternating
sum of these pullbacks are defined on equivalence classes.  A
formula imposing a predetermined vertex of probability zero has no
such automatic interpretation.  Coning will use auxiliary random
data and Fubini.  The following details also explain how to
condition on an old simplex in Theorem~\ref{join-relative}.

Condition on every label of a nonempty old simplex $S$ and choose
one vertex of $S$ as root.  At each flat extension use the labels
on the root-incident faces as coordinates.  The affine restriction
to these faces sends the conditional Haar law to product Haar,
and the cone identity recovers all unlisted labels.  Restriction
to $S$ fixes exactly the listed coordinates lying in $S$.
Group the remaining coordinates by the nonempty set of vertices
outside $S$ on which they are supported.  This is a product of
independent marks on those sets, with a deletion-compatible
parametrization.  An old label on a face crossing between $S$ and
its complement is in general a function of these parameters and
the fixed simplex.  In particular it must be retained when
evaluating $\Omega$ on such a face.

\paragraph{Erasing free marks.}
In a system consisting only of independent marks on nonempty faces,
the augmented cochain complex has the cohomology of a point.  Here
is a coning argument valid for $L^0$, including discrete coefficients.
Temporarily give each old vertex an independent uniform label in
$[0,1]$.  Bundle all types of mark supported on a face of the same
size into one standard probability space.  For faces incident to
the cone vertex, encode the tuple of labels on the old vertices of
each such face by a Borel injection into $(0,1)$.  For each size
use one random polynomial, with independent uniform real coefficients,
evaluated at these codes.  Reduce the outputs modulo one and use a
measurable sampler for the prescribed mark law.  The cone vertex
itself receives fresh data.  At distinct codes the Vandermonde map
has full row rank if the number of coefficients is at least the
number of faces.  Its output law is absolutely continuous with
respect to Lebesgue measure, also after reduction modulo one.
Consequently the joint distribution of the new data preserves
all null sets required by a fixed cochain identity.  The use of
the same polynomial ensures that deleting an old vertex preserves
the labels of surviving faces.  In finitely many degrees Fubini
chooses common auxiliary randomness for which the ordinary cone
identity $\delta h+h\delta=1$ holds almost everywhere for the
cochains under consideration.  A standard measurable parameter
independent of the marks can be retained throughout.

To remove the extra uniform vertex labels, give an old simplex
$j+1$ complete independent assignments of them and take a second
differential deleting an assignment.  At fixed old simplex this
augmented assignment complex contracts by inserting one more
assignment and applying Fubini.  Its cohomology therefore gives
back the original cochains in degree zero.  In the other order
each $j\ge0$ supplies a uniform label at each vertex, so the cone
just constructed leaves only constants.  This proves the assertion
without presupposing that adding ancillary labels preserves
cohomology.  It does not provide a bounded linear coning operator
on the entire space of equivalence classes, and none is needed.

\paragraph{Flat labels together with free marks.}
For a compact metrizable abelian group $F$ write $C^d_m(F)$ for the
product of copies of $F$ on the increasing $d$-faces of $\Delta^m$
and $D^d_m(F)$ for its closed labels.  For $d\ge1$ there is a
degreewise exact sequence
\[
 0\longrightarrow D^{d-1}_m(F)\longrightarrow C^{d-1}_m(F)
       \mathop{\longrightarrow}^{\delta} D^d_m(F)\longrightarrow0 .
\]
For $d=1$ the kernel is the diagonal group of constant vertex
labels.  The cone on a vertex proves surjectivity in all degrees.
To identify the resolution, let $M_m$ be any product of additional
independent face marks and take in bidegree $(m,j)$ the measurable
cochains on
\[
 C^{d-1}_m(F)\ \times\ D^{d-1}_m(F)^j\ \times\ M_m .
\]
In the $j$ direction use the translation action of $D^{d-1}_m(F)$
on the first coordinate.  The quotient is $D^d_m(F)$, with its
Haar law.  Choosing a measurable section on this finite-simplex
quotient identifies the action complex on each orbit with the
complex of $j+1$ independent Haar points modulo no translation.
This latter augmented complex contracts by an independent point.
This order of computation gives the cochains of $D^d(F)$ with
the additional marks.  In the $m$ direction the first and last
coordinates are free face marks, and the middle system is
$D^{d-1}(F^j)$.  Induction in $d$ erases the free marks in this
order.  For $d=1$ the middle variables are the constant tuple
$F^j$ and the first coordinate consists of independent vertex
marks.  The resulting $j$-complex is the ordinary measurable group
bar complex of $F$.  The forgetful map respects both computations.
This proves the claimed invariance upon adding free marks and gives
the resolution used to compute the flat fibre rows.

\paragraph{Reading the spectral sequence.}
For the reader who uses group cohomology only occasionally, we give the
indexing convention. For a double complex $K^{i,j}$ in the first
quadrant the total group in degree $m$ is the sum of the groups with
$i+j=m$. If the horizontal and vertical face sums commute, the total
differential on bidegree $(i,j)$ is $d_h+(-1)^i d_v$. Filter this
complex by the number of horizontal variables, retaining the summands
with $i\ge b$ in filtration $b$. The differential preserving $i$ is
the vertical one, so its cohomology gives the first page. The next
differential is induced by $d_h$, and its cohomology is the second
page. This is a way to compute which parts of a vertical cocycle can
actually occur as the first component of a total cocycle.

For instance, let $v$ be a vertically closed component in filtration $i$.
If $d_hv$ is vertically exact, choose a correction $w$ in filtration
$i+1$ that cancels this first error. The remaining error begins in
filtration $i+2$ and gives the class $d_2[v]$. Changing $w$ changes
the error by a class already factored out. Repeating the argument gives
the bidegree rule
\[
              d_a:E_a^{i,j}\longrightarrow E_a^{i+a,j-a+1}.
\]
Thus an entry in column two can be hit by $d_2$ only from column
zero, and by no later differential. Since a fixed total degree has
finitely many columns, the surviving entries are the successive
quotients of a finite filtration of total cohomology. To show that
explicit cocycles span total cohomology it suffices to subtract a
representative at the first filtration where the class is visible and
continue in strictly higher filtrations. A splitting of that filtration
is unnecessary. In this paper the arrays and their two augmentations
are built explicitly. For the general double-complex construction see
\cite[Chapter 5]{Weibel}.

\paragraph{The relative rows.}
In the joined array with $i+1$ horizontal and $j+1$ vertical
vertices, first condition on the full vertical simplex with its new
labels.  The horizontal augmentation just proved recovers
$C^\bullet(X',B)$.  In the other order fix the old horizontal
simplex with anchor $a$.  Subtract
$\Omega(a,v_0,\ldots,v_d)$ from the new vertical labels.  Its
vertical differential is exactly the old twist on the vertical
simplex.  The law now consists of a flat vertical label system
independent of the old conditional free marks.  Moving the anchor
from $a$ to $b$ changes the subtraction by a vertical coboundary,
given up to sign by $\Omega(a,b,v_0,\ldots,v_{d-1})$.  This fixes
the flat character classes and their integral Bocksteins.  Their
integral products generate the required rows.  The result is the
constant coefficient system on the second page in
Theorem~\ref{join-relative}.  This argument uses conditional
products even when the original twist has no continuous section.

Where the fibre cohomology is countable, the coboundaries are an
analytic subgroup of countable index in the Polish group of
cocycles.  They are open there by the Baire category theorem and
Pettis's theorem.  The differential onto this subgroup is a
continuous surjective homomorphism of Polish groups and has a Borel
section.  One can therefore choose primitives measurably in the
fixed horizontal parameters.  The constant degree-zero row is
handled directly.  This distinction matters for real and circle
coefficients.

\begin{theorem}\label{join-relative}
Suppose $X$ satisfies the anchor hypothesis. The following
first-quadrant comparison computes the integral cohomology
of $X'$:
\[
 E_2^{i,j}=\Hs^i(X,\Hs^j(D^d(F),\Z))
       \quad\Longrightarrow\quad \Hs^{i+j}(X',\Z)
\]
in every bounded degree range in which the fibre cohomology is
countable discrete and generated additively by products of
Bocksteins of $d$-face characters. For circle coefficients on the corresponding rows, use the character
identification and the module action by integral cup products. The differential
on a degree-$d+1$ integral fibre character is its transgression
$\pm\beta[\Omega_t]\in\Hs^{d+2}(X,\Z)$. The comparison is natural for base pullbacks. With integral coefficients it is multiplicative for the two Alexander--Whitney products, and it respects the integral module action on circle coefficients. Adjoining only independent
free face marks to $X$ induces an isomorphism on cohomology.
\end{theorem}
\begin{proof}
Use in bidegree $(i,j)$ the full old simplex on $i+1$ horizontal
vertices followed by $j+1$ vertical vertices, and the new
labels on the all-vertical subsimplex only. Conditional on the
old simplex these labels have their prescribed law. Delete
horizontal and vertical vertices in the two respective
directions. The two face sums commute before the usual
total sign. All face restrictions preserve the joint laws.

Take horizontal cohomology first. Conditional on the entire vertical
$X'$-simplex, the horizontal complex is the augmented free-mark complex
calculated above. Its cohomology leaves precisely the vertical cochains
on $X'$. Thus the total complex computes the claimed target. Taking
vertical cohomology first instead gives the flat fibre rows, by the
explicit untwisting at a horizontal anchor and the free-face resolution.
The preceding change-of-anchor and parameter-selection arguments identify
the horizontal cochain differential on those rows with the one on $X$
with the displayed constant coefficients. This proves the formula for
$E_2$ and also proves the assertion about forgetting free marks.

For the transgression let $I_v,I_h$ place a base cochain
on the all-vertical and all-horizontal simplices. The bar
prism $P$ satisfies $dP+P\delta=I_h-I_v$ on old cochains.
Indeed for a degree-$m$ cochain use in every bidegree
$i+j=m-1$ its evaluation on all $m+1$ joined vertices,
with coefficient $(-1)^{i+1}$ for the total differential
$d_h+(-1)^i d_v$: interior horizontal and
vertical deletions cancel and the two unpaired boundaries
are the two inflations. In bidegree $(0,d)$ the term
$P\Omega_t$ is precisely $-v_a$. Thus $I_v t+P\Omega_t$ is
a total circle primitive with leading flat character after
the preceding trivialization. For the integral calculation
lift its components to real cochains, take the total
differential and subtract $I_h\widetilde{\Omega_t}$.
The result is integral, its leading vertical class is
the Bockstein of the flat character and its total differential is
$-I_h\beta\Omega_t$. The usual front and back face
Alexander--Whitney products in both directions give the
multiplicative statement, with their usual total sign.
\end{proof}

\subsection{Low rows and connected bases}
Suppose $\widehat F$ is a countable rational vector space.
Through degree $2d+1$ for $d\ge2$, the only positive
integral fibre group is $\widehat F$ in degree $d+1$.
Indeed the free-face resolution in the preceding proof has
columns with the integral cohomology of $D^{d-1}(F^i)$.
Its first character row has normalized contribution only in
column one. The first row of products is in degree $2d$
and its positive normalized entries begin in column one;
in that column the map to column two is polarization when
the generators have even degree and exterior polarization
when they have odd degree. Both are injective over $\Q$.
Induction starts at $BF$, whose integral cohomology is
the symmetric algebra on degree-two characters by finite
torus comparison and continuity. More explicitly, all
subsequent rational fibre rows are the graded symmetric
algebra on $\widehat F$ in degree $d+1$: at each iteration
the horizontal complex on weight $k$ is the graded symmetric
summand of the $k$-fold tensor of the linear bar functor
$i\mapsto(\widehat F)^{\oplus i}$. Cosimplicial
Eilenberg--Zilber puts its normalized cohomology in column
$k$, changing symmetric into exterior or conversely by
the permutation sign. The bar multiplication identifies the
resulting shuffle products with the ordinary graded
symmetric products, with nonzero factorial factors over
$\Q$. All positive entries after normalization lie on
the one ray $(k,kd)$, so no higher differential connects
them. Row zero gives $\Z$ in degree zero; each positive
row is rational. This argument applies weightwise in any
fixed degree range. The positive real fibre cohomology
is zero by the same resolution starting with compact-group
real acyclicity. In particular circle cohomology has its
first nonconstant row in degree $d$.

For a tower beginning over a compact connected abelian $BK$
and using only such layers of degrees $\ge2$, one also has
$\Hs^1(X,A)=0$ for any countable discrete rational vector
space $A$: it holds for $BK$ since measurable homomorphisms
to the discrete group are continuous and hence zero. A
new $d$-layer does not change it by the comparison, since
flat fibre positive cohomology begins in degree $d+1$
for $A$ coefficients as well. A finite-torus comparison
and the same normalized rows prove this last assertion
with $A$ as the constant degree-zero coefficient.
Consequently the indicated low-degree edge exact sequence
gives naturally
\[
 \Hs^{d+1}(X',\T)
       =\Hs^{d+1}(X,\T)\big/\{\,[\Omega_t]:t\in\widehat F\,\}.
\]
Indeed the only other total slots are $(1,d)$, zero by
the connected-base assertion, and $(0,d+1)$, zero by the
flat group computation. The only incoming differential to
the base slot is the stated transgression.

\section{A commutative cochain model}\label{ch:hirsch}
Consider the measured tower of Sections~\ref{ch:symbols} and~\ref{ch:join}. Its base $BK$ has countable rational character space $R$, and its higher compact label groups $F$ also have countable rational duals. At a degree-$d$ extension $X'\to X$, $d\ge2$, the $F$-labels $t$ have conditional Haar law subject to $\delta t=\Omega$ on each $(d+1)$-face. Independent proper-face marks can be included at every stage.

\subsection{Coefficients, products, and comparison}
There are three computations behind the use of rational polynomial
forms.  First, for a compact connected abelian $F$ with countable
rational dual $E$, the integral measurable cohomology of $BF$ in
positive degrees is the positive part of $\operatorname{Sym}(E[2])$.
At a finite torus quotient this is the usual calculation of its
classifying space by \cite[Theorem E]{AM}.  Continuity for
discrete coefficients takes the direct limit over finitely generated
subgroups of $E$ by \cite[Theorems B and C]{AM}.  For discrete
rational coefficient space $D$ the same
calculation tensors with $D$.  With real coefficients in their
usual topology, compact-group real acyclicity gives zero in
positive degrees by \cite[Theorem A]{AM}.  Averaging an arbitrary real $L^0$ cochain
would require integrability and does not by itself establish
that vanishing.

Second, in the flat-face resolution a row of weight $k$ is a
graded symmetric summand of the $k$-fold tensor of the linear
bar functor $i\mapsto E^{\oplus i}$.  This summand splits by
averaging over the symmetric group, since its positive coefficients
are rational.  In this calculation first identify the actual
horizontal cofaces: the addition and projection maps on Haar
variables preserve the laws, and induce the corresponding maps
on the character Bocksteins and their products.  The resulting
algebraic row extends to a cosimplicial vector space by inserting
zero in the linear functor.  Normalization is applied to this row.
Insertion of an identity in a compact Haar variable, or repetition
of a vertex, can be singular on the original $L^0$ cochains.
Likewise the erasing substitutions in Theorem~\ref{symbols-symbols}
act on exact symbols through their periodic lower presentations.
The normalized linear functor has cohomology only
in column one.  Eilenberg--Zilber puts the weight-$k$ contribution
in column $k$, with the permutation sign contributed by these $k$
odd column degrees.  Thus passage from $D^{d-1}$ to $D^d$ shifts
the generator degree by one and changes its parity.  The surviving
positions $(k,kd)$ support no higher differential.  Shuffle
multiplication recovers the graded symmetric cohomology algebra on
$E[d+1]$.  The same argument gives the cohomology with $D$ and
propagates positive-degree real vanishing.  In passing to a twisted
stage one compares the integral and discrete rational spectral
sequences.  Their $(0,0)$ groups are $\mathbb Z$ and $\mathbb Q$;
this spot has neither a source nor a target of a differential.
All positive-total-degree comparisons are isomorphisms.

Third, the exponential sequence yields
\[
 \beta:H^q(X,\mathbb T)\ \simeq\ H^{q+1}(X,\mathbb Z)
 \qquad(q\ge1).
\]
Surjectivity uses $H^{q+1}(X,\mathbb R)=0$ and injectivity uses
$H^q(X,\mathbb R)=0$.  The constants in degree zero are retained
as $H^0(X,\mathbb T)=\mathbb T$.  The integral and rational cochain
complexes have their Alexander--Whitney products.  Circle cochains
are a module for cup multiplication by integral cochains.  A product
of real lifts used in a physical formula is formed before passing
to the circle, with its independence of lifts verified in that
formula.  This avoids any need for a multiplication of two arbitrary
circle coefficients.

The polynomial forms in Section~\ref{ch:hirsch} have rational
coefficients on each finite barycentric simplex, depending
measurably on its labels.  The allowed polynomial and its degree
may depend on those labels.  Whitney extension, integration and
the Dupont homotopy are natural under face inclusions; they are
defined on equivalence classes with the given simplex laws.
Integration identifies the cohomology rings.  An equality between
ordered defining systems such as $d\Omega=-\Omega^2$ requires
more information than equality of cohomology rings.
The associative comparisons of Lemma~\ref{lie-comparison} and
the lift in Lemma~\ref{lie-lift} transport that defining system
before the spanning argument of Theorem~\ref{lie-detection}.

\begin{theorem}
The tower has a rational commutative differential graded algebra model.
Start with $S(BK)=\operatorname{Sym}(R[2])$, with zero differential.
At the indicated stage put
\[
 S(X')=S(X)\otimes\operatorname{Sym}_{\rm gr}(\widehat F[d+1]),
 \qquad d z_\lambda=g_\lambda,\quad
 [g_\lambda]=-\beta[\lambda\Omega]\in H^{d+2}(S(X)).
\]
Choose a rational basis and extend choices of representatives linearly.
The symbol $[k]$ puts a generator in cohomological degree $k$.
The model gives the measured integral cohomology in every positive
degree. For each $q\ge1$ the exponential connecting map identifies measured circle cohomology in degree $q$ with measured integral cohomology in degree $q+1$.
Its filtration by old degree induces the joined-vertex edge map.
\end{theorem}

\begin{proof}
Let $\A(X)$ consist of measurable assignments of rational polynomial forms on each barycentric simplex, compatible almost everywhere on its ordered faces. Products and differentials act fibrewise. Let $C(X)$ be the measured rational cochains. Integration and the Whitney map give $\A(X)\to C(X)\to\A(X)$. The Whitney map sums over all ordered faces of the cochain degree, multiplying the elementary Whitney forms by their cochain values. The Whitney--Dupont contraction \cite{Dupont} is natural under face inclusions. Its barycentric substitutions and integrations in a polynomial parameter preserve rational coefficients, measurability, and equality almost everywhere. Thus integration is a quasi-isomorphism. The simplicial de Rham product comparison gives the ordinary Alexander--Whitney cup product on cohomology. Applying the contraction in both variables gives the comparison on bisimplices.

The joined-vertex resolution computes the flat fibre cohomology with
discrete rational coefficients as the graded symmetric algebra on
$\widehat F[d+1]$. This follows by the normalized free-face
resolution, starting at $BF$. It applies also with a countable discrete
rational coefficient space $V$, giving that algebra tensored with $V$.
Indeed the finite-torus base has finitely many cells in every degree;
continuity for compact inverse limits with discrete coefficients \cite{AM}, then
the free-face resolution weight by weight, preserve this formula.
The base $BK$ has the analogous formula with $R[2]$. Inducting with
the relative comparison shows $H^*(X,V)=H^*(X,\Q)\otimes V$.
The same comparisons for $\Z\to\Q$ are isomorphisms in positive
degree at $BK$ and on every flat fibre, since the positive rows are
rational. The constant row at a subsequent stage uses the previous
comparison. Thus the positive-degree groups remain unchanged. The
positive-degree real groups vanish by the corresponding real
resolution from compact-group real acyclicity. This gives the asserted
integral and circle identifications.

Choose closed representatives of a basis of $R[2]$ in $\A(BK)$.
The polynomial ring on them maps quasi-isomorphically by the base
calculation. Suppose a quasi-isomorphism $\phi:S(X)\to\A(X)$ has
already been chosen. For an added basis character put, using real
measurable lifts,
\[
        D=\delta\widetilde{\lambda t}-
                \widetilde{\lambda\Omega},\qquad
        \delta D=-\beta(\lambda\Omega).
\]
This is an integer cochain. Modify its rational Whitney form by the
pullback of an old rational form so that its differential becomes
exactly $\phi(g_\lambda)$. The adjustment exists by the inductive
quasi-isomorphism and by the equality of the two old cohomology
classes. Send $z_\lambda$ to this form; call the extension $\phi'$.

To compare filtrations, take product-simplex forms on the joined
bisimplicial system. Its $(i,j)$ data consist of old labels on
$i+1$ horizontal and $j+1$ vertical vertices together and new
labels only on the vertical simplex. Horizontal contraction
identifies its total cohomology with $H^*(X')$. Filter these forms
by horizontal differential-form degree. Integration over each simplex variable
and the iterated Whitney map preserve horizontal degree: a horizontal
$i$-form is integrated over the horizontal $i$-simplex. They are
filtered chain maps to and from the ordinary joined bicomplex with
its column filtration. Their composite there is the identity. On
forms the double contraction has homotopy equal to the vertical
Dupont homotopy plus the horizontal Dupont homotopy composed with
the vertical Whitney projection, with the usual tensor signs.
The former preserves the horizontal filtration and the latter
lowers it by one. Consequently the two composites induce the
identity on the second pages (a chain homotopy losing one filtration
step vanishes on $E_2$). This identifies the second page, without
taking parameter-dependent primitives of forms, with the previously
computed $E_2^{i,j}=H^i(X,\Q)\otimes H^j(D^d(F),\Q)$ of the ordinary
joined complex. For this calculation one can take forms separately
polynomial in the two variables with measurable coefficients; all
pointwise operations above preserve this condition and commute with
faces in the unused variable.

The vertical and horizontal placements of old forms are related by a
commutative algebra homotopy. On $\Delta^i\times\Delta^j\times[0,1]$
evaluate the old form on the joined simplex at barycentric weights
$(s h_0,\ldots,s h_i,(1-s)v_0,\ldots,(1-s)v_j)$. At $s=0$ this
gives the all-vertical placement and at $s=1$ the all-horizontal
placement. Extend this homotopy over a new free generator by taking
its constant-in-$s$ initial vertical form plus the parameter
Poincar\'e operator applied to the homotopy on $\phi(g_\lambda)$.
The differential agrees with the prescribed homotopy by the interval
contraction identity. Independent generators may be treated
separately and the extension is multiplicative. The endpoint is
filtered for the old-degree filtration of $S(X')$, assigning new
generators filtration zero. Its leading fibre cohomology on a new
generator is the Bockstein of the flat character: at a single fixed
horizontal vertex untwist using $\Omega(a,v_0,\ldots,v_d)$.
The difference from the flat Bockstein is, modulo a vertical
coboundary, a closed cochain in the old conditional free marks.
Those marks have zero positive-degree cohomology by the anchored
resolution. The prism term and the earlier adjustment are both old
forms, and hence preserve this identification.

On the second pages the endpoint is the tensor product of the
inductive base isomorphism and the free graded algebra on these
fibre Bocksteins. Thus it is an isomorphism. First-quadrant
comparison proves that $\phi'$ is a quasi-isomorphism and identifies
the edge map as claimed. Forgetting additional independent marks
induces a quasi-isomorphism by the same comparison with just the
constant fibre row.
\end{proof}

\manuscriptpart{The arithmetic of the spatial characters}
\section{Integral right reduction of ordered cup words}\label{ch:raw}
Let $A=\F_p^r$, with $r$ fixed, and write $u_i(s)$ for the centred
real lift of $s_i/p\bmod 1$. An atom $a$ consists of an ordered
list of distinct spatial indices $I=(i_1,\dots,i_l)$ and an
integer $c=c_p$, of arbitrary size. Give it weight $l$ and set
\[
 R_a(s_1,\dots,s_l)=c\sum_{\sigma\in S_l}\mathrm{sgn}(\sigma)
                 \prod_{j=1}^l u_{i_{\sigma(j)}}(s_j).
\]
For $l=1$ this includes the unrestricted scalar Fourier frequencies.
Use the ordinary inhomogeneous bar differential $d$ and the ordered
Alexander--Whitney cup product. A profile of degree $j$ means
approximation in normalized chordal $L^2$, at each fixed accuracy,
by periodic polynomial nilsequences of degree $j$ and bounded
complexity. For a bounded real function use ordinary $L^2$.
We work along an arbitrary extracted sequence of primes.
Only the degrees and the number of input indices enter the
filtrations below.

\begin{theorem}\label{raw-main}
For every finite list of atoms and a cutoff in total weight there
are bounded real cochains $B_w$ indexed by their nonempty ordered
words, in arity $n=\wt(w)$, with the following properties.
\begin{enumerate}
\item $B_w\bmod1$ is a scalarization of one degree-$n$ symbol
up to a degree-$(n-1)$ profile. It vanishes on erasing any
argument. Its bar differential has a degree-$(n-1)$ profile.
The real lift $B_w$ has a degree-$n$ profile.
\item Resolve the common spatial anchor by adjoining absolute
anchor vertices. Restrict their spatial circle coordinates to a
box of diameter less than $1/4$ in a single real chart.
On the resulting simplex laws there are bounded integral cochains
$\Omega_w$ on the weight-$n$ stage in arity $n+1$ such that
\[
        dB=B\Omega,\qquad d\Omega=-\Omega^2,
\quad B=1+\sum_w B_wX_w,\quad \Omega=\sum_w\Omega_wX_w .
\]
Here $X_a$ has cohomological degree $-\wt(a)$ and products use
the graded tensor sign. On this fibre the Bockstein of the
old twist $d(B_w\bmod1)$ has representative
$(\Omega^2)_w$ on the weight-$(n-1)$ stage.
For a singleton, $\Omega_a$ is the Bockstein representative of
the closed class $R_a\bmod1$ on the fibre.
\end{enumerate}
\end{theorem}

\paragraph{Why integer parts occur.}
Take one coordinate, write its centred lift as $u(s)$, and let $c$
be a large integer. In a second, independent slot one may have to
observe $u(t)\lfloor c u(s)\rfloor\bmod 1$. An $L^2$ approximation
to $u(s)$ of a given accuracy says little about its value after
multiplication by $c$. The construction below records the integer
$\lfloor c u(s)\rfloor$ in the lattice element used to put the orbit
point in a fundamental domain. Only \emph{after} this exact operation
is a discontinuous bounded observation smoothed. The distinction
allows the integer $c$ to vary with the prime while keeping the
nilmanifold and the accuracy of the final bounded observation fixed.

\subsection{Integer factors}
We use an integer class $\mathcal I_h$. Integer constants,
regardless of size, lie in $\mathcal I_0$. Sums take the maximum
weight and products add weights. Given $D\in\mathcal I_h$ on old
slots and a spatial coordinate $u$ on a fresh slot, allow
$\lfloor uD\rfloor\in\mathcal I_{h+1}$. Assign all integers
produced using these rules their indicated weights. The circle
observation $uD\bmod1$ has a single degree-$(h+1)$ scalarization
up to lower profiles. We recall the construction because multiplying
a discontinuous approximate integer by an unbounded coefficient
would be invalid here.

\paragraph{A coordinate construction of the floor.}
Keep the following induction data for an integer expression of
weight $h$.  The old host $G$ has global real coordinates $y_i$ of
positive integer weights $d_i\le h$, identity at $0$, and lattice
$\Gamma$ given by integer coordinates.  The $i$th product and inverse
coordinates are integer-coefficient polynomials of weighted degree
at most $d_i$.  Write $G_b$ for vanishing of all coordinates of
weight below $b$.  The physical motion is a homomorphism $t$ from
the integer cover of its input slots, with $p$-shifts in $\Gamma$.
There is an integer-coefficient polynomial $F$ of weight at most
$h$ such that
\[
             F(t(\mathbf s)y)=F(y),\qquad D=F(\gamma).
\]
Here $\gamma$ is the right multiplier reducing $t(\mathbf s)$
into the chosen fundamental region.  Constants start on the trivial
group with their constant polynomial.  Addition and multiplication
use the direct product of the two hosts, with polynomials $F_1+F_2$
and $F_1F_2$.  Their weights are at most $\max(h_1,h_2)$ and
$h_1+h_2$ respectively.  Input slots may overlap, since a pair of
homomorphisms on the same input is a homomorphism to the direct product.

Let $\mathcal P_h$ be the real polynomial space on $G$ spanned
by $y^\nu$ of weight $|\nu|_d=\sum_i d_i\nu_i\le h$, and let
$\mathcal P_h(\mathbb Z)$ be its integer coefficient lattice.  Left
substitution $\rho(k)M(y)=M(ky)$ satisfies
$\rho(k_2)\rho(k_1)=\rho(k_1k_2)$.  The new group law is
\[
 (X,M,g)(Y,N,k)=(X+Y,\,\rho(k)M+N,\,gk).
\]
The reversed composition order proves associativity.  The inverse is
$(-X,-\rho(g^{-1})M,g^{-1})$.  Use weights one on $X$, $d_i$ on
the old coordinates, and $h+1-|\nu|_d$ on $M_\nu$.  Indeed
\[
   [y^\nu](ky)^\alpha\in\mathbb Z[k_1,\ldots,k_{\dim G}],
   \qquad
   \deg_k [y^\nu](ky)^\alpha\le |\alpha|_d-|\nu|_d
\]
in weighted degree, with zero coefficient if the bound is negative.
This follows by expanding the old coordinate laws.  Multiplication
by $M_\alpha$ gives weight at most $h+1-|\nu|_d$.  The inverse obeys
the same bound by the old inverse formula.  In particular substitution
by a level-$b$ element minus the identity lowers polynomial weight
by at least $b$, since every surviving term contains a nonzero
coordinate of the substituting element.  The vanishing subgroups
give a filtration because any commutator coordinate vanishes when either
input is the identity, so for inputs of levels $a,b$ it can first
be nonzero at weight $a+b$.  The lattice is
$\mathbb Z\times\mathcal P_h(\mathbb Z)\times\Gamma$.  It is a
subgroup by the product and inverse formulas, and is cocompact by
the right reduction below.  The simply connected nilpotent group,
lattice and filtration depend only on the old coordinate system and $h$.

Use $X=s_i/p$ on the integer cover of the fresh slot.  The new
physical motion is
\[
       (\mathbf s,s_i)\longmapsto (X,XF,t(\mathbf s)).
\]
It is a homomorphism because $\rho(t(\mathbf s))F=F$.  Every
$p$-shift goes to the new lattice, since $F$ has integer coefficients.
Its projection to the right lattice quotient is therefore periodic
and is a polynomial orbit for the displayed filtration.  Given the
old right multiplier $\gamma$, take the new one to be $(k,P,\gamma)$,
where
\[
 k=-\lfloor X+1/2\rfloor,\qquad P(1)=-\lfloor XF(\gamma)\rfloor .
\]
Here $1$ denotes the identity of $G$, so $P(1)$ is the constant
coefficient.  Right multiplication leaves the module polynomial
$X\rho(\gamma)F+P$.  Choose every other integer coefficient of $P$
to put its corresponding real coordinate in an interval of length
one.  On an arbitrary group point reduce the old factor first,
then translate the substituted module coefficients and $X$ into
their intervals.  This gives the unique half-open representatives.

The new reducing polynomial is
\[
             F'(Y,N,k')=YF(k')-N(1).
\]
It has integer coefficients and weight at most $h+1$.  On left
multiplying by a physical point $(X,XF,t(\mathbf s))$, its two
extra terms are $XF(k')$ and $-(\rho(k')XF)(1)$, which cancel.
On the chosen right multiplier it gives
\[
 F'(k,P,\gamma)
    =\lfloor XF(\gamma)\rfloor-\lfloor X+1/2\rfloor F(\gamma)
    =\lfloor uD\rfloor,\qquad u=X-\lfloor X+1/2\rfloor .
\]
The reduced constant module coordinate is $\{XF(\gamma)\}=\{uD\}$.
An arbitrary integer coefficient in $F$ enters the physical motion
and the next reducing polynomial.  The coordinate laws and the
observer on the fixed host are independent of these coefficients.

\paragraph{The chart for the phase.}
Write $\Psi$ for the exponential of the reduced constant module
coordinate.  Translation by a constant module polynomial acts on
$\Psi$ through its standard circle character.  For $h\ge1$ this
coordinate spans the last filtration group.  For $h=0$ the host
is abelian and $\Psi$ is the character trivial on the extra $X$
coordinate.  Choose a norm-one vector nilcharacter $\chi$ of this
frequency on the fixed host using finitely many local sections and
a partition of unity.  The vector $\Psi\overline\chi$ descends to
the lower quotient.  Its section discontinuities must be treated
on the actual orbit.

Reduce old coordinates first and then new module coefficients as
above.  For unused coordinate cuts choose points with zero mass in
each of the finitely many limiting circular marginals, including
the prescribed erased-slot laws.  The fresh centred coordinate is
zero or uniform on the $p$-grid.  Every forced constant-module
cut in an earlier node was a floor at zero.  Given the old slots
at that node its value was $\{uD\}$ with an integer $D$ independent
of its fresh slot.  Its conditional law is either uniform on the
$p$-grid or concentrated exactly at zero.  Thus removing the strip
$(1-\eta,1)$ costs at most $\eta+1/p$, including the erased-slot
laws.  Keep the endpoint zero.  For unused cuts a sufficiently
small strip has arbitrarily small limiting mass.  The old cuts
can be chosen before the new unused ones because old reduction
is independent of the new module.  The resulting section in the
lower quotient has compact coordinate range and is continuous on
its image since the closed coordinate intervals identify no opposite
endpoints.  The descended bounded vector has a continuous extension
from this compact image coordinate by coordinate, and the extension
can be approximated uniformly by Lipschitz functions.  This gives
the lower profile on all specified marginals.  To express $\Psi$
as a chart of $\chi$ times a unit lower profile, choose a component
whose modulus is bounded away from zero using regular thresholds
in the lower quotient, and divide the corresponding lower component
by that modulus.  The identity
$\Psi=\sum_j\chi_j(\Psi\overline{\chi_j})$ gives the vector
formulation.  The bounded real fractional part on the current node
is obtained by smoothing its circle cut in $(1-\eta,1)$ by the same
conditional grid estimate.

\paragraph{Two floors in coordinates.}
For a constant $c$ the first host is $(x,z)\in\mathbb R^2$, the
motion is $(x,cx)$ and the reducing polynomial is $F(k,l)=ck-l$.
At the second floor write the module polynomial
$M=a+b\,y_x+d\,y_z$.  Left substitution by $(k,l)$ changes its
constant coefficient by $bk+dl$.  The variables $b,d$ have level
one and $a$ has level two.  The fresh motion has $a=0,b=cX,d=-X$,
so the shift in its constant coefficient is $X(ck-l)$.  This fixes
the side and sign of the substitution in the first nonabelian case.

For clarity, a scalarization of a single symbol is a circle chart of
a norm-one vector nilcharacter, multiplied by a unit lower profile.
Degree strictly below the stated bound is allowed, with zero symbol.
Products of phases of this type use the tensor of their nilcharacters.
Bounded integer gates will act on a circle phase by separating their
finitely many exact integer levels.

\begin{lemma}\label{raw-product}
Let $D\in\mathcal I_s$ and let $u_1,\dots,u_l$ be on distinct
fresh slots. Put $m_0=D$ and $m_j=\lfloor u_jm_{j-1}\rfloor$.
There is an exact real identity
\[
 D\prod_{j=1}^{l}u_j=m_l+
     \sum_{j=1}^{l}\{u_jm_{j-1}\}\prod_{b>j}u_b .
\]
The sum is uniformly bounded. Its first $l-1$ summands have
profiles of degree at most $s+l-1$ and its last summand modulo
one is a single degree-$(s+l)$ scalarization up to lower profiles.
\end{lemma}
\begin{proof}
Substitute $u_jm_{j-1}=m_j+\{u_jm_{j-1}\}$ successively.
The bounded real factors have degrees $s+j$ and one, respectively.
The preceding construction identifies the top character in the
only term where $j=l$.
\end{proof}

For example, with two fresh slots the real identity of the preceding
lemma is
\[
 D u_1u_2=
 \lfloor u_2\lfloor D u_1\rfloor\rfloor
 +\{u_2\lfloor D u_1\rfloor\}
 +u_2\{D u_1\}.
\]
The first term disappears modulo one; the last involves only bounded
observations from the earlier stage and the fresh linear coordinate.
The middle term contains the possible new degree. In an ordered word
the apparently harmless first term becomes the integer multiplier for
the next slot. Discarding it before the word is complete would change
the phase. The right reduction in the next paragraph performs this
bookkeeping at every weight at once.

\subsection{Right reduction and erasures}
Work in the associative algebra of real bar cochains tensored
with the weight-truncated free tensor algebra on the $X_a$. Form
$V=1+\sum_a R_aX_a$. Construct an integral series
$U=1+\sum_w U_wX_w$ by requiring each coefficient of $B=VU$,
except the constant, to lie in an interval of length one
containing zero in its interior. In detail, for $w=av$ let
$S_w=(-1)^{|a||v|}R_a\cu U_v$, $U_{\varnothing}=1$, and choose
$U_w$ to be the integer for which $B_w=S_w+U_w$ belongs to
that interval, taken half open. For a singleton use $|v|=0$.
Choose the endpoints modulo one to avoid atoms of the limiting
laws of $S_w\bmod1$, both on the full simplices and on any of
the finitely many erasures. This is possible by subsequence
extraction, one word at a time, before treating longer words.
The same construction works on a countable catalogue by
diagonal extraction. An infinite union of the chosen intervals
is never used in a finite calculation.

Prove by induction the following exact integer representation:
\[
 U_v=M_v+\sum_j g_{v,j}D_{v,j},\qquad
 M_v\in\mathcal I_s,\quad D_{v,j}\in\mathcal I_{s-1},
 \qquad s=|v|>0 ,
\]
where the $g_{v,j}$ are uniformly bounded integer gates with
degree-$s$ profiles. It suffices to enlarge the number of terms
by a bounded function of the construction tree. Apply
Lemma~\ref{raw-product} to each determinant monomial times $M_v$
and times each $D_{v,j}$, absorbing $c$ into its integer argument.
Extract the deterministic final integers $m_l$. Those coming
from $M_v$ have weight at most $s+l$; those from $D_{v,j}$
have weight at most $s+l-1$ and retain the old bounded integer
gate. The sum of all remaining real terms $H_w$ is bounded
uniformly in the coefficients $c$. It has degree $s+l$.
Modulo one the ungated top terms are products of the stated
single circle characters, one for each determinant permutation
with its sign. The other terms have degree at most
$\max(s,s+l-1)=s+l-1$, including each term with a gate.
Thus $S_w\bmod1$ is a single top scalarization up to lower
profiles. Its chosen lift $B_w$ has degree $s+l$ by regularity
of its cut. Subtracting the extracted final integers in
$U_w=B_w-S_w$ leaves the additional gate $B_w-H_w$, a
bounded integer with degree-$(s+l)$ profile. Its accompanying
integer factor is $1$. The same proof with $M_{\varnothing}=1$
and no gates starts the induction.

The formula for $S_w$ and the interval containing zero give
$U_w=B_w=0$ on erasing a slot, by induction. All the preceding
profile statements hold on these erasures with the same symbol
representatives: the fresh arguments still used in an interior
floor are uniform or fixed at zero and the outer cuts were
chosen for all the erasure laws. The pullback of the top symbol
to any erased slot is consequently zero by the symbol bias
criterion. By the polarization in Theorem~\ref{symbols-symbols}, a degree-$n$ symbol
on $n$ slots with this property has multidegree $(1,\dots,1)$.
Each additive defect in one slot is therefore of degree at
most $n-1$. Expanding the merged-slot terms in its bar differential
and cancelling the endpoint terms proves the last assertion in
part 1 of the theorem. This argument needs no alternating
assumption on the original word.

\subsection{The fibre identity}
At a finite prime take a Haar starting point in the $r$ spatial circle coordinates and add the actual $p$-grid partial sums of the bar increments. On the event that all absolute coordinates lie in the box, each centred $u_i$ is exactly the difference of the real vertex coordinates in that chart. For each fixed simplex dimension $b$ the event has measure tending to the $(b+1)$st power of the box volume, by grid equidistribution and the null boundary of the box. In particular we may impose this condition before multiplying by the possibly unbounded $c_p$. Thus $du_i=0$ there,
and the real cup derivation gives $dV=0$. All power series have
constant term one where inverted, so the inversions are finite
at every specified word. The exact identities on those simplices give
\[
           B^{-1}dB=U^{-1}dU=:\Omega,\qquad d\Omega=-\Omega^2 .
\]
Each coefficient of the first expression is uniformly bounded
and is measured on the weight-$|w|$ stage by the real profiles
just proved and the face substitutions. The second expression
is integer pointwise. These two descriptions pass simultaneously
to the small-box limit, since conditioning on these spatial
vertices in any fixed arity has bounded density with respect
to the physical law with one additional uniform root. Thus
integrality survives. The exact equation
\[
       d B_w=\Omega_w+((B-1)\Omega)_w
\]
supplies the bounded real lift $((B-1)\Omega)_w$ of the
old circle twist on the small-box fibre. It involves only
proper subwords. Its differential is $-d\Omega_w=(\Omega^2)_w$,
as asserted. In the singleton case $dB_a=\Omega_a$.
The small-box restriction induces a cohomology isomorphism
by the joined-simplex comparison in Section~\ref{ch:lie}.
The computation therefore identifies the actual restriction
of each transgression to the resolved anchor fibre.

\section{Detecting the first omitted Lie brackets}\label{ch:lie}
A bounded real series obtained by integral right reduction gives
an associative defining system. We show how its deconcatenation
obstructions span every bracket in the relative free Lie calculation.
This argument handles arbitrary positive weights on the letters.
We specify the required model and physical inputs; no assertion
identifying the spatial model with the relative free Lie algebra
is needed to prove the comparison itself.

\paragraph{Localizing absolute anchors.}
In the resolution over the spatial characters, each vertex has
an absolute compact anchor.  Restrict each anchor to the inverse
image of a box of positive measure in one real chart of the
spatial torus.  Use independent conditional vertex laws there.
To compare this restriction with the unrestricted cohomology,
join vertices of both kinds and place all labels, in each layer,
on their entire joined simplex.  On fixing one nonempty simplex,
the complementary old vertices have their original independent
laws of the specified kind.  All remaining face variables are
free marks by the rooted parametrization.  The free-mark
augmentation computes the mixed array by either its unrestricted
or its restricted edge.  Functoriality under restricting one
kind of vertex identifies the resulting isomorphism with
restriction.  Positive measure makes this map on $L^0$ cochains
well-defined in every finite arity.  It is essential here that
these are absolute anchor vertices in the resolved system.
Setting all spatial increments to a prescribed value can be a
singular substitution on measured cochains.

For two weight-one letters the old deconcatenation obstruction
is represented, with the grading signs, by the product
$\Omega_a\smile\Omega_b$.  At larger weight the coefficient is
the sum over all proper deconcatenations of a word.
Three facts enter separately in using this formula.  The bounded
physical lifts in Theorem~\ref{raw-main} make the ordered identities
available on the localized resolution.  The associative model
comparison preserves their obstruction classes.  Finally the
inclusion of the free graded Lie algebra in its tensor enveloping
algebra shows that coefficient functionals detect every bracket
on finitely many letters.  A change of defining system can add
terms with more letters to the image of a generating Lie letter.
In the shortest possible word length its bracket still has the
ordinary associative expansion.  Induction on length, at fixed
total weight, gives the stated spanning in
Theorem~\ref{lie-detection}.  This last argument uses algebraic
finite support at each stage.

\subsection{A natural comparison by strict associative algebras}
Use measured cochains modulo null sets on simplex laws for which
every face restriction preserves the smaller law. Ordinary rational
cochains $C(Y)$ use the ordered Alexander--Whitney product. Let
$\A(Y)$ be the compatible measurable assignments of rational polynomial
differential forms to its simplices. These are graded commutative.

\begin{lemma}\label{lie-comparison}
There is a natural zigzag of quasi-isomorphisms of associative
differential graded algebras
\[
         C(Y)\ \longrightarrow\ D(Y)\ \longleftarrow\ \A(Y).
\]
It is compatible with all tower stages, anchor restrictions and
law-preserving pullbacks.
\end{lemma}
\begin{proof}
On the standard $m$-simplex put
$D_m=\Omega_{\rm poly}(\Delta^m)\otimes C_{\rm AW}(\Delta^m;\Q)$,
using the graded tensor differential and product. Take compatible
measurable assignments of this algebra to simplices of $Y$.
The maps are the two tensor-factor inclusions. An assignment of
ordinary standard-simplex face cochains is exactly an ordinary
measured cochain: its coordinate on each ordered face is forced
by its value on that face's own simplex. This gives the first
source. The rational vector spaces here are countable with
their discrete Borel structure.

For each of the three standard simplex algebras the matching
map onto compatible data on the boundary is onto in every
degree. For $D_m$ expand in the ordinary face-cochain basis.
The polynomial coefficient of the dual of a face $f$ is
prescribed on exactly the union of the boundary facets
containing $f$, with compatible restrictions there.
Polynomial forms on a simplex extend from any such union.
This is ordinary extendability of the simplicial polynomial
de Rham algebra, applied one missing facet at a time; a
rational linear section can be chosen on the compatible
subspace. For $\Omega_{\rm poly}$ alone this is the same
boundary extension, and for ordinary face cochains it
is extension by zero off the boundary. Each of the three
simplex algebras has cohomology $\Q$ in degree zero and
zero otherwise, by polynomial contraction and ordinary
simplicial contraction. The tensor embeddings identify
these constants. Induction on simplex dimension and the
boundary short exact sequences therefore show that the
relative complexes on the $m$-simplex have the same single
one-dimensional cohomology in degree $m$, with both
embeddings inducing isomorphisms.

For the compatible assignments through simplicial dimension
$m$, restriction to dimension $\le m-1$ is again surjective:
extend the boundary data of each measured $m$-simplex by the
fixed rational linear section. Its kernel is the space of
measurable assignments of relative standard-simplex cochains.
Its cohomology is computed pointwise by fixed rational
linear splittings, so the relative isomorphisms just proved
apply. Induction gives the two quasi-isomorphisms on every
skeleton. The restrictions are surjective cochain maps and
the cohomology in each fixed degree stabilizes, since the
relative groups have only their top degree. Passing to the
inverse limit gives the assertions for all simplices. All
maps in the zigzag themselves are natural; no choices of
splittings enter their definitions.
\end{proof}

We use the restriction isomorphism proved above for absolute anchors.
Its maps are the two augmented edges of the same joined simplex complex.
Restriction of cochains to the small-box law is nonsingular and commutes
with the associative comparison of Lemma~\ref{lie-comparison}.

\subsection{Lifting a defining system through the tower}
Work over $\Q$. For a positively weighted alphabet let
$X_a$ be an associative variable of cohomological degree
$-|a|$, and $X_w$ the ordered product for a word $w$.
Write $|w|$ for its total weight. Coefficients of a series
are always on the left, using the graded tensor signs.
All operations are formal by weight and every word admits
only finitely many factorizations. When the alphabet is
countable one may equivalently do a calculation on a finite
subalphabet and pass to individual coefficient identities.

Let $Y_j$ be successive stages of the measured model, or
their restrictions to the resolved anchor fibre. Suppose
there are bounded real cochains $B_w$ of degree $|w|$ on
$Y_{|w|}$, and integer cochains $\omega_w$ of degree
$|w|+1$ there. Assume the following series identities hold:
\begin{equation}\label{lie:eq:series}
 B=1+\sum B_wX_w,\qquad \omega=\sum\omega_w X_w,
\qquad dB=B\omega,\qquad d\omega=-\omega^2.
\end{equation}
For example the actual identity $B=VU$, $dV=0$, with $U$
and $U^{-1}$ integer series, gives $\omega=U^{-1}dU$.
Then for a word $w$ of weight $n$, $d(B_w\bmod1)$ is
observed on $Y_{n-1}$ with bounded real lift
$( (B-1)\omega)_w$. Its integral Bockstein is represented
by
\begin{equation}\label{lie:eq:bockstein}
      d((B-1)\omega)_w=-d\omega_w=(\omega^2)_w .
\end{equation}
The equality is literal on the larger stage, and its
right side uses only proper subwords on the old stage.
For a single letter \eqref{lie:eq:bockstein} is zero. In this case $\omega_a$
is the integral Bockstein of $B_a\bmod1$ itself.

Suppose a stagewise rational commutative model $S_j$ has
compatible multiplicative quasi-isomorphisms to $\A(Y_j)$.
Lifts to larger stages in the assertions below mean the
given functorial pullbacks. Let $\phi_j:S_j\to D(Y_j)$ be
the resulting strict associative comparison.

\begin{lemma}\label{lie-lift}
There are $\theta_w\in S_{|w|}^{|w|+1}$ such that
$d\theta=-\theta^2$. In $H^{n+2}(S_{n-1})$,
$(\theta^2)_w$ represents the class \eqref{lie:eq:bockstein}, for all words
of weight $n$. On singleton words $\theta_a$ represents
the actual class $[\omega_a]$.
\end{lemma}
\begin{proof}
Place the ordinary $\omega$ in the common algebra $D$.
Gauge changes there have the form
$\omega\mapsto G^{-1}\omega G+G^{-1}dG$, $G$ of total
degree zero with unit constant coefficient. Induct on
weight, requiring that previously treated coefficients of
the gauged series equal $\phi(\theta_w)$ exactly.
For a new word $w$ of weight $n$, the prescribed
$-(\theta^2)_w$ is closed on $S_{n-1}$. Its image is
the differential of the current gauged $\omega_w$ on
$D(Y_n)$. By injectivity in cohomology on $Y_n$ choose
a primitive $\theta_w$ in $S_n$. The difference from
the gauged $\omega_w$ is now closed; by surjectivity
in cohomology adjust $\theta_w$ by a closed element so
the difference is a differential in $D(Y_n)$.
A gauge coefficient of weight $n$ changes $\omega_w$
by precisely its differential, leaving all earlier
coefficients fixed. Choose it to remove that difference.
The choices at a given weight can be made simultaneously.
Gauging with only proper weights changes the coefficient
of $X_w$ by a cochain from $D(Y_{n-1})$, since $\omega$
has zero constant part. Its differential is thus an
old coboundary, which proves the assertion on \eqref{lie:eq:bockstein}.
The singleton assertion follows by the same formula with
no proper factorizations.
\end{proof}

\subsection{The Lie pairing}
The distinction between a tensor word and a Lie class is already
visible with two degree-one letters $a,b$. In the graded tensor
algebra their bracket is $ab+ba$, since both degrees are odd.
For an even-degree letter and an odd-degree letter the bracket
instead gives $ab-ba$. A single coefficient of an ordered word
sees the corresponding component of this expansion. Taking all
coefficients tests the whole bracket: the inclusion of the free
graded Lie algebra into its tensor enveloping algebra is injective
over $\Q$. Dualizing this statement is legitimate weight by weight
on a finite alphabet. The argument below first performs precisely
this finite calculation, then uses finite support to enlarge the
alphabet. For the classical free Lie algebra and the tensor
realization see \cite{Reutenauer}; the signs here use the graded
commutator and the graded Poincar\'e--Birkhoff--Witt theorem
\cite{FHT}.

Let $A=\bigoplus_{\ell\ge1} A_\ell$ be the rational
space of atomic fibre classes, in spatial weights $\ell$,
represented by singletons. For finite-dimensional inputs
let $\mathfrak f$ denote the free graded Lie algebra on
$A_\ell^*$ in weight $\ell$ and degree $-\ell$; take
the finite-support dual coalgebra functors for general $A$.
The sign of the Lie bracket is thus the ordinary weight
parity. Write $L_n$ for its weight-$n$ dual component
and $L_n^{\rm br}$ for the dual of the bracket subspace
of that weight. Its complementary singleton part is $A_n$.
The Chevalley--Eilenberg generator corresponding to $L_i$
has degree $i+1$. Let $\CE_{<n}$ contain the generators
of weights $<n$.

\begin{theorem}\label{lie-detection}
Suppose the old commutative model has a nonincreasing
weight differential and associated graded algebra
$\CE_{<n}$ in the relevant relative calculation. Suppose
that through weight $n-1$ the singleton classes represent
a spanning system of the corresponding $A_\ell$, identified
with the closed linear generators of that degree.
Then the weight-$n$ terms of the classes \eqref{lie:eq:bockstein} span exactly
$d_{\CE}L_n^{\rm br}$, the entire bracket obstruction in
degree $n+2$. The ordered words on $r$ atoms span its
piece of ordinary Lie-word length $r$, modulo pieces on
fewer atoms. In particular the conclusion applies to
mixed atom weights.
\end{theorem}
\begin{proof}
Select basis atoms among their representatives. In degree
$k+1$ of $S_k$ every term has weight $\le k$ because a
generator of weight $i$ has degree $i+1$. In weight $k$
therefore only a single generator occurs; a product would
have degree at least $k+2$. Denote the top linear part of
$\theta_w$, $|w|=k<n$, by $\gamma_w$.
Taking the weight-$k$ part of the defining equation gives
\begin{equation}\label{lie:eq:pairing}
       d_{\CE}\gamma_w=-(\gamma^2)_w.
\end{equation}
Indeed all products contributing at that weight use the
top parts of both factors. At a singleton the top
generator is closed, hence has no bracket component.
By assumption its atomic component is the specified
basis atom.

Dualizing \eqref{lie:eq:pairing} gives a Lie homomorphism, through weights
$<n$, from the free graded Lie algebra into the tensor
algebra on the $X_a$ with graded commutator. To see the
signs without a scalar convention, for any finite
homogeneous basis $e_i$ of the Lie components let $z_i$
be the dual Chevalley--Eilenberg generators. The
Chevalley--Eilenberg convention is precisely
\[
 d\Big(\sum z_i e_i\Big)+\tfrac12
   \Big[\sum z_i e_i,\sum z_i e_i\Big]=0 ,
\]
using the graded tensor product. Replace $e_i$ with its
series of pairings with the $\gamma_w$; \eqref{lie:eq:pairing} is the
same formula and the half bracket of a total odd
element in an associative algebra is its square.
Equating the coefficients of each quadratic $z_i z_j$
gives the Lie homomorphism claim, including same-element
brackets in odd Lie degree.

On each generating Lie letter $a^*$ its image has linear
term $X_a$ and may have additional associative words
with at least two letters of the same total weight.
Extend these assignments to the entire free Lie algebra
by freeness, choosing the analogous singleton term on
as yet unused generators. For an input bracket of total
weight $n$, its value uses only earlier generator images.
The coefficient of $X_w$ in this value is exactly the
pairing of its bracket with the weight-$n$ quadratic
tensor $(\gamma^2)_w$ via $d_{\CE}$. This follows by
applying the preceding universal Chevalley--Eilenberg
formula to the extended homomorphism and reading weight
$n$. Thus $(\gamma^2)_w$ belongs to $d_{\CE}L_n^{\rm br}$.
There is no old degree-$n+1$ term of weight $n$, so
these top tensors cannot be changed by old boundaries.

On a bracket of ordinary letter length $s$, its value
in the tensor algebra starts at length $s$. Its length-$s$
part is the ordinary associative expansion of the bracket,
since any nonlinear term in a generator image raises
letter length. For a physical word of length $r$,
its obstruction therefore pairs to zero with all
$s>r$, and on $s=r$ it is the ordinary coefficient
functional on Lie words. These coefficient functionals
span the entire finite-support dual of the length-$r$
Lie component: in finite dimension the inclusion of
the free graded Lie algebra in its enveloping tensor
algebra is injective by PBW, hence its dual is
surjective. The construction is natural in each
weight space, so the same restriction surjects on
each class supported in a finite-dimensional subspace
of a countable $A$. More explicitly, project the
whole space onto a finite subspace containing its
support and extend the tensor-coordinate functionals
by zero there. The canonical coefficient restriction
has exactly the desired finite-support value; actual
gauge corrections have fewer letters and still finite
support since each $\theta_w$ is an algebra element.
Induct on $r$ to remove those shorter components.
At $r=2$ a singleton component has zero differential.
This proves the spanning assertion without a completeness
assumption on the dual of a countable space.
\end{proof}

\section{The spatial-anchor differential and the finite cohomology classes}\label{ch:anchor}
Fix a bounded rank $r$, odd primes tending to infinity along an
ultrafilter, and $A_p=\F_p^r$. Write
$O={}^*\Z\otimes\Q$, $P=[p]$, $R=O/PO$ and
$C_j=O/(\Q+P^jO)$, with $C_0=0$. The spatial coordinate characters
and all their fixed rational divisions define a factor $BK$ of the
joint simplex tower; $\widehat K=\Q^r$. Pull back along $EK\to BK$
and denote the resolved fibre by $Y$. On its simplices there is an
anchor value $a(v)\in K$ at each vertex, varying by the physical
spatial increment on each edge. Simultaneous translation by $K$
preserves the simplex law. The anchor spectral sequence is the one
of the horizontal group bar of this action with vertical simplex
cochains on $Y$. Equivalently take the quotient of $EK\times Y$
by the diagonal action and resolve horizontally. Integrating out
the independent Haar anchor vertices gives the usual comparison
with the original tower. Use the vertical cohomology first.

The entries discussed below lie over
$S=H^*(BK,\Q)=\Q[y_1,\ldots,y_r]$, where $y_i$ has degree two.
On the integral page a weight-$l$ atom has fibre degree $l+1$;
its circle representative has degree $l$. Our assertions about the
action of $d_2$ on individual atoms require only that their indicated
physical raw cochains belong to the vertical simplex model. To identify
the \emph{entire} page in a range one must also identify the remaining
fibre cohomology. We specify below where this additional input enters.

\subsection{Raw words on the resolved fibre}
Put $u_i(s)=\overline{s_i}/p\in[0,1)$ on the physical group. Let
$v_i(v)\in[0,1)$ be the lift of the $i$th anchor character at a
vertex. On an ordered edge define
\[
 Q_i(v,w)=u_i(w-v)-v_i(w)+v_i(v)\in\Z,\qquad
 \theta_i=u_i-Q_i.
\]
Here the first equality defining the integer uses the ordinary
standard-part value of $u_i$. In a raw word $\theta_i$ means the
\emph{physical} lift $u_i$ minus this bounded correction, with large
coefficients multiplied before taking circle standard part.
Then $\delta_v\theta_i=0$ in these lifts: the finite physical carry
equals the standard integer carry almost surely. For $I=(i_1,\ldots,i_l)$
with distinct indices and an integral representative $c=[c_p]$ set
\[
     Z_{I,c}=\Alt_I\big(c\,\theta_{i_1}\cu\cdots\cu\theta_{i_l}\big)
                    \pmod1 .
\]
The unnormalized $\Alt_I$ antisymmetrizes the order of the spatial
labels in the ordered cup, with its usual permutation signs. The
subtractions $Q_i$ are necessary in the $EK$ resolution; simply
using $u_i$ there leaves uncancelled vertical carries.

All these words are measurable on the indicated degree-$l$ tower.
Indeed an ordered physical $c_p\prod_j u_{i_j}(s_j)$ modulo one,
on consecutive disjoint slots, has a uniform degree-$l$ profile.
Start with the integer $J_0=c_p$ and successively set
$J_{b+1}=\lfloor u_{i_{l-b}}J_b\rfloor$. Splitting off these
integer parts expresses the word modulo one as a sum of
\[
      \{u_{i_{l-b}}J_b\}\prod_{j<l-b}u_{i_j},
                    \qquad 0\le b<l .
\]
The integer-floor construction in Section~\ref{ch:raw} gives a
degree-$(b+1)$ periodic profile for the phase of $u_{i_{l-b}}J_b$,
uniform in $c_p$. Its argument may also be taken: conditional on
$J_b$ the fresh coordinate is uniform on the $p$-grid, or the
phase is identically one. Regularize the angular cut in a strip below
one, retaining the correct value at zero. The remaining coordinates
in the displayed product are bounded real linear-profile observations.
Expanding $\theta_i=u_i-Q_i$ produces only raw lower words multiplied
by bounded integers. No unbounded integer is multiplied by a merely
$L^2$-approximated real value. These explanations apply as well to the
horizontal-vertical words below; all changes made to vertical lifts
upon an anchor translation are bounded integer changes.

\begin{lemma}\label{anchor-quot}
The vertical classes $[Z_{I,c}]$ and $\beta[Z_{I,c}]$ are additive
in $c$ and factor through $C_l$.
\end{lemma}
\begin{proof}
An element of $O$ is a hyperinteger divided by a standard integer
$m$. Its residue numerator modulo $m$ is constant on an ultrafilter
set. Thus it has a hyperintegral representative modulo $\Q$.
An ordinary rational coefficient of a word gives a vertical real
coboundary, since the standard value of $\theta_i$ is $\delta_v v_i$.
For a coefficient $P^l d/m$, with $d$ hyperintegral, the circle
word on the fibre uses only $(d\bmod m)$ and the finite-coefficient
edge cocycles $p\theta_i\bmod m$. These are exact. To see this, take
the fixed $m$th root in the spatial anchor, write $v'_i,u'_i$ for its
vertex and physical edge lifts, and $J=m u'_i-u_i\in\Z$. Then
\[
 p u_i\equiv -pJ\pmod m,\qquad
 J+Q_i\equiv\delta_v(m v'_i-v_i)\pmod m .
\]
The expression $m v'_i-v_i$ is an ordinary bounded integer. The
second identity follows from $Q'_i=u'_i-\delta_v v'_i\in\Z$.
Consequently $p\theta_i\bmod m$ is the coboundary of
$-(p\bmod m)(m v'_i-v_i)\bmod m$. The fixed residue of $p$ modulo
$m$ exists along the ultrafilter. The cup of these cocycles is exact
over $\Z/m$ and hence after the coefficient homomorphism to $\T$.
This also shows directly that an integral representative differing by
an element of $\Q+P^l O$ has the same vertical class.
\end{proof}

\subsection{Computing the first differential}
Use $d=d_h+(-1)^b d_v$ in horizontal degree $b$ and the usual
two-bar Alexander--Whitney product. For a horizontal translation
$k\in K$ put
\[
 m_i(k;v)=v_i(v)+\widetilde k_i-v_i(v+k)\in\Z .
\]
It has values zero or one. Then
$d_h\theta_i=-d_v m_i$ and $d_hm_i=y_i$, where
$y_i(k,k')=\widetilde k_i+\widetilde{k'}_i-\widetilde{k+k'}_i$.
Thus the total degree-one expression $\Theta_i=\theta_i-m_i$
has differential $-y_i$ supported in horizontal degree two.
These identities can be used in raw words before reducing modulo
one: the changes in $\theta_i$ and both differentials of $m_i$
are ordinary bounded integers.

\begin{theorem}\label{anchor-d2}
Let $v_I$ denote the formal exterior label. On the circle atom of
weight $l\ge2$ the relative differential is, up to a common sign,
\[
 d_2(c\,v_I)
    =l\sum_{j=1}^l(-1)^{j-1}y_{i_j}\otimes
            \big(\rho_l(c)v_{I\setminus i_j}\big),
 \qquad \rho_l:C_l\longrightarrow C_{l-1}.
\]
On its integral Bockstein the same formula holds up to a global
sign. On weight one the differential is zero. The factor $l$ is
removed by using $1/l!$ times the displayed symbols on the rational
cohomology page.
\end{theorem}
\begin{proof}
In the total bicomplex form the circle expression
$W=\Alt_I(c\Theta_{i_1}\cu\cdots\cu\Theta_{i_l})$.
This is defined by expanding: every summand is a raw word with
bounded integer marks. In particular its horizontal-degree-zero part
is $Z_{I,c}$. These expansions satisfy the Leibniz identity because
the vertical carries and horizontal changes of lifts in its formal
real evaluation are exactly the bounded integers just computed.
Equivalently evaluate on all the finite physical increments with
the rounded anchor integers. For finitely many faces the required
integer identities hold simultaneously off a set of measure tending
to zero, regardless of $c_p$. A term with only horizontal factors is
integral and gives zero in the circle. The differential of $W$ has
no component in filtrations zero and one.

At filtration two the differential is the alternating sum inserting
$-y_{i_j}$ at the position of the removed $\Theta_{i_j}$; all other
letters there are vertical. To read the coefficient in vertical
cohomology, move this carry to the base factor. It is independent
of all vertical vertices. Vertical letters lying to one side of the
carry in the two-bar cup can be shifted by the sum of the two
horizontal increments. Each shifted letter differs by the vertical
coboundary of a bounded integer $m_i$. Replacing it in a word with
closed vertical letters changes the result by the vertical coboundary
of the same product with $m_i$ in its place and the usual sign.
This calculation includes the factor $c$ and therefore does not
require $c$ times a real vertex lift. The carry is even in total
degree. For any fixed removed coordinate, the permutation sign
times its Leibniz sign is constant as that coordinate moves through
the $l$ positions. Summing the other permutations gives the same
lower alternating word each time. Lemma~\ref{anchor-quot} identifies its
coefficient as $\rho_l(c)$. This also proves that translations act
trivially on these vertical classes. For $l=1$, $c\,y_i$ is integral.

For the integral statement choose bounded real lifts $\widetilde W$
componentwise, and choose a real lift $H$ of $dW$ supported in
horizontal degrees at least two. Then $V=d\widetilde W-H$ is
integer-valued, its leading vertical part is $\beta Z_{I,c}$, and
$dV=-dH$. In horizontal degree two the resulting vertical integral
class is minus the vertical Bockstein of the circle class just
computed. Indeed each carry is a bounded integer and may multiply
a bounded real lift before taking the Bockstein; vertical
coboundaries have zero Bockstein in cohomology. All components of
$V$ in this fixed arity have an ordinary bound depending only on
the arity. This avoids any attempt to use an unbounded integer lift
$c\prod u_i$ as a measurable Bockstein.
\end{proof}

\subsubsection*{A rank-two check}
With two spatial coordinates and $l=2$, the original physical
word $c(u_1\cu u_2-u_2\cu u_1)$ has differential, modulo one,
\[
     y_1\cu L_{c,2}-L_{c,1}\cu y_2
       -y_2\cu L_{c,1}+L_{c,2}\cu y_1 ,
 \qquad L_{c,i}=c u_i\bmod1 .
\]
Each $L_{c,i}$ is itself a physical character. Commuting the
integer carry and the circle character by the ordinary cup homotopy
recovers twice $y_1\cu L_{c,2}-y_2\cu L_{c,1}$. This verifies
both the relative sign and the factor two in the first case with
a nontrivial differential. At $c=p t_p$ the word is instead the
closed angular determinant and the differential vanishes.

\paragraph{The Koszul differential on two coordinates.}
Forget the coefficient quotients for a moment and put
$S=\Q[y_1,y_2]$. On $S\otimes\bigwedge(x_1,x_2)$ take
$\partial x_i=y_i$. Thus
\[
 \partial(x_1\wedge x_2)=y_1x_2-y_2x_1,\qquad
 \partial(Px_1+Qx_2)=P y_1+Q y_2 .
\]
If $P y_1+Q y_2=0$, unique factorization gives
$P=-R y_2,\ Q=R y_1$ for a polynomial $R$. Every relation in the
middle is consequently a boundary. In a truncation ending with
$Sx_1\oplus Sx_2$ the same relation is still a cycle and its primitive
$Rx_1\wedge x_2$ is missing. The raw alternating lift on two spatial
coordinates supplies the missing incoming differential. In higher rank
the list $y_1,\ldots,y_r$ is a regular sequence; its Koszul complex is
exact in every positive exterior degree \cite[\S4.5]{Weibel}.
The coefficient map in Theorem~\ref{anchor-d2} shortens this complex
on each successive quotient. Keeping the two ends of the resulting
truncation distinct is essential in the next calculation.

\subsection{A finite calculation behind the detection argument}
Here are the finite cohomology facts we shall use, including the
effect of alternation on the representing cochains. Write $A=(\Z/p)^r$,
with $p$ odd; every invocation involving $j!$ also assumes $p>j$.
These restrictions discard only bounded primes in a fixed degree.
Let $s_i$ be the $i$th coordinate of $s\in A$. Write $[s_i]$ for its
representative in $\{0,\ldots,p-1\}$ and put
\[
 x_i(s)=s_i\in\F_p,\qquad
 k_i(s,t)=\frac{[s_i]+[t_i]-[s_i+t_i]}p\in\{0,1\}.
\]
The second formula is the integer differential of the real cochain
$s\mapsto [s_i]/p$. It follows immediately from $\delta^2=0$ that $k_i$
is a cocycle. Its reduction modulo $p$ represents $y_i=\beta_p x_i$,
where $\beta_p$ is the connecting homomorphism for
$0\to\F_p\to\Z/p^2\to\F_p\to0$. Changing from nonnegative to centred
representatives changes $k_i$ by an integral coboundary.

For reference, the calculation can be made from the cyclic resolution.
For a generator $g$ of $C_p$ the free resolution of $\Z$ alternates
$g-1$ and $1+g+\cdots+g^{p-1}$; exactness follows by comparing the
coefficients of $1,g,\ldots,g^{p-1}$. With trivial $\F_p$ coefficients
both maps become zero. There is one class in each degree. The shift of
this resolution by two places is the identity on its periodic part,
so cup product with its degree-two generator implements the shift.
The degree-one generator has square zero by graded commutativity and
oddness of $p$. Its Bockstein is nonzero: the homomorphism
$C_p\to\F_p$ sending $g$ to $1$ cannot lift to a homomorphism
$C_p\to\Z/p^2$. The field K\"unneth formula on the $r$ factors now gives
\begin{equation}\label{intro:finite-ring}
 H^*(A,\F_p)=\F_p[y_1,\ldots,y_r]\otimes
                   \bigwedge_{\F_p}(x_1,\ldots,x_r).
\end{equation}
The two-periodic resolution with integral coefficients gives $\Z/p$ in
positive even degrees and zero in odd degrees in rank one. Integrally
the split additive K\"unneth sequence for a product has tensor and
$\operatorname{Tor}$ terms. In each positive degree all its summands
are killed by $p$, by induction on $r$. The splitting is only additive;
no multiplicative splitting is needed. These are the ordinary group
cohomology constructions of \cite{Brown,Weibel}.

The integral Bockstein $\beta_{\Z}:H^q(A,\F_p)\to H^{q+1}(A,\Z)$ is
therefore surjective for $q\ge1$, and reduction back to
$H^{q+1}(A,\F_p)$ is injective on its image. The composite is the
derivation $\beta_p$, given in \eqref{intro:finite-ring} by
$x_i\mapsto y_i$, $y_i\mapsto0$. Equivalently, send
$t\in\F_p$ to $[t]/p\bmod1$ in $\T$ and use the connecting map
$H^q(A,\T)\to H^{q+1}(A,\Z)$. In positive degrees this last map is
an isomorphism because averaging contracts the real complex. Lifting the
same representative to $\R$ verifies the compatibility of the two
connecting maps directly.

For example, the alternating phase on two slots with indices $i<j$ is
\[
              (s,t)\longmapsto (s_i t_j-s_j t_i)/p\bmod1 ,
\]
where the numerator is evaluated modulo $p$. It is the difference of
two cup products. In mod-$p$ cohomology its two terms give $2x_i x_j$.
The reduction of its integral connecting class is consequently
$2(y_i x_j-x_i y_j)$. In general alternation in $l$ slots gives
$l!\,x_{i_1}\cdots x_{i_l}$. Alternating a bar coboundary gives zero
even on the cochain level: the terms which merge two neighbours cancel
under transposing them, and the two end terms cancel after a cyclic
permutation. A cup word containing a coordinate carry also alternates
to zero, since that carry is unchanged by interchanging its adjacent
arguments. These elementary identities explain both the determinants
and the factorials in the finite test below.

\paragraph{A three-cocycle one can test by hand.}
Let $r=1$, let $k(t,u)$ denote the carry just defined, and put
\[
                 \gamma(s,t,u)=\frac{[s]}p\,k(t,u)\pmod1 .
\]
The first factor is a circle character, so $\gamma$ is the cup of a
circle cocycle with an integral cocycle and is closed. Could it be
the differential of an arbitrary two-variable function? In the
inhomogeneous bar chain complex form
$Z=\sum_{t\in\F_p}[1\mid t\mid1]$. Its boundary is
\[
  \sum_t\big([t\mid1]-[1+t\mid1]+[1\mid t+1]-[1\mid t]\big)=0 .
\]
Every coboundary consequently evaluates to zero on $Z$. But exactly
one $t$ has $k(t,1)=1$, and hence $\langle\gamma,Z\rangle=1/p\bmod1$.
This detects the nonzero class. For the limiting argument there is
a further point: the triples $(1,t,1)$ form a vanishing fraction of
all triples as $p$ grows. An $L^2$ approximation cannot simply be
evaluated on $Z$. We first use the small-cocycle lemma to obtain
\emph{exact} finite cohomological information. Only then may a
cycle, or the calculation \eqref{intro:finite-ring}, test it.

\subsection{The polynomial strands and their physical detection}
Let $U=\Q^r$, let $S^b=\operatorname{Sym}^b U$, and denote the
polynomial Koszul differential by
\[
 \partial(f v_{i_1}\wedge\cdots\wedge v_{i_l})
    =\sum_{j=1}^l(-1)^{j-1}y_{i_j}f\,
          v_{i_1}\wedge\cdots\widehat{v}_{i_j}\cdots\wedge v_{i_l}.
\]
In particular its target in positive wedge degrees has kernel equal
to the image from the next wedge degree.

\begin{proposition}\label{anchor-koszul}
Take the complex of anchor polynomials times the single integral
atoms, with terms $S^b\otimes C_l\otimes\wed^l U$ and the differential
of Theorem~\ref{anchor-d2}, and include the pure base $S$ as a separate
row. With all weights $1\le l\le r$ its homology is generated by
physical products of coordinate carries and angular determinants.
At a truncation $1\le l\le L<r$ the only difference occurs at $l=L$:
the missing boundary space in bidegree $(2b,L+1)$ is
\begin{equation}\label{anchor-edge}
 C_L\otimes\partial(S^{b-1}\otimes\wed^{L+1} U),
\end{equation}
read as zero for $b=0$. Every such boundary is supplied by the
weight-$(L+1)$ atoms and anchor polynomials after extending one
stage.
\end{proposition}
\begin{proof}
Choose vector-space splittings of the maps $\rho_l$. Their kernels are
\[
 H_1=R/\Q,\qquad H_j=P^{j-1}O/P^jO\simeq R\quad(j\ge2).
\]
This gives $C_l=\bigoplus_{j=1}^l H_j$, since $P^mO\cap\Q=0$
for $m\ge1$.
Rescale the weight-$l$ generators by their factorials over $\Q$.
For each $H_j$, the differential is $\partial$ from weight $l>j$
and zero from weight $j$. Hence in the full complex the only homology
on this strand is
\[
 H_j\otimes (S\otimes\wed^jU)/
         \partial(S\otimes\wed^{j+1}U)
 \ \simeq\ H_j\otimes\operatorname{im}\partial_j .
\]
At weight $L$ a truncation removes precisely the image from $L+1$;
the coefficient map there is surjective. This gives \eqref{anchor-edge}.
In the strand $j=L$ it removes relations among the determinant
representatives themselves. In the strands $j<L$ it leaves additional
cycles at the top. A lift through $C_{L+1}\to C_L$ gives an explicit
source for every edge element.

The representative for $H_j$ at its bottom weight has coefficient
$P^{j-1}t$, with $t=[t_p]$ hyperintegral. The $Q_i$ corrections
vanish modulo one on this word, since every term with a correction
has at most $j-1$ physical lifts with denominators $p$. Hence it is
the restriction of the actual physical cocycle
\[
 \frac{t_p}{p}\det\big(\overline{(s_b)_{i_c}}\big)_{1\le b,c\le j}
                        \pmod1 .
\]
It is a sum of cups of additive characters with $\F_p$ coefficients,
followed by the additive map $\F_p\to\T$. Its integral Bockstein
and horizontal carry multiples have genuine cocycle lifts on the
original model and on the physical groups. In weight one take any
fixed rational section $R/\Q\to R$ for these representatives.
The pure base polynomials in positive degree supply the complementary
rational coefficient.
\end{proof}

The independence test uses the standard mod-$p$ calculation
$H^*(A_p,\F_p)=\F_p[y_1,\ldots,y_r]\otimes\wed(x_1,\ldots,x_r)$.
For example take the product of the cyclic periodic resolutions,
where reduction modulo $p$ makes the cochain differentials zero;
the degree-one and degree-two generators are the character and its
Bockstein, with the exterior sign in odd degree.
On reduction modulo $p$ the integral Bockstein of a determinant
times a carry monomial is
\[
          j!\,t_p\,\partial\big(y^\alpha x_I\big).
\]
Indeed the integral connecting homomorphism from the angular
embedding of $\F_p$ is the integral mod-$p$ Bockstein, whose
reduction is the derivation $x_i\mapsto y_i$, $y_i\mapsto0$.
Its kernel in each positive exterior degree is exactly the
Koszul relation already imposed. Distinct $j$ land in different
exterior degrees. In degree $j=1$ adjoin the pure base coefficients
using $\Q\oplus H_1\simeq R$. Thus a nonzero finite combination
of full-strand classes remains nonzero on the physical groups on
an ultrafilter set. Conversely every zero combination modulo these
relations has zero physical class. For this latter assertion the
positive integral cohomology of $A_p$ is killed by $p$: the cyclic
periodic resolution gives this for a cyclic factor and the integral
K\"unneth exact sequence splits as an abelian group at each step,
with both tensor and torsion terms killed by $p$. Hence reduction
modulo $p$ is injective in positive integral degree.

\section{The critical scalar primitive theorem in bounded rank}\label{ch:scalar}
Let $A=\F_p^r$ with $r$ fixed and $e(t)=\exp(2\pi i t)$.
Write $\delta$ for the inhomogeneous bar differential with trivial
circle coefficients. Distances are normalized chordal $L^2$.
\begin{theorem}\label{scalar-main}
Fix $n\ge2$. Suppose $\kappa\in\delta C^n(A,\T)$, and $e(\kappa)$
lies within $t<t_n$ of a globally unit periodic nilsequence of
degree $n-1$ and complexity $M$. For every $\epsilon>0$ there
is an exact primitive $b$ of $\kappa$ whose exponential lies
within $C_nt+\epsilon$ of a globally unit periodic nilsequence
of degree $n$ and complexity $O_{n,r,M,\epsilon}(1)$.
\end{theorem}
We prove the critical scalar assertion by computing one more
degree than the stable range of a truncated cochain model. Two
kinds of physical $n$-cochains enter. Ordered words account for
the first omitted Lie brackets in the fibre over the spatial
characters. Alternating products of spatial lifts account for
the relations over those characters. The surviving classes have
representatives on the finite group that can be tested there.

\subsection{The model and the coefficient spaces}
Pass to an ultralimit through growing primes and use the
degree-$j$ joint simplex models $X_j$ of periodic observations.
We recall the input from the simplex model theorem. The linear
stage is $BK$, with character space $R\otimes V$, where
$V=\Q^r$ and $R$ is a countable rational algebra of scalar
frequencies in $\prod_{\mathcal U}\F_p$. The $j$th stage,
$j\ge2$, has independent marks on proper faces and a twisted
flat group of $j$-face labels. Its character space $E_j$ is
the rational space of alternating, separately additive degree-$j$
symbols on $j$ successive $A$-arguments. In formulas for
cohomology we omit the independent marks, using their
pullback isomorphism. Each new character contributes an
algebra generator of degree $j+1$ to the rational Hirsch model;
its differential represents, up to sign, the integral Bockstein
of its old circle twist. In every positive degree integral and
discrete rational cohomology agree, and the exponential
Bockstein identifies positive-degree circle cohomology with integral cohomology one degree higher.
All model cochains transfer at arbitrary fixed $L^2$ accuracy
to physical observations at the stated nilsequence degree.
The constructions and proofs are in Sections~\ref{ch:symbols}--\ref{ch:hirsch}. In bounded
spatial rank one expands the slots of each polarized symbol
into their $r$ spatial axes before applying the scalar
cosimplicial tensor calculation.

A useful point about this input is that a physical $j$-argument
circle cochain $B$ with pure normalized, separately additive
top symbol need not have an alternating symbol. Its class in the
symbol cochain complex is $\frac1{j!}\Alt[B]$. Subtracting a
\emph{bar differential} of a scalarization in arity $j-1$
removes the boundary part of its symbol. The remaining comparison
with the selected alternating character has a degree-$(j-1)$
profile. It follows that $\delta B$ on $X_{j-1}$ represents
the twist of that character. This also applies after any
pullback to a resolved base. In particular the subtraction
of the possibly degree-$j$ cochain differential creates no
error in the old twist. On the $j$th stage the projection of
the Bockstein of any closed correction of $B$ to the new
flat-fibre generator is the same alternating character.
Indeed, on the $j$-face extension the other terms are old,
proper-face marks, or coboundaries, all of which have zero
edge in that fibre.

Resolve the $r$ spatial characters of coefficient one together
with their fixed rational roots. Their base is $BK_0$ with
$\widehat K_0=V$. Write $Y_j=X_j\times_{BK_0}EK_0$ and
$S=\Sym(V[2])=\Q[y_1,\ldots,y_r]$. Start with a countable
catalogue including any observations required by the problem.
Use $O$ for the portion of $({}^*\Z)\otimes\Q$ in the catalogue,
$P=[p]$. It can be chosen as a countable rational subring
containing $P$, coefficients for all its frequencies, and
the quotients $c/P$ whenever $c\in O$ is divisible by $P$ in
the full ring. Enlarge to include integral representatives
modulo ordinary rationals, all standard rational divisions of
symbols, the word observations used below, and their lower
comparisons, iterating these countable operations. At finite
depth the union of countably many such closures suffices.
Define
\[
 R=O/PO,\quad C_l=O/(\Q+P^lO),\quad C_0=0,\qquad
 T_l=C_l\otimes\bigwedge^l V\quad(l\ge1).
\]
In particular $T_1=(R/\Q)\otimes V$. These quotients use
additive rational vector spaces. Saturation under division by
$P$ ensures that their finite-depth residue computations agree
with those in the full ring. Every element of $O$ has a
hyperintegral representative modulo $\Q$: reduce its numerator
modulo its standard denominator before division. One closure operation deserves separate mention. For each chosen
terminal scalarization $u$, enumerate a countable dense set of finite
old cylinder phases $v$. Whenever the limiting norm of
$\delta(u-v)$ is below a fixed sufficiently small tolerance
depending only on the arity, run finite repair and adjoin the
coefficients of the resulting alternating finite determinant.
Include rational combinations of chosen scalarizations in this
enumeration. If a twist first becomes exact in the ultimate union,
a single finite cylinder already witnesses this strict inequality.
Thus its needed coefficients were adjoined at a finite later
round. This construction does not require cohomology to commute
with countable unions of measured models.
Initial large
integer representatives are allowed in arbitrary physical
orbits. They never enter observation-complexity bounds.

For an increasing multi-index $I$ of size $l$ and a hyperintegral
coefficient $c$, write $R_{I,c}=c\,\Alt_I(u_{i_1}\smile\cdots
\smile u_{i_l})$, where $u_i(s)$ is the centred lift of $s_i/p$.
This cochain is reduced modulo one after forming the product.
Different fixed lift conventions change it by lower raw words
with bounded integral gates. For $l\ge2$ its top symbol depends
only on the residue in $C_l$. An ordinary rational coefficient
times bounded real lifts has a degree-one profile. A coefficient
$P^l d/m$ with fixed denominator $m$ gives a function of the
integers $p u_i(s)\bmod m$. If $u'_i$ is the lift of the fixed
$m$th root of the coordinate then
$p u_i\equiv -p(m u'_i-u_i)\bmod m$, and the expression in
parentheses is a bounded integer. Thus these functions also
have linear profiles. The analogous assertion in weight one
is read after passing to the spatial anchor fibre.

\subsection{The two descriptions of the boundary in the old stage}
For a positively weighted rational space $T=\bigoplus_l T_l$,
let $\mathcal L_l$ be the finite-support coalgebra dual to the
weight-$l$ part of the free graded Lie algebra on letters
$T_l^*$ of Lie degree $l$. Define first on finite-dimensional
graded subspaces and take the functorial union; only finite
support is used. Put $\mathcal L_l=T_l\oplus\mathcal L_l^{\rm br}$
using the splitting by letter length. Write $\CE_{<n}(T)$ for
the subalgebra of its Chevalley--Eilenberg cochain algebra on
generators $\mathcal L_l[l+1]$, $l<n$.
\begin{lemma}\label{scalar-range}
Through cohomological degree $n+2$ the cohomology of
$\CE_{<n}(T)$ consists of the unit, the singletons $T_l$
in degree $l+1$ for $l<n$, and
$d_{\CE}\mathcal L_n^{\rm br}$ in degree $n+2$.
In particular $H^{n+1}=0$.
\end{lemma}
\begin{proof}
The full Lie algebra has tensor enveloping algebra. Its
augmentation ideal is freely generated as a one-sided module
by the letters. The two-term resolution computes full
cohomology as the unit plus the singletons $T_l[l+1]$.
In the specified range a primitive absent from the truncation
can only contribute in degree $n+1$ via a single generator of
weight $n$. The differential of that generator is injective
on its bracket part, since every bracket word of length at
least two is spanned by brackets of lower-weight elements.
An old boundary in degree $n+2$ cannot have weight $n$:
an old degree-$(n+1)$ monomial has at least two factors if
it has weight $n$, which would give degree at least $n+2$.
Finally an old cochain has no linear part on a singleton of
weight $\ge n$, so cannot represent such a full class.
This computation respects finite subspaces and filtered unions.
\end{proof}

The following two comparisons are used in the induction.
First, for a word $w$ on the spatial atoms there is a physical
cochain $B_w$ of arity and degree $|w|$ with pure normalized
top symbol and old differential. Its relative transgression
in arity $n$ is the class of $(\Omega^2)_w$ on $Y_{n-1}$.
On small absolute anchor vertices the bounded integral series
$\Omega$ satisfies $dB=B\Omega$, $d\Omega=-\Omega^2$, and
the singletons give the Bocksteins of the corresponding
relative atomic classes. This is integral right reduction of
the ordered real word series. The comparison of ordered
cochains with polynomial forms through strict associative
differential graded algebras identifies these identities
with a defining system of the Hirsch model. If the old
relative model is $\CE_{<n}(T)$ and the earlier singletons
represent the labelled generators there, the classes
$(\Omega^2)_w$ span $d_{\CE}\mathcal L_n^{\rm br}$.
Indeed the induced Lie map through the old weights takes
each letter to its tensor letter plus terms with more letters.
On the first possible tensor length its value on a Lie word
is its ordinary graded associative expansion. The dual of the
inclusion of the free Lie algebra in the tensor algebra is
surjective at each finite weight and finite support. Induction
on letter length gives the full spanning statement. These
are respectively Theorems~\ref{raw-main} and~\ref{lie-detection}.

Second, under the same induction hypothesis use the spectral
sequence of the $K_0$ action on $Y_{n-1}$. Its second page is
\[
 E_2^{a,b}=H^a(BK_0;\Q)\otimes H^b(Y_{n-1};\Q).
\]
One can take the horizontal group bar and the vertical
simplex cochains. Resolving the common translation of
absolute anchor vertices computes $X_{n-1}$. The action on
each countable rational cohomology group is trivial: cochains
vary continuously in measure under translation, and boundaries
are an analytic subgroup of countable index in the Polish
space of cocycles, hence open. Connectedness of $K_0$ fixes
each orbit in their discrete quotient. The same argument
permits measurable selection of primitives with a parameter.

On $S^b\otimes T_l$ the $d_2$ is the polynomial Koszul
differential $\partial$ composed with $C_l\to C_{l-1}$,
after normalizing each alternation by $l!$ and choosing signs
consistently. It vanishes for $l=1$. Here
$\partial(x_i)=y_i$, where the $x_i$ are exterior variables.
We record why this also gives representatives in the
\emph{old} sequence for the missing incoming boundaries at
$l=n-1$. On the resolved vertices correct $u_i$ by its bounded
carry $Q_i$ to a vertically closed raw letter $\theta_i$.
A simultaneous anchor translation changes this by the vertical
differential of a bounded integral mark $m_i$. The total
one-letter expression $\Theta_i=\theta_i-m_i$ has differential
$-y_i$ in horizontal degree two. The total word
$c\Alt(\Theta_{i_1}\cdots\Theta_{i_n})$ minus the vertical
physical word $R_{I,c}$ is an old total circle cochain: every
term in the difference has at least one bounded integer gate
and at most $n-1$ real letters. Its differential therefore
represents the same old class as $\delta R_{I,c}$ and starts
in horizontal degree two. In that degree the integral
Bockstein is, up to the fixed normalization,
\begin{equation}\label{scalar-edge}
           \partial\big(\rho_n(c)x_I\big)\in
                S^1\otimes C_{n-1}\otimes\bigwedge^{n-1}V .
\end{equation}
Explicitly take bounded componentwise real lifts of the circle
differential supported in horizontal degrees at least two
and differentiate. The horizontal-degree-two part is its
vertical Bockstein. Moving an even base carry past the other
letters induces the usual product on vertical cohomology.
This is the calculation of Theorem~\ref{anchor-d2}. Its use of corrected
real lifts is before taking standard parts of the raw words.

\subsection{The two edges of the obstruction calculation}
The group $K_0$ records the $r$ spatial characters and their
rational roots.  The fibre $Y_j=X_j\times_{BK_0}EK_0$ resolves
their common translation.  Over it the raw alternating coordinate
has a closed representative after correcting each lift by a bounded
carry.  On the unresolved base the first differential of this
representative generally survives.  For example a normalized
weight-two coordinate on spatial axes $i,j$ has first differential
\[
  y_i\otimes \rho_2(c)x_j-y_j\otimes \rho_2(c)x_i ,
\]
up to the common orientation sign.  The $y_i$ are integral
coordinate carries, $x_i$ are exterior labels, and
$\rho_2:C_2\to C_1$ forgets the last residue digit of the raw
coefficient.  The correct lifted one-cochain has both a vertical
term, the physical angular difference corrected by an integer,
and a horizontal term, the integer recording the change under
common translation.  Its total differential has horizontal degree
two.  Theorem~\ref{anchor-d2} applies the product rule to these
corrected lifts.  Multiplication by a potentially unbounded
physical coefficient occurs before any passage to standard parts.

In total degree $n+2$ the restriction to $Y_{n-1}$ first sees the
bracket row of Lemma~\ref{scalar-range}.  Physical ordered words
remove that row.  The positive horizontal filtrations are then
governed by the Koszul differential just illustrated.  At the
top of the truncated Koszul strand, a missing incoming boundary
has filtration two.  Before the $n$th layer is adjoined it already
has a representative on the old stage.  In the expansion of the
alternating total word, subtract the physical vertical $n$-letter
word; every term of the difference contains an integer correction
and at most $n-1$ raw letters.  Hence this difference belongs to
the old model.  The Bockstein of the old differential has the edge
displayed in~\eqref{scalar-edge}.  An incoming $d_2$ that could
erase it would require $H^{n+1}(Y_{n-1},\mathbb Q)$, which vanishes
by Lemma~\ref{scalar-range}.  Higher incoming differentials have
negative horizontal source.  The bottom of each strand is represented
by actual finite characters or alternating determinants multiplied
by coordinate carries.  The proof of Theorem~\ref{scalar-ind}
subtracts these representatives in increasing filtration.  It
therefore needs representatives for every surviving class, with
no assumption of degeneration of the entire spectral sequence.

\paragraph{Finite observation of exactness.}
The model and its enlargements are built from countably many
physical observations.  A twist may first become measurably exact
at the end of those enlargements.  For a chosen terminal coordinate
$u$, include a countable dense family of finite old cylinder phases
$v$ and test $\|\exp(2\pi i\delta(u-v))-1\|_2$ against the fixed
small-repair threshold.  Whenever the strict inequality holds,
use finite repair and include the coefficients of the resulting
finite determinant in a later round.  Perform this operation also
for every chosen rational combination of coordinates.  If exactness
holds in the ultimate old model, one finite approximant satisfies
the strict inequality, since the bar differential involves only
finitely many measure-preserving face maps.  This gives precisely
the saturation needed in Theorem~\ref{scalar-ind}.  It entails no
continuity assertion for the cohomology of an increasing union of
measured models.

We use the same countability convention in
Section~\ref{ch:anchor}.  Its coefficient identities may be
written in the full rationalized ring of hyperintegers.  Each
application to a measured tower takes place inside the countable
subring closed under the finite residue operations and subsequent
catalogue enlargements of Section~\ref{ch:scalar}.  In particular
the group used as the discrete coefficient group of the measured
spectral sequence is countable.  A dual of the full algebraic
ultraproduct need not be metrizable.

The final use of physical exactness has the same order of
quantifiers.  A finite model expansion is chosen first.  Its
identities are transferred on finitely many faces to an accuracy
small enough for finite cocycle repair.  A combination of genuine
finite-group classes which is that close to a coboundary is an
exact finite-group coboundary.  Reduction modulo $p$ and the
ordinary finite Bockstein test the remaining determinant and
carry coefficients.  Terms already exhibited as physical
transgressions have exact primitives before this test.  In
Theorem~\ref{scalar-main} the initial repairs are the operations
that can multiply the input error $t$.  The accuracy of subsequent
finite transfers is chosen after their finite list of operations,
using the additive error $\epsilon$.

\subsection{Induction over the degree}
\begin{theorem}\label{scalar-ind}
The saturated resolved fibre $Y_j$ has a rational Hirsch model
isomorphic, after triangular changes of generators, to
$\CE_{\le j}(T)$. The singleton of each weight is represented
by the relative Bockstein of its corrected raw alternating atom.
In degree $n+2$ on $X_{n-1}$ every class is a finite sum of
physical word transgressions, physical raw-atom transgressions,
and genuine finite-group classes of carry monomials times
angular determinants.
\end{theorem}
\begin{proof}
At $j=1$ the resolved linear group has residual character
space $(R/\Q)\otimes V$. The rational cochain model is the
polynomial algebra on these degree-two characters.
Suppose the claim for $j=n-1$, starting with $n=2$.
By Lemma~\ref{scalar-range} and word detection, arbitrary classes
of global degree $n+2$ can be reduced by the transgressions of
physical words to classes with zero fibre restriction.
This uses actual physical realizations for rational multiples:
for a normalized degree-$n$ cochain symbol, simultaneous
inverse-$b$ dilation of its $n$ bar increments followed by
$b^{n-1}$ tensor copies divides the symbol by $b$.
It commutes with $\delta$ and realizes the division of its
transgression in rational cohomology. No primitive is
divided pointwise. We can also use this operation in
selecting a rational basis of bracket preimages.

Consider a remaining class of positive horizontal filtration.
In total degree $n+2$ its positive-filtration terms on $E_2$
are the base row and the terms $S^b\otimes T_l$ with
$2b+l+1=n+2$, $b\ge1$. Indeed
Lemma~\ref{scalar-range} accounts for every positive fibre row up to
degree $n+2$. The bracket row occurs only at filtration zero
in this total degree. For computing $d_2$ into or out of the
displayed positive slots the extra bracket row does not occur
either: an incoming $d_2$ would have fibre degree $l+2\le n+1$.
Split $C_l$ along the successive surjections into the sum of
$D_i=\ker(C_i\to C_{i-1})$ for $1\le i\le l$. Thus
$D_1=R/\Q$, $D_i=P^{i-1}O/P^iO\simeq R$ for $i\ge2$.
On each strand $D_i$ the complex is the Koszul complex for
the polynomials $y_1,\ldots,y_r$ down to wedge degree $i$.
Exactness above this degree and the missing differential out
of the bottom leave there $D_i\otimes\operatorname{im}\partial_i$.
Truncating at $l=n-1$ also leaves the missing incoming
boundaries in $S^1\otimes T_{n-1}$. These are exactly
\eqref{scalar-edge}, by surjectivity of $\rho_n$. If $n>r$ this
space is zero. The old representatives of \eqref{scalar-edge} are
actual global cocycles of filtration at least two. Subtract
them, using raw-atom transgressions, in this filtration.

The remaining bottom classes have global cocycle representatives.
For $i\ge2$ these are the Bocksteins of products of coordinate
carries and the circle determinant
\[
             t_p\det\big((s_b)_{j_c}\big)_{b,c\le i}/p,
       \qquad t=[t_p]\in R .
\]
Indeed the coefficient of the raw word is $P^{i-1}t$, for
which all terms involving a correction $Q_j$ are integral.
For $i=1$ choose a rational section $R/\Q\to R$ and include
the corresponding actual characters; the pure base row
supplies its complementary rational coefficients. The base
monomials of positive degree are the Bocksteins of one spatial
character times the remaining coordinate carries. Select a
linear complement to the polynomial Koszul boundaries at
each bottom row, including the top truncated bottom.
The resulting representatives span all remaining $E_3$ slots
in the specified total degree, and lift to actual global
cocycles. To express a given filtered class, subtract the
lifts in ascending horizontal filtration. A later incoming
differential can at most reduce the span required in its
target. The number of filtrations is finite. This proves the
assertion on $H^{n+2}(X_{n-1})$ using the old model alone.

Moreover the selected bottom representatives are independent
on the finite groups. In mod-$p$ cohomology the reduction of
their integral Bockstein is $i!t_p\partial(y^\alpha x_I)$.
Different $i$ have different exterior degree; at $i=1$ the
two chosen scalar coefficient spaces are complementary.
Ordinary Koszul exactness proves injectivity on the chosen
complements. A nonzero finite set of coefficients survives
on an ultrafilter set of primes. For rational base coefficients
use the corresponding inverse-dilated character on one slot.
If a class of the old circle model is physically exact and
the indicated expression for it contains such a bottom
combination, then that combination is physically exact on
an ultrafilter set. Indeed transfer the measurable old
coboundary to any sufficiently small accuracy. Subtract the
actual physical words and the genuine closed bottom terms.
The residual is a small closed finite cochain, hence exact
by the scalar small-cocycle lemma. Finite detection therefore
forces the selected bottom coefficients to be zero.

We determine the new character space $E_n$. Its restriction
of the transgression to the old resolved fibre is onto the
bracket row, by the word calculation. If $\lambda\in E_n$
has zero such restriction, its global old twist is physically
exact, being the differential of its physical scalarization
in the limit. In the preceding filtered calculation it has
no bracket component. Subtract raw $n$-atoms to remove
\eqref{scalar-edge}; finite detection kills the remaining bottom
classes. The resulting character thus has globally
cohomologically trivial twist. Such a character is a sum
of the symbols of the genuine angular $n$-determinants.
To see this, transfer an old primitive of the twist, subtract
it from its physical scalarization, and repair the resulting
small cocycle defect. This gives a genuine physical
$n$-cocycle modulo a small error and an old observer.
For odd $p$ the cohomology $H^*(A,\F_p)$ is
$\F_p[y_1,\ldots,y_r]\otimes\bigwedge(x_1,\ldots,x_r)$
and the circle class of each positive-degree cocycle is
represented by a sum of the corresponding angular words.
This follows from the cyclic resolutions and the split
integral K\"unneth sequence, which gives exponent $p$ in
positive integral cohomology. The full signed alternation
annihilates every bar coboundary as well as every word
containing a symmetric carry. What remains is a sum of
genuine angular determinants. On an alternating symbol the
same operation acts by $n!$. Applying the nilcharacter bias
criterion at a sufficiently small fixed error and using
torsion-freeness identifies the original top symbol. Saturate
the catalogue to include the finitely many determinant
coefficients encountered for each symbol. Divisibility is
available as above. The coefficient $P^{n-1}t$ in a raw
atom already realizes each determinant.

It remains to verify that the resulting list of relative
singletons has precisely the declared space $T_n$. Their
relative transgressions vanish since their corrected fibre
cochains are closed. A linear relation among their top
symbols implies that the global old transgression vanishes.
The class \eqref{scalar-edge} of this transgression is forced to
be zero already at $E_2$. At position $(2,n)$ the only
possible incoming $d_2$ is from $H^{n+1}(Y_{n-1})=0$,
and a later incoming source has negative horizontal degree.
As this edge was represented by a cocycle of filtration two,
no outgoing differential can kill it. The map
$\partial:\bigwedge^n V\to V\otimes\bigwedge^{n-1}V$ is
injective, by alternation, so all lower coefficient residues
$\rho_n(c)$ vanish. The remaining coefficients give
$P^{n-1}t$ with $t\in R$. A nonzero angular determinant
sum has nonzero top symbol. Indeed its rectangular
$n$-fold derivative in the $n$ separate argument slots is
a nonzero multilinear form in the corresponding independent
increments; its mean exponential tends to zero by orthogonality
in the last slot and the polynomial zero bound. A degree-
$(n-1)$ observation has the compact missing-corner expansion
on this same box, so cannot correlate with this phase.
This proves injectivity also for repeated coefficient tests
on a finite family of distinct spatial $I$. Together with the
coefficient calculation above, it gives the exact sequence
\[
   0\longrightarrow T_n\longrightarrow E_n\longrightarrow
       d_{\CE}\mathcal L_n^{\rm br}\longrightarrow0 .
\]

Finally choose a basis of the bracket part with preimages
in the ordered physical words. Over $Y_{n-1}$ its actual
Hirsch differentials represent the desired
$d_{\CE}\mathcal L_n^{\rm br}$, so subtract old primitives
of the discrepancies from their generators. For each atom
the corrected fibre cocycle has a closed integral Bockstein
with the corresponding leading generator on the new flat
layer, as explained above; use this closed element as
the new singleton generator. These changes are triangular
isomorphisms in the Hirsch algebra: in degree $n+1$ the
only non-old term is linear in the new generators.
Their restriction to the flat extension gives an invertible
map on this linear part by the exact sequence just proved.
All earlier generators are kept. The new fibre algebra is
therefore strictly $\CE_{\le n}(T)$, with its specified
singleton representatives. This completes the induction.
\end{proof}

\paragraph{What finite detection must distinguish.}
An identity in the limiting model gives finite approximations to
cochains, and hence arbitrarily small defects, on an ultrafilter-large
set of primes. It does not assert that an arbitrary finite cochain is
a coboundary. Here the error left after subtracting the representatives
is \emph{closed}. The small-cocycle lemma in Section~\ref{ch:repair}
then makes it a coboundary at each of these primes. This extra step is
what allows the ordinary cohomology of $\F_p^r$ to detect a coefficient
of the limiting expression. Without closedness even a cochain supported
on one simplex could defeat an inference from a small norm to an exact
identity.

\subsection{Returning to the finite group}
\begin{proof}[Proof of Theorem~\ref{scalar-main}]
There are two error parameters. The given $t$ measures the distance
of the input from the degree-$(n-1)$ observation. We may choose an
auxiliary tolerance $\xi$ as small as we wish. Constants multiplying
$t$ must be independent of the complexity of the observer.

Choose an angular representative $W_p$ of the given unit observation.
Since $\kappa_p$ is a coboundary, $\delta\kappa_p=0$, and the triangle
inequality for the $n+3$ face terms gives
$d_2(\delta W_p,0)\le(n+3)t$. The cochain $\delta W_p$ is closed.
Apply Lemma~\ref{repair-fixed-characteristic-quadratic-primitives:lem:repair}
to find $R_p$ with the same differential as $W_p$ and with
$d_2(R_p,0)\ll_n t$. Here $d_2$ denotes normalized chordal distance
on phases. The profile assertion of that lemma applies because $\delta W_p$
is itself a product of degree-$(n-1)$ observations pulled back under
affine face maps. Thus $g_p=W_p-R_p$ satisfies $\delta g_p=0$ exactly,
and $e(g_p)$ has a degree-$(n-1)$
approximation profile at every fixed accuracy.

We still need $g_p$ to be a coboundary. Its difference from $\kappa_p$
is closed and satisfies $d_2(g_p-\kappa_p,0)\ll_n t$. A second
application of the small-cocycle lemma, after decreasing $t_n$ in
terms of $n$, gives $g_p-\kappa_p=\delta D_p$ with
$d_2(D_p,0)\ll_n t$. This application requires no approximation
profile for $D_p$.

Suppose now that the asserted complexity bound fails with $n,r,M$ and
$\epsilon>0$ fixed. Pass to a sequence on which the least admissible
complexity tends to infinity. The primes must tend to infinity on a
subsequence: on a bounded set of finite grids every circle function
can be realized by Lipschitz interpolation of a real argument followed
by exponentiation. Take the countable saturated model for the profiles
of the $g_p$. Its limit $g$ is a measurable cocycle, because the bar
faces have the correct marginals. Apply Theorem~\ref{scalar-ind} to
the integral Bockstein of $g$. The finite detection argument in its
proof applies because \emph{each} $g_p$ is a coboundary. It kills the
coefficients of the surviving finite-group classes. The other terms
are transgressions of actual physical words or alternating coordinates.
Consequently $g$ is a sum of their differentials and an old measurable
coboundary. Only finitely many words occur in this equality.

Denote by $Q_p$ the resulting sum of physical primitives, of degree-$n$
profile. Approximate the old measurable primitive by a unit observation
$e(H_p)$ of degree $n-1$ at tolerance $\xi$. One may approximate a
bounded real argument on a finite product nilmanifold and exponentiate.
On an ultrafilter-large set,
\[
                  d_2(g_p-\delta Q_p-\delta H_p,0)\ll_n\xi.
\]
The cochain inside this norm is closed term by term, so the finite
small-cocycle lemma supplies $J_p$ of size $O_n(\xi)$ whose differential
is exactly that cochain. We may now write the primitive down:
\[
               b_p=Q_p+H_p+J_p-D_p,\qquad \delta b_p=\kappa_p .
\]
The first two terms have a degree-$n$ profile and the last two terms
have total size $O_n(t+\xi)$. Choose $\xi$ small enough in terms of
$n,\epsilon$, and approximate the first two terms to the remaining
accuracy. The complexity is fixed on an ultrafilter-large set, in
contradiction to the choice of the sequence. This also shows which
operations contribute to $C_nt$: they are the two finite repairs
made before taking the limit.
\end{proof}

\section{Integration at the coordinate stabilizers}\label{ch:stabilizer}
Let $A=\F_p^r$ with $r$ fixed, and write circle cochains additively.
We use the ordinary inhomogeneous bar differential with trivial
coefficients. Write $d_2(u,v)=\|e(u)-e(v)\|_2$ for uniform measure on
the appropriate power of $A$. Here $e(t)=\exp(2\pi i t)$. A degree-$d$
observation means a bounded Lipschitz function on a rational filtered
nilmanifold evaluated along a periodic polynomial orbit of degree at
most $d$. A globally unit observation has a circle-valued observer.

\begin{theorem}\label{stabilizer-main}
Fix $a\ge3$ and $r\ge1$. Assume the following critical scalar theorem
in rank $r$. If an exact $a$-coboundary is within $u\le u_*$ of a
globally unit degree-$(a-2)$ observation of complexity $M$, it has an
exact primitive within $C_*u+\epsilon$ of a globally unit
degree-$(a-1)$ observation of complexity $O_{a,r,M,\epsilon}(1)$.
The threshold and the coefficient are independent of $M,\epsilon,p$.
Then for every $D\ge a-1$ an exact $a$-coboundary $c$ within
$t\le t_a$ of a globally unit degree-$D$ observation of complexity
$M$ has an exact primitive within $C_at+\epsilon$ of a globally unit
degree-$D$ observation of complexity $O_{a,r,D,M,\epsilon}(1)$.
The constants $t_a,C_a$ in the last assertion depend only on $a$.
\end{theorem}

Use the physical realizations of the stages $X_d$ from Section~\ref{ch:symbols}. The face labels in arity $d$ are scalarizations of alternating, separately additive symbols on $d$ successive $A$-arguments. Cochains on the model transfer jointly on any fixed set of faces and their permutations by the finite-cylinder argument there. Write $d_2(u,v)=\|e(u)-e(v)\|_2$. 
\paragraph{Higher-degree inputs at a stabilizer.}
For Theorem~\ref{stabilizer-main} the critical result is used in
arity $a$ at input degree $a-2$.  Lemma~\ref{stabilizer-descend}
first removes degrees $D,D-1,\ldots,a-1$ from a cocycle modulo
measurable coboundaries.  In the only step with a new coordinate on
the entire $a$-face, the conditional Fourier equation on a boundary
forces its character to be constant.  Indeed two adjacent $a$-faces
have the same character almost surely.  Join disjoint $a$-faces,
change their vertices one at a time and use the equalities in
that common finite simplex.  The data on the disjoint faces are
independent by the rooted simplex law, so their common character
is deterministic.  Transfer the resulting identity on a single
physical tuple and alternate its arguments.  Each of the $a!$
permutations preserves uniform measure and increases the total
error by at most the single-tuple bound.  Exact physical
coboundaries have zero alternation.  The alternating symbol of
the new character is $a!$ times that character.  The symbol bias
criterion and torsion freeness force it to vanish.  At degree
$a-1$ the competing group is $H^1(X_{a-2},\widehat F)=0$ by
connectedness of the linear base and the degrees of the higher
extensions.  This explains both the physical use of exactness
in the top step and the cohomological range of the descent.

\begin{lemma}\label{stabilizer-descend}
Let $a\ge3$ and $D\ge a-1$. Suppose physical exact $a$-coboundaries
$g_p$ have degree-$D$ profiles at every accuracy with uniform
complexities. If $g$ is their model limit, then on $X_D$
\[
                     g=\gamma+\delta v ,
\]
where $\gamma$ is pulled back from a measurable $a$-cocycle on
$X_{a-2}$. The primitive $v$ is measurable on $X_D$.
\end{lemma}
\begin{proof}
For $d>a$, the new $d$-faces introduce no variables in arity $a$.
The old arity-$(a+1)$ marginal is unchanged, including when
$d=a+1$, so the old cocycle identity is preserved in both directions.
Independent proper-face marks induce isomorphisms on measurable
simplex cohomology by the joined-vertex comparison (Section~\ref{ch:join}).
This descends the class past every $d>a$.

Suppose the $d=a$ layer is present. The Fourier equation on the
boundary of an $(a+1)$-simplex implies that any $a$-cocycle has
the form $\lambda(T_a)+b$ on this layer, with $b$ depending only
on the old simplex and the free marks. Indeed the first $a+1$ faces
have independent uniform labels conditional on the old data, and
the last signed label is their signed sum plus the old twist.
The product of the first $a+1$ Fourier supports is therefore on
the diagonal after removing signs. Each support must be a singleton
and the character agrees on all faces. Connecting disjoint
$a$-faces through adjacent faces makes this common character
constant, since the old data on disjoint faces are independent.
The equation for $b$ is $\delta b=-\lambda(\Omega_a)$. As its
right-hand side is old, the free-mark isomorphism first supplies an
old cochain with this same differential, and then descends the
residual cocycle modulo a coboundary. Consequently on $X_D$ we have
\begin{equation}\label{stabilizer-pre}
           g=\lambda(T_a)+u+\delta v_1,\qquad u\text{ on }X_{a-1}.
\end{equation}

We show $\lambda=0$ using the physical exactness of $g_p$.
For any abelian group and any $(a-1)$-cochain $h$,
\[
 \Alt(\delta h)(x_1,\ldots,x_a)
 :=\sum_{\sigma\in\mathfrak S_a}\operatorname{sgn}(\sigma)
      (\delta h)(x_{\sigma(1)},\ldots,x_{\sigma(a)})=0 .
\]
The terms merging adjacent arguments cancel under their transposition.
The two endpoint sums cancel by cycling the omitted argument.
Transfer \eqref{stabilizer-pre} within $\xi$ and apply this identity to $g_p$
and the actual differential of the transferred $v_1$. If
$U_{\lambda,p}$ is the original scalarization, then
$\Alt U_{\lambda,p}$ lies within $O(a!\xi)$ of a globally unit
degree-$(a-1)$ observation (the negative alternation of the
approximant to $u$). Choose $\xi$ small enough to have correlation
at least $1/2$. Expanding the finitely many scalar charts in this
alternation shows that a coordinate of the signed permutation tensor
of the single top nilcharacter has positive correlation with a lower
comparison, by the chart description above. The symbol of that tensor
is $a!\lambda$, since $\lambda$ is fully alternating. The nilcharacter
bias lemma and torsion freeness \cite[Appendix E]{GTZ} give $\lambda=0$.
In particular this argument makes no claim about the alternating
symbols of general physical cohomology classes in rank at least $a$.

At $d=a-1\ge2$, the joined-vertex comparison (Section~\ref{ch:join}) gives
a surjection
\[
    \Hs^{a}(X_{a-2},\T)\ \longrightarrow\ \Hs^{a}(X_{a-1},\T).
\]
Indeed the positive circle fibre rows through degree $a$ consist
only of its character row at $a-1$. The only competing total-degree
slot is $(1,a-1)$. It vanishes because
$\Hs^1(X_{a-2},\widehat F)=0$ for the discrete rational character
space $\widehat F$. This latter vanishing starts with continuity
of measurable homomorphisms from connected $K$ to $\widehat F$.
Subsequent extensions with face dimension at least two preserve it,
as do independent marks. The transgression into the base can take
a quotient of the base group and does not affect surjectivity.
Combining the layers proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stabilizer-main}]
On a putative failing sequence fix $a,r,D,M,\epsilon$. Bounded primes
can be discarded: torus interpolation of a bounded real argument on a
fixed finite grid realizes an arbitrary primitive by a globally unit
observation. Write $W_p$ for the phase of the given observer.
The cocycle $\delta W_p$ has distance at most $(a+2)t$ to zero.
Apply structured small-cocycle repair to find $R_p$ with
$\delta R_p=\delta W_p$, $d_2(R_p,0)\ll_a t$, and a uniform degree-$D$
profile at every accuracy. For the profile assertion use the repair
proof in Section~\ref{ch:repair}: its operations are affine cochain
substitutions, bounded products and cutoffs, and averages, the latter
approximated by finite sampling with fixed affine translates. The
constants in the norm bound use only the cochain degree. Now
$g_p=W_p-R_p$ is closed and within $O_a(t)$ of $c_p$. Small repair
once more gives $g_p-c_p=\delta d_p$ with $d_2(d_p,0)\ll_a t$.
Thus $g_p$ is exact and satisfies the hypothesis of Lemma~\ref{stabilizer-descend}.

Transfer $v$ and $\gamma$ given by that lemma at accuracy $\xi$ to
globally unit physical observations $V_p$ of degree $D$ and $G_p$ of
degree $a-2$. On a tail,
\[
                   d_2(g_p-\delta V_p,G_p)\le (a+3)\xi .
\]
The first entry here is an \emph{exact physical coboundary}: both
$g_p$ and $\delta V_p$ are exact. The second entry need only be
an observation. Apply the assumed critical theorem to the first
entry to obtain an exact primitive $h_p$ within
$C_*(a+3)\xi+\epsilon/3$ of a globally unit degree-$(a-1)$
observation. Then $V_p+h_p-d_p$ is an exact primitive of $c_p$.
Choose $(a+3)\xi\le u_*$ and $C_*(a+3)\xi\le\epsilon/3$ before
choosing the finite cylinders. The product of the two structured
observers has degree at most $D$. It lies within $C_at+\epsilon$ of
this primitive, with complexity bounded along the sequence. This
contradicts failure of the claimed uniform bound.
\end{proof}

\subsection{Arity two}
For $a=2$ and $D\ge1$ the same conclusion follows directly from
the ordinary periodic $U^{D+1}$ inverse theorem, without the critical
assumption. In multiplicative notation write $z=e(b)$,
$c=\delta b$, and let $W$ approximate $e(c)$. Then
\[
 G(s)=\E_t W(s,t)z(s+t)\overline{z(t)}
       \quad\text{satisfies}\quad \|z-G\|_2\le t .
\]
For each one-bounded $w(s)$ and every $\eta>0$ the root-corner
completion of the degree-$D$ weight followed by Cauchy--Schwarz gives
\[
 |\langle w,G\rangle|\le C_{M,D,\eta}\|w\|_{U^{D+1}(A)}+\eta .
\]
Use $\ker t$ and $\ker(s+t)$, which fix the two arbitrary rows,
and $D-1$ further full directions on $A^2$; all $D+1$ increments
project uniformly to $s$. Apply the ordinary inverse theorem and
the bounded energy increment argument to obtain a bounded-complexity
nilsequence factor with conditional expectation $z_0$ such that
$\|z-z_0\|_{U^{D+1}}$ is as small as prescribed. One may use
finite quantizations of inverse observers with randomized continuity
thresholds, so that the finitely many bounded factor functions admit
Lipschitz approximants in $L^2$ at a chosen accuracy with uniform
bounds. Orthogonality gives
$\|z-z_0\|_2^2\le t\|z-z_0\|_2+|\langle z-z_0,G\rangle|$.
Taking the latter error sufficiently small yields
$\|z-z_0\|_2\le t+\epsilon/4$.
The nearest circle phase to $z_0$ on each atom has distance at most
$2t+\epsilon/2$ from $z$. Approximate its bounded real argument on
that finite factor and exponentiate to obtain the required globally
unit observation. The primitive here is the original $b$.

\manuscriptpart{Analytic and algebraic inputs}
\section{A fixed scalar phase from a large directional norm}\label{ch:frame}
\subsection{Conventions and the scalar conclusion}
Our starting point is the spectral reduction of Green, Leng and Peluse
for the three-direction norm \cite[\S\S3--5]{GLP}. There one obtains
a positive operator on each fibre, selects a spectral projection of
fixed rank, and reads off its kernel on translated diagonals.
Here the approximations on those diagonals are built from the cube
averages with one subgroup omitted.
Starting from a large norm, we seek one phase $q$ which correlates
with $f$ and all of whose derivatives have lower-order approximations.
The choice of $q$ must precede the error tolerance. We first establish
the assertion with a bounded scalar function $w$ in place of a phase,
using a family of positive operators on subgroup cosets. The conclusion
for a phase is Corollary~\ref{frame-as:cor:fixed-phase}.

\begin{definition}\label{frame-as:def:notation}
Let $G$ be finite abelian, $k\ge2$, and
$\HH=(H_1,\ldots,H_k)$ with $H_1+\cdots+H_k=G$.
All measures are normalized, and
$\ip uv=\E_x\overline{u(x)}v(x)$. Write
\[
 T_hu(x)=u(x+h),\quad \Delta_hu=u\overline{T_hu},\quad
 \norm u_{\HH}^{2^k}
 =\E_{x,h_i\in H_i}\prod_{\omega\in\{0,1\}^k}
       \mathcal C^{|\omega|}u(x+\omega\cdot h).
\]
Let $\LL_i$ be the list with $H_i$ omitted. The ordinary dual
$\D_{\LL_i}u$ is the punctured cube average with conjugations
$\mathcal C^{|\omega|+1}$. The joined algebra $\A_*(L)$ consists
of sums of at most $L$ products of at most $L$ ordinary omitted
duals with one-bounded inputs, with total coefficient mass at most
$L$. A full multilinear dual $\D_{\HH}^{\rm mix}$ allows an
independent one-bounded input at every nonzero cube vertex.
A global kernel uses $Ku(x)=\E_yK(x,y)u(y)$; its slice is
$K_t(x)=K(x,x+t)$. A local kernel on an $H_i$-coset uses the
probability measure of that coset instead.
\end{definition}

\begin{lemma}[Bounded algebra and kernel calculus]
\label{frame-as:lem:calculus}
The algebras $\A_*(L)$ have controlled finite closure under
sums, products, conjugation and translation. Suppose finitely many
functions, each bounded by $B$, have algebra approximants at every
positive $L^2$ accuracy with uniform profiles. Every bounded
continuous function of their values, with specified modulus of
continuity, has the same property. Its required input errors depend
only on the requested output error, $B$, the number of inputs and
the modulus; they do not depend on input complexity.

If global kernels $K,L$ are pointwise bounded and their displacement
slices have such profiles, the kernels $KL$ and $K^*$ have such
profiles. A polynomial in these operators also has them. If an
operator is supported on a fixed projection $P$ with
$P(x,x)\le B^2$, operator-norm error $\theta$ gives pointwise
kernel error at most $B^2\theta$.
\end{lemma}
\begin{proof}
An ordinary dual commutes with translations and conjugations;
$\D_{\LL_i}1=1$. Expanding finite products proves the first
closure claims. Clip each supplied approximant to the disk of
radius $B$. Clipping is a contraction and fixes its exact input.
On the bounded range of the supplied algebra expression, a positive
bivariate Bernstein polynomial approximates clipping uniformly.
Its output remains in that disk. The polynomial degree may depend
on the supplied complexity, but its requested uniform error does
not. Approximate the final continuous function uniformly by a
polynomial on the fixed input cube. Bounded product telescoping
now fixes all input errors before their complexities are known.

For the kernel assertions use
\[
 (KL)_t(x)=\E_aK_a(x)L_{t-a}(x+a),\qquad
 (K^*)_t(x)=\overline{K_{-t}(x+t)}.
\]
Sample the first bounded average in $L^2(G)$, and apply the
bounded product assertion to the finitely many selected inputs.
Polynomial expansion proves the remaining closure claim. Finally
write an operator error as $PEP$ and apply Cauchy--Schwarz to
the evaluation vectors in $\operatorname{ran}P$; their squared
norms are $P(x,x)$ and $P(y,y)$.
\end{proof}

\begin{theorem}[A fixed scalar directional frame]
\label{frame-as:thm:scalar}
For $k\ge2$ and $0<\varepsilon\le1/2$ there are
$c>0$, $C_w\ge1$ and $L:(0,1]\to[1,\infty)$ depending
only on $k,\varepsilon$ with the following property.
If $|f|\le1$ and $\norm f_{\HH}\ge\varepsilon$, there is
one fixed $w:G\to\C$, $|w|\le1$, with
\[
 |\ip fw|\ge c,\qquad w=C_w\D_{\HH}^{\rm mix},
\]
such that, for every $0<\delta\le1$ and $t\in G$,
\[
 \operatorname{dist}_{L^2}
 (w\overline{T_tw},\A_*(L(\delta)))\le\delta.
\]
The same $w$ works at all accuracies, including $t=0$ for
the amplitude square.
\end{theorem}

\paragraph{The two spectral projections.}
Start with the covariance on each $H_i$-coset. Its trace bound gives
only finitely many local eigenvectors above a fixed threshold, but the
thresholds need not fall into a common gap on every coset. The local
cutoff lemma chooses a threshold with little \emph{average} spectral
mass near it. After composing one such projection for each direction,
the addition map $H_1\oplus\cdots\oplus H_k\to G$ makes the composed
kernel a genuine global kernel. The resulting operator has bounded
global trace. One can now choose an actual gap in its finite spectrum.
A global eigenspace of dimension greater than one still gives a
matrix of translated products. Proposition~\ref{frame-as:prop:separate}
finds an omitted-direction test whose compression distinguishes two
orthogonal vectors; spectral splitting then ends at rank one. The
rank-one kernel has the form $u(x)\overline{u(x+t)}$ on the slice at $t$.

\subsection{Directional separation and spectral refinement}
Lemma~\ref{frame-as:lem:switch} identifies the correct omitted norm
after switching a mixed cube. Proposition~\ref{frame-as:prop:separate}
uses all these test types to detect a nonscalar compression.

\begin{lemma}[Mixed-cube switching]\label{frame-as:lem:switch}
For one-bounded $U,V$, distinct $i,j$, and $m=2^{k-1}$, put
$J_i(U,V)=\E_{h\in H_i}\norm{U\overline{T_hV}}_{\LL_i}^{m}$.
Then
\[
 |J_i(U,V)-\norm U_{\HH}^{2^k}|
 \le2^{k-2}\E_{t\in H_j}
               \norm{\Delta_tU-\Delta_tV}_{\LL_j}.
\]
\end{lemma}
\begin{proof}
Expand $J_i$ as the full cube with $U$ on the $i=0$ face and
$V$ on the $i=1$ face. Pair vertices differing in coordinate
$j$. For fixed $t\in H_j$ the resulting cube has directions
$\LL_j$, with inputs $\Delta_tU$ and $\Delta_tV$ on its
two $i$-faces. Replace the $2^{k-2}$ latter inputs one at a
time. Directional Gowers--Cauchy--Schwarz bounds each replacement
by the displayed $\LL_j$ norm, since all other inputs are
one-bounded. Average over $t$ to restore the self-cube of $U$.
\end{proof}

\begin{proposition}[Separation of orthogonal vectors]
\label{frame-as:prop:separate}
Let $P$ be an orthogonal projection with $\rank P\le R$ and
$P(x,x)\le B^2$, where $B\ge1$. Suppose every unit vector
$u\in\operatorname{ran}P$ obeys $\norm u_{\HH}\ge\mu>0$.
Set $m=2^{k-1}$, $a=(\mu/B)^{2^k}$, and
\[
 \kappa=\min\left\{1,
 B^2\left(\frac{a}{2(m+1)}\right)^m\right\}.
\]
For any orthonormal $u,v\in\operatorname{ran}P$, some
$i$, $h\in H_i$, and $b=\D_{\LL_i}g$ with $|g|\le1$
satisfy
\[
 |\ip u{M_bT_hu}-\ip v{M_bT_hv}|>\kappa
 \quad\hbox{or}\quad |\ip u{M_bT_hv}|>\kappa.
\]
The coefficients are unchanged on compressing the test by any
projection $E\le P$ containing $u,v$ in its range.
\end{proposition}
\begin{proof}
Put $U=u/B$, $V=v/B$, $z=\kappa/B^2\le1$.
Suppose both tests are always at most $\kappa$.
Using $b=\D_{\LL_i}(U\overline{T_hV})$ in the cross test gives
\[
 B^{-2}\ip u{M_bT_hv}=\ip{U\overline{T_hV}}b,
 \qquad J_i(U,V)\le z.
\]
For $t\in H_j$ put $D=\Delta_tU-\Delta_tV$ and test the
diagonal difference with $b=\D_{\LL_j}(D/2)$. Then
$\norm{D/2}_{\LL_j}^m\le z/2$, so
$\norm D_{\LL_j}\le2z^{1/m}$.
Lemma~\ref{frame-as:lem:switch}, for any distinct $i,j$, now gives
\[
 a\le\norm U_{\HH}^{2^k}
 \le z+mz^{1/m}\le(m+1)z^{1/m}\le a/2,
\]
a contradiction. Evaluation in $\operatorname{ran}P$ gives
$|u|,|v|\le B$, justifying one-boundedness throughout.
\end{proof}

\begin{lemma}[Rank-one refinement]\label{frame-as:lem:tree}
Assume Proposition~\ref{frame-as:prop:separate} and suppose every
slice of $P$ has joined-algebra approximations at all positive
accuracies, with one uniform profile. Then $P$ is a sum of at
most $R$ orthogonal rank-one projections with such profiles.
Their bounds depend only on the initial profile and $R,B,\mu,k$.
All projections are fixed before any accuracy request.
\end{lemma}
\begin{proof}
For $E\le P$ of rank at least two apply the preceding proposition
and set $K=EM_bT_hE$. One of $(K+K^*)/2,(K-K^*)/(2i)$
has spectral diameter at least $\kappa/2$ on its range: its
diagonal difference or cross coefficient is at least
$\kappa/2$. An adjacent eigenvalue gap is therefore at least
$\kappa/(2R)$. Split at its midpoint into nonzero $E_+,E_-$.

Lemma~\ref{frame-as:lem:calculus} applies to the exact global kernel formula
\[
 K_t(x)=\E_{a\in G}E_a(x)b(x+a)E_{t-a-h}(x+a+h).
\]
Each integrand is bounded by $B^4$. Finite Hilbert-space sampling
first selects a bounded number of exact summands. Approximate
their $E$-inputs in the joined algebra. Preliminary radial
projection to the disk of radius $B^2$ does not increase the
error; its positive polynomial approximation on the bounded
range of the supplied expression gives bounded algebra inputs.
Product telescoping chooses input tolerances before their
complexities are known. The single omitted dual $b$ already
has joined complexity one.

Approximate the spectral step by a polynomial on the two separated
spectral intervals. Its constant term multiplies $E$, not the
ambient identity. An operator error $\nu$ supported on $P$ has
pointwise kernel at most $B^2\nu$. Sampling the finite kernel
products in polynomial powers therefore supplies the slice
certificates for $E_+$, and subtraction supplies those for $E_-$.
The gap lower bound makes all tolerance and polynomial bounds
uniform. Repeat for at most $R-1$ splits. Select exact tests and
gaps first; pass any later requested error backwards through this
already fixed finite tree. This gives the asserted quantifiers.
\end{proof}

\subsection{Initial projections fixed at all accuracies}
Lemma~\ref{frame-as:lem:local-cutoff} supplies a single local threshold
with every required approximation profile. Lemma~\ref{frame-as:lem:range}
then gives every vector in the global range an exact full dual.

\begin{lemma}[Fixed local cutoff]\label{frame-as:lem:local-cutoff}
Let $A$ act on $H$-cosets by positive local kernels with trace
and diagonal at most one, and fix $M\ge2$. Suppose every local
slice $A_h$, $h\in H$, is in an algebra of uniformly bounded
complexity closed under translations and finite products.
There is one $\tau\in[M^{-1},2M^{-1}]$ such that
$P=1_{[\tau,1]}(A)$ has local kernel bounded by $M$, and each
$P_h$ has algebra approximations in $L^2(G)$ at all positive
accuracies with bounds depending only on $M$ and the error.
\end{lemma}
\begin{proof}
Average over cosets the counting measure on local eigenvalues
$\lambda\ge(2M)^{-1}$, obtaining a measure $\nu$ of mass at
most $2M$. The integral of $|\lambda-t|^{-1/2}$ over an
interval of length $M^{-1}$ is at most $2\sqrt{2/M}$.
Hence some fixed $\tau\in[M^{-1},2M^{-1}]$ satisfies
\[
 \int|\lambda-\tau|^{-1/2}\,d\nu(\lambda)\le8M^{3/2},
 \qquad
 \nu\{|\lambda-\tau|\le r\}\le8M^{3/2}\sqrt r.
\]
For $0<r<(2M)^{-1}$ choose the spectral ramp $F$ from zero
at $\tau-r$ to one at $\tau+r$. The absolute spectral error
$|P-F(A)|$ is bounded by the band projection $E_r$. Its local
diagonal is at most $2M$, and its mean diagonal is at most
$8M^{3/2}\sqrt r$. Spectral Cauchy--Schwarz gives, for every
$h\in H$ separately,
\[
 \E_x|(P-F(A))(x,x+h)|^2
 \le2M\E_xE_r(x,x)\le16M^{5/2}\sqrt r.
\]
Approximate the continuous function $F(t)/t$ on $[0,1]$ by
a polynomial $p$ to error $\theta$, extending it by zero
at zero. Since $A(x,x)\le1$, the local kernel of
$F(A)-Ap(A)$ is pointwise bounded by $\theta$.
Choose $r,\theta$ from the target error. Degree and coefficient
bounds are uniform over $\tau$ in the given interval.
Slices of powers of $A$ are local averages of products of
translated $A$-slices. Finite sampling and polynomial expansion
give the required algebra approximation. Finally $P\le MA$
gives $P(x,x)\le M$, and positivity bounds its entire kernel.
\end{proof}

\begin{lemma}[Exact certificate without subgroup-index loss]
\label{frame-as:lem:range}
Suppose a positive local covariance $A^{(1)}$ on $H_1$-cosets
has diagonal at most one and maps each one-bounded $z$ to a
full multilinear $\HH$-dual. Put
$P_1=1_{[\tau,1]}(A^{(1)})$, with $\tau\ge M^{-1}$.
Let $P$ be global, $\operatorname{ran}P\subseteq
\operatorname{ran}P_1$, and $P(x,x)\le B^2$.
Every unit $u\in\operatorname{ran}P$ is exactly
$M^{3/2}B$ times a full dual with one-bounded inputs.
Consequently $\norm u_{\HH}\ge(M^{3/2}B)^{-1}$.
\end{lemma}
\begin{proof}
Use the local spectral inverse $Z=(A^{(1)})^{-1}P_1$.
In local orthonormal eigenvectors,
\[
 \E_{y\in x+H_1}|Z(x,y)|^2
 =\sum_{\lambda\ge\tau}\lambda^{-2}|\phi_\lambda(x)|^2
 \le\tau^{-3}A^{(1)}(x,x)\le M^3.
\]
Thus $\norm Z_{\infty\to\infty}\le M^{3/2}$ cosetwise.
Since $|u|\le B$, $z=Zu$ has supremum at most $M^{3/2}B$
and $A^{(1)}z=u$. Normalize its input at the distinguished
cube vertex. Directional Gowers--Cauchy--Schwarz gives
$1=|\ip uu|\le M^{3/2}B\norm u_{\HH}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{frame-as:thm:scalar}]
Set $\eta=\varepsilon^{2^k}$, $M=8k/\eta$, $\beta=M^k$,
and $\eta_0=\eta^2/(4\beta)$. For $g=\D_{\HH}f$, the
punctured-cube covariance on $H_i$-cosets satisfies
\[
 g=A^{(i)}f,\qquad (A^{(i)})_h=\D_{\LL_i}(\Delta_hf),
 \qquad A^{(i)}(x,x)\le1,\quad\operatorname{tr}A^{(i)}\le1.
\]
Indeed average rank-one kernels of the punctured $\LL_i$-cube
functions. More generally $A^{(i)}z$ is a full multilinear dual
with $z$ at the sole $i$-direction vertex.

Fix all local projections by Lemma~\ref{frame-as:lem:local-cutoff},
with $\tau_i\in[M^{-1},2M^{-1}]$, and put $T=P_1\cdots P_k$.
Their local kernels $B_i$ are bounded by $M$. Moreover
$\norm{g-P_ig}_2\le\tau_i\le\eta/(4k)$, so
$\operatorname{Re}\ip f{Tg}\ge3\eta/4$.
The global kernel is
\[
 T(x,x+t)=\E_{\substack{h_i\in H_i\\\sum_i h_i=t}}
 \prod_{i=1}^k
 B_i\left(x+\sum_{j<i}h_j,x+\sum_{j\le i}h_j\right).
\]
The addition map has equal-sized fibres. Jensen's inequality
and integration of the local projection kernels backwards give
$(TT^*)(x,x)\le M^k$. Thus $A=\beta^{-1}TT^*$ is positive,
has diagonal and trace at most one, and
\[
 \ip f{Af}=\beta^{-1}\norm{T^*f}_2^2
 \ge\beta^{-1}|\ip f{Tg}|^2\ge\eta_0.
\]
Sampling the displayed conditional products, and then the
kernel products for $TT^*$, supplies joined-algebra profiles
for every global displacement slice of this fixed $A$.

At most $4/\eta_0$ eigenvalues exceed $\eta_0/4$.
Choose the midpoint of a largest empty spectral interval in
$[\eta_0/4,\eta_0/2]$, and let $P$ be its upper projection.
Its gap is bounded below solely in terms of $\eta_0$, and
\[
 \rank P\le R:=\lceil4/\eta_0\rceil,
 \quad P(x,x)\le4/\eta_0=:B^2,
 \quad\ip f{Pf}\ge\eta_0/2.
\]
Zero-constant polynomial spectral calculus and kernel sampling
give this fixed $P$ all its joined slice profiles. Since
$\operatorname{ran}P\subseteq\operatorname{ran}A
\subseteq\operatorname{ran}P_1$, Lemma~\ref{frame-as:lem:range}
applies with $\mu=(M^{3/2}B)^{-1}$.
Lemma~\ref{frame-as:lem:tree} supplies an orthonormal rank-one basis
$u_j$ with the same type of profiles. Choose a leaf with
$|\ip f{u_j}|\ge\sqrt{\eta_0/(2R)}$ and set $w=u_j/B$.
Then
\[
 |\ip fw|\ge\frac{\eta_0}{2\sqrt{2R}}=:c,
 \qquad C_w=M^{3/2}.
\]
The derivatives of $w$ are $B^{-2}$ times its leaf's slices.
The exact certificate follows from Lemma~\ref{frame-as:lem:range}
after dividing by $B$. All selections preceded all accuracies.
\end{proof}

\subsection{Products of full directional duals}
\begin{lemma}\label{frame-as:lem:dual-product}
If $F$ is a finite product of full multilinear $\HH$-duals
with one-bounded inputs, then for every $v:G\to\C$,
\[
 |\ip vF|\le\norm v_{\HH}.
\]
Consequently a linear combination of such products with coefficient
mass at most $L_0$ has pairing at most $L_0\norm v_{\HH}$.
The empty product is permitted.
\end{lemma}
\begin{proof}
Expand each dual using its own increment tuple
$(h_1^{(r)},\ldots,h_k^{(r)})$. On the resulting product
probability space let the $i$th action, for $t\in H_i$, send
$x$ to $x+t$ and every $h_i^{(r)}$ to $h_i^{(r)}-t$.
These actions commute and preserve the probability measure.
A corner factor indexed by $\omega\ne0$ is invariant under
this action whenever $\omega_i=1$. Assign that factor to the
first such $i$. The expanded pairing is therefore the average
of $\overline v(x)$ times $k$ one-bounded factors, the $i$th
invariant under the $i$th action. Apply the invariant-factor
Cauchy--Schwarz argument successively in these $k$ actions.
The remaining cube average is exactly $\norm v_{\HH}^{2^k}$,
since the action on $v$ is translation of $x$ by $H_i$.
Taking $2^k$th roots proves the claim. With every invariant
factor equal to one it also proves the empty-product case.
\end{proof}

\subsection{A fixed phase from translated frames}\label{frame-as:sec:fixed-phase}
The following form of the greedy-frame argument in \cite{unitary} applies to the scalar vector just constructed. Its point is that two endpoints of an increment may use different frames. Their cross-Gram matrix still consists entirely of translated kernel slices.

In the lemma an approximation algebra on $R\times H$ is specified by finite-complexity classes with uniform finite closure under sums, products, conjugation and translations in the $H$ variable. A bounded family has a profile if at every $L^2$ accuracy it has bounded-complexity approximants uniformly over the family. We require bounded continuous calculus for profiled inputs, with bounds depending only on the input bounds, profiles, number of inputs, and modulus of continuity. Lemma~\ref{frame-as:lem:calculus} supplies these properties for the joined algebra above.

\begin{lemma}[Regular threshold]\label{frame-as:lem:threshold}
For a real function $D$ on a finite probability space and an interval $I$ of length $l$, one can choose $t\in I$ such that $\Prob(|D-t|\le b)\le4\sqrt{b/l}$ for every $b>0$. In particular a bounded profiled $D$ has a profiled cutoff $1_{D>t}$, for this one choice of $t$ at all accuracies.
\end{lemma}
\begin{proof}
The mean over $t\in I$ of $|z-t|^{-1/2}$ is at most $4/\sqrt l$ for each $z$. Integrate over $D$, choose one $t$, and apply Markov's inequality. Continuous ramps across a window of width $b$ give the cutoff assertion.
\end{proof}

\begin{lemma}[Unitary completion by translated frames]\label{frame-as:lem:polar}
Let $H$ be finite abelian, let $R$ be a finite probability space, and let $V(r,z)$ be an $m$-by-$s$ matrix with operator norm at most $M$. Suppose the entries of $V(T_hV)^*$ have a common approximation profile for $h\in H$. Suppose on an active set $Y\subset R$ that $\E_z V(r,z)^*V(r,z)\succeq\sigma I_s$, and that $1_Y$ has a profile. The latter condition may be omitted if $V=0$ on the inactive fibres. Then there is a single $U:R\times H\to U(s)$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item All $U(T_hU)^*$ and all $1_Y(T_hV)U^*$ have a common entrywise profile.
\item On $Y$, each entry of $U$ is, to any $L^2$ accuracy, a bounded sum of entries of translates of $V$ multiplied by uniformly bounded, profiled coefficients. Here and below bounds may depend on $s,m,M,\sigma$ and the input profiles.
\item If $m=s$, one may give the polar factor of the unshifted $V$ priority on $Y\cap\{\det(VV^*)>t\}$, for a regular threshold $t$ in any prescribed compact interval of positive length in $(0,\infty)$. Constant signs may be chosen independently on all subsequent branches and on the inactive fibres; the same bounds hold, also depending on that interval.
\end{enumerate}
\end{lemma}
\begin{proof}
At $(r,z)$ form a square frame $D$ by choosing $s$ independent shifts $a_j\in H$ and taking an independently uniform row of each $V(r,z+a_j)$. Expanding both determinants by permutations gives
\[
 \E_{a,\,\mathrm{rows}}|\det D|^2=s!\det\big(m^{-1}\E_z V^*V\big)\ge s!(\sigma/m)^s=:b
\]
on each active fibre. Since $|\det D|^2\le M^{2s}$, the chance of exceeding $b/2$ is at least $b/(2M^{2s})=:p_0$. On the remaining active points choose a frame attaining at least this coverage by averaging; use a regular threshold in $[b/4,b/2]$ for its squared determinant. Iterate, after the optional priority frame. The first successful frame partitions the active points, and after $n$ greedy choices the uncovered mass is at most $(1-p_0)^n$. Each fixed finite branch mask has a common profile by Lemma~\ref{frame-as:lem:threshold}: all Gram entries are translated kernel entries. If $V=0$ off $Y$ the thresholds automatically exclude inactive points, and the constant complement of a finite prefix approximates $1_{Y^c}$ with the same tail bound.

On a selected branch $j$ set $U=\epsilon_j (D_jD_j^*)^{-1/2}D_j$, and on inactive fibres set $U=\epsilon_0 I_s$. Each sign has modulus one. The smallest eigenvalue of a selected Gram matrix is bounded below, since the determinant has a positive lower bound and the operator norm is at most $sM^2$. Extend inverse square root continuously below that bound. Its matrix entries have profiles by polynomial approximation on the spectral interval. This gives (ii) on each prefix. For an increment with endpoints on branches $i,j$, the central factor between the two inverse square roots is
\[
                   D_i(r,z)D_j(r,z+h)^* .
\]
Its entries are entries of $V(T_{h+a_{j,v}-a_{i,u}}V)^*$ evaluated at $(r,z+a_{i,u})$. The analogous middle factor in $(T_hV)U^*$ is $(T_hV)D_i^*$. Thus, on finite prefixes both expressions have uniform profiles. The omitted active mass at the two endpoints is at most $2(1-p_0)^n$, independently of $h$. Inactive fibres contribute the identity to the first expression and zero to the second. All selections were made before any accuracy was specified.
\end{proof}

\begin{proposition}[Fixed scalar amplitude removal]\label{frame-as:prop:fixed-amplitude}
Let $f,w:G\to\C$ be one-bounded with $|\ip fw|\ge c$, and suppose that $w\overline{T_hw}$ has a joined-algebra profile uniformly in $h\in G$. There is a fixed phase $q$ with $|\ip fq|\ge7c/8$ such that both $\Delta_h q$ and $(T_hw)\overline q$ have joined-algebra profiles uniformly in $h$. If $w$ is $C_w$ times a full multilinear dual, then $q$ has $L^2$ approximations at every accuracy by sums of products of full multilinear duals with bounded coefficient mass. In particular, for all $v$,
\begin{equation}\label{frame-as:eq:full-antiuniformity}
 |\ip vq|\le e\norm v_2+L_{\rm full}(e)\norm v_{\HH},\qquad
 \norm q_{\HH}^{2^k}\ge (2L_{\rm full}(1/4))^{-2^k}.
\end{equation}
The profiles depend only on $k,c$, the input profile, and, in the last assertion, $C_w$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{frame-as:lem:polar} with one base point, $H=G$, $V=w$, and $m=s=1$. The covariance is $\E|w|^2\ge c^2$. Write $a=|w|$ and give the unshifted polar factor priority at a regular threshold of $a^2$ between $c^2/256$ and $c^2/64$. On this branch $aU=w$; the contribution of its complement to $\ip fw$ has modulus at most $c/8$. Give the other branches independent random signs. The expected squared modulus of $\langle f,aU\rangle$ dominates the squared modulus of the priority-branch contribution, so fix signs giving at least $7c/8$ in modulus. The two profiled phases $a\pm i\sqrt{1-a^2}$ average to $a$, since $a^2=w\bar w$ has a profile. Multiplying $U$ by one of them gives the asserted correlation, and (i) gives both derivative profiles.

For the final assertion use (ii). Approximate each profiled coefficient by a joined-algebra expression, using one-boundedness of $w$ to control the resulting error. Each omitted dual is a full multilinear dual by filling the extra face with ones. Each translate of $w$ is $C_w$ times a full dual. Expansion gives the asserted coefficient mass. Lemma~\ref{frame-as:lem:dual-product} now gives the first inequality in \eqref{frame-as:eq:full-antiuniformity}; take $v=q$ and $e=1/4$ for the second.
\end{proof}

\begin{corollary}[A fixed scalar phase]\label{frame-as:cor:fixed-phase}
Under Theorem~\ref{frame-as:thm:scalar}, there is one fixed
$q:G\to S^1$ such that
\[
 |\ip fq|\ge7c/8,\qquad
 \norm q_{\HH}^{2^k}\ge\beta_0(k,\varepsilon)>0.
\]
For every $\delta>0$, all derivatives $\Delta_hq$ have joined
algebra approximants at error $\delta$, of complexity bounded
only in $k,\varepsilon,\delta$, uniformly in $h\in G$.
The same holds for $w(x+h)\overline{q(x)}$.
The phase $q$ and $\beta_0$ are fixed before every accuracy.
Moreover $q$ has full current-order dual-product approximations
at every accuracy and obeys \eqref{frame-as:eq:full-antiuniformity},
with a profile depending only on $k,\varepsilon$.
Its positive norm bound uses only the fixed coarse error $1/4$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{frame-as:prop:fixed-amplitude} to the fixed
$w$ of Theorem~\ref{frame-as:thm:scalar}, including its exact
full-dual certificate. Set $\beta_0=(2L_0)^{-2^k}$.
\end{proof}

\section{Small scalar cocycles with a prescribed approximation profile}\label{ch:repair}
We use normalized angular $L^2$ distance on circle cochains; it is equivalent to chordal distance with absolute constants. Fix a nilsequence degree $D$. A profile means approximation at every fixed accuracy in normalized $L^2$ by periodic observations of degree $D$ and uniformly bounded complexity. Such profiles are closed under bounded continuous operations and surjective affine substitutions. They are also closed under averages in auxiliary variables for bounded observations: choose a joint approximation first, then sample finitely many independent auxiliary variables by the $L^2$ variance bound. Every frozen approximant is a polynomial orbit of the same degree. Scalar circle profiles admit globally unit approximants by smoothing a regular branch of their argument. In the proof below disk projection in a finite approximation can be replaced by smoothing a regular angular cut and exponentiating, at an arbitrarily small extra cost.
For a finite group $V$ let $A_0=\T$. Recursively use
$F_j=\Map(V,A_j)$ and $A_{j+1}=F_j/A_j$, where $A_j$ embeds as
the constant functions. Define an injective encoding $D_j$ of
$A_j$ by scalar functions on $V^{2j}$ through
\[
 D_0u=u,\qquad
 D_{j+1}[f](x,y,\mathbf s)=D_j(f(x)-f(y))(\mathbf s).
\]
Give $A_j$ the norm $\norm{D_ju}_2$ and $F_j$ its averaged
$A_j$-metric. These are invariant metrics, the constant embedding
is isometric, and the quotient projection has norm at most two.
The action of $V$ at level $F_j$ is $(T_sf)(x)=T_s f(x-s)$,
starting from the trivial action on $\T$. In the encoding of
$A_j$ the action translates all $2j$ auxiliary coordinates by $-s$.
A cochain with values in one of these groups has a profile if its
scalar encoding in all the variables has a profile.

\paragraph{The first dimension shift.}
Already $A_1=\Map(V,\T)/\T$ illustrates the quotient metric. If
$g=[a]$, its encoding is $a(x)-a(y)$. Choosing $z$ gives the lift
$x\mapsto a(x)-a(z)$. Thus
\[
    \E_z\,\E_x\|a(x)-a(z)\|_{\T}^{2}
       = \E_{x,y}\|a(x)-a(y)\|_{\T}^{2}.
\]
For one $g$ we could choose one good $z$ by averaging. For a family
$g(\mathbf t)$ the best $z$ depends on $\mathbf t$; an arbitrary
pointwise choice could destroy nilsequence approximability. The
next lemma selects from a common sequence of anchors, with an
exponentially small tail for the index of the first successful one.
This is the reason for introducing the redundant variables $(x,y)$
in the encoding.

\begin{lemma}[A small lift preserving the profile]\label{repair-fixed-characteristic-quadratic-primitives:lem:lift}
An $A_{j+1}$-valued cochain $g(\mathbf t)$ with a profile has an
$F_j$-valued lift $f(\mathbf t)$ with a profile such that
\[
   \abs{f(\mathbf t)}_{F_j}\le 2\abs{g(\mathbf t)}_{A_{j+1}}
   \qquad\text{for every }\mathbf t.
\]
The lift is chosen once and has approximations at all accuracies.
\end{lemma}
\begin{proof}
Put $G=D_{j+1}g$ and
$r(\mathbf t)^2=\E_{x,y,\mathbf s}\abs{G(\mathbf t,x,y,\mathbf s)}^2$.
For each candidate anchor $z$ define
\[
 N_z(\mathbf t)=\E_{x,\mathbf s}\abs{G(\mathbf t,x,z,\mathbf s)}^2.
\]
For uniform $z$, $\E_zN_z=r^2$ pointwise. We construct anchors
$z_l$ and thresholds $a_l\in[2,4]$, using the least $l$ for which
$N_{z_l}\le a_l r^2$. At least half the possible anchors qualify
at any $\mathbf t$. The anchors can be required to preserve
the profile of the slice $G(\mathbf t,x,z_l,\mathbf s)$.
To see this, take approximants to $G$ with squared errors at
most $2^{-6k-12}$ for $k\ge1$. Markov's inequality and a union
bound show that, for a set of anchors of measure at least $0.99$,
all sliced errors are at most $2^{-k}$ in $L^2$.
Choose one such anchor covering at least $0.48$ of the still
uncovered parameter measure with the criterion $N_z\le2r^2$.
Thus the first-hit index has a uniform geometric tail, and the
finite space is eventually covered.

For each chosen anchor give $Z=N_z/(r^2+N_z)$ the value zero
when its denominator vanishes. Choose the threshold
$a_l/(1+a_l)\in[2/3,4/5]$ to satisfy
$\Pr(\abs{Z-a_l/(1+a_l)}\le u)\le C_0\sqrt u$ for $0<u\le1$.
Such a threshold exists by integrating the sum of
$2^{b/2}\Pr(\abs{Z-v}\le2^{-b})$ over the displayed interval.
On $r\ge d>0$ the ratio can be computed by continuous bounded
operations, replacing its denominator by its maximum with $d^2$.
Consequently the first-hit masks, away from $r<d$, have arbitrarily
accurate profile approximations after the first-hit tail is truncated.
One may multiply by a continuous cutoff in $r$ which is zero on
$r\le d$ and one on $r\ge2d$.

For any representative $g=[u]$ take
$f(\mathbf t)(x)=u(\mathbf t)(x)-u(\mathbf t)(z_l)$ on the
selected branch. This is independent of the representative and its
encoding is the corresponding slice of $G$. Its squared $F_j$-norm
is $N_{z_l}\le4r^2$. Removing the range $r\le2d$ therefore
costs at most $4d$ in the encoded $L^2$ metric. Truncation,
continuous cutoffs and the preceding slice approximations prove
the asserted profile. In implementing a real cutoff on a circle
observation one can use its exponential in the unit disk, then
project an approximant pointwise to its nearest circle point. Chordal
and angular metrics are equivalent with absolute constants.
\end{proof}

\begin{lemma}[Small scalar repair]\label{repair-fixed-characteristic-quadratic-primitives:lem:repair}
For each $d\ge1$ there are absolute constants $c_d,C_d>0$ such
that a closed $\T$-valued $d$-cochain $u$ with
$\norm{u}_2<c_d$ admits a primitive $v$ with
$\norm v_2\le C_d\norm u_2$. If a family of the $u$ has a degree-$D$ approximation profile, the primitives can be chosen with the same degree bound.
\end{lemma}
\begin{proof}
We give the dimension-shifting argument to record the operations
on the profile. For an $A_j$-valued $d$-cocycle $u$ of size $\eta$,
we first find $u=w+\dif b$ with
$\norm w_\infty\le U_d\eta$ and $\norm b_2\le L_d\eta$.
In degree one the cocycle identity and averaging give
$\abs{u(s)}\le2\eta$ for every $s$. For $d\ge2$ put
\[
 (Qu)(t_1,\ldots,t_{d-1})(x)
 =(-1)^d u(t_1,\ldots,t_{d-1},x-t_1-\cdots-t_{d-1}).
\]
The last face of the cocycle identity gives $\dif Qu=\iota u$,
where $\iota$ denotes the constant inclusion. Also
$\norm{Qu}_2=\eta$. Its quotient image in $A_{j+1}$ is closed,
of size at most $2\eta$. Apply the induction there, and lift its
uniformly small part and its primitive by Lemma~\ref{repair-fixed-characteristic-quadratic-primitives:lem:lift}.
Write the resulting lifts as $w'$ and $b'$. Then
\[
 Qu-w'-\dif b'=\iota b,\qquad
 \dif w'=\iota(u-\dif b).
\]
We may take $U_1=2,L_1=0$ and
$U_d=4(d+1)U_{d-1}$, $L_d=1+4U_{d-1}+4dL_{d-1}$.
The encodings of all differential terms are pulled back by
surjective linear maps in the parameters and auxiliary variables.
Inverting $\iota$ simply removes a variable in which the encoded
function is constant, which also follows by averaging its exponential.
This proves the profile assertion throughout the induction.
For the scalar group choose $(d+2)U_d\eta<1$ and
$U_d\eta<1/4$. The principal real lift of $w$ has integer
differential of absolute value strictly below one, hence zero.
Its real primitive is the signed average over the final cochain
variable. The real lift on this arc is continuous and can be extended
as a continuous real function on the circle. Adding $b$ gives the
claim. Without a profile the same construction just omits the
slice-approximation requirements.
\end{proof}

\section{An averaged chain map for a stabilizer}\label{ch:shapiro}
Let a finite vector space $N=H\oplus R$ act on $N/H=R$. Bar cochains with coefficients in the circle functions on $R$ identify with the $H$-invariant homogeneous cochains on tuples of full $N$ vertices, with independent uniform vertices. Translate by the orbit coordinate and use its linear section to verify this identification and the equality of normalized measures. Write $\pi_H:N\to H$ for the projection. Ordinary restriction to $H$ can concentrate an approximation error onto a set of small relative measure. The following chain maps give sampleable representatives of that restriction.
    
Fix the cochain degrees needed and choose one offset $o_b\in N$ for every face dimension $b$, independently and uniformly. On an ordered $H$-simplex $(h_0,\ldots,h_m)$ assign the full vertex $h_{\max D}+o_{\dim D}$ to each nonempty face $D$. Take the signed sum of simplices given by maximal flags to define $P$. It commutes with the chain boundary by barycentric subdivision and is equivariant for common translation by $H$. In full $N$-vertices the composed subdivision $P\pi_H$ is chain-homotopic to the identity. Here are explicit formulas. For a full simplex $D$ let $C_D$ cone a chain to the vertex assigned to its projected whole face; choose the orientation with $\partial C_D+C_D\partial=1$ on augmented chains. Inductively define $K(D)=C_D(D-K\partial D)$. The projected subdivision satisfies $P\pi_H D=C_D(P\pi_H\partial D)$ with the same orientation. The cone identity and the inductive formula on the boundary give
\[
               \partial K+K\partial=1-P\pi_H .
\]
For a vertex the formula uses the augmented empty face, so this also checks the initial case.

Each term of $P$ or $K$ contains old vertices at distinct indices together with new vertices carrying offsets in distinct dimensions. Conditional on the old vertices, the latter are independent and uniform when the offsets are sampled, regardless of the repeated projected indices. Thus all tuples used for the input cochain have their original product measure in expectation. There are boundedly many terms in each degree. For a closed cochain $c$ and its observation approximant choose common offsets after summing the squared errors for the restriction and the homotopy. Affine pullback keeps the nilsequence degree, and the normalized errors grow by a constant depending only on arity. For the restriction to $H$ use an independently translated first homogeneous vertex in converting to inhomogeneous coordinates, then fix it after averaging. The target is invariant under this translation. The analogous conversion back to the module uses the affine section of $N/H$ and another independent $H$-translation if needed. A primitive $b$ with $\delta b=P^*c$ now yields the exact full primitive $\pi_H^*b+K^*c$. Indeed $\delta K^*c=c-\pi_H^* P^*c$. Ordinary Shapiro cohomology classes are identified by these maps: changing the offsets changes the subdivision by an equivariant simplex cone homotopy, and zero offsets give ordinary restriction on normalized cochains. When the action is free this reduces to insertion of one independent uniform orbit vertex.

\section{Exact directional phases}\label{ch:endpoint}
\begin{proposition}[Exact phases on a set of positive density]\label{endpoint:factor}
Fix a lattice list $L$ of length $k$ and reduce it modulo $p$. There
exist $c_L>0$ and, for each $p$, a function $\psi_p:X\to[0,1]$ with
$\E\psi_p\ge c_L$ such that the following holds. If $P:X\to\T$
has zero alternating sum on every $L$-cube, then $\psi_p e(P)$ is
a product of admissible factors of complexity bounded in terms of $L$.
The same assertion holds with $\psi_p(\,\cdot-a)$ for each $a\in X$.
\end{proposition}
For the translated assertion apply the construction to $P(\,\cdot+a)$
and translate the factors back. If $v$ is any test, averaging
$\langle v,\psi_p(\,\cdot-a)e(P)\rangle$ over $a$ gives
$(\E\psi_p)\langle v,e(P)\rangle$. This is why a single cutoff
depending only on the arrangement suffices in Section~\ref{ch:cover}.

Suppose an exact circle phase on the finite group has all its directional mixed differences zero. We show that, on a translate of a fixed positive-density box after an invertible dilation, it equals a product of admissible factors. A smooth cutoff has positive mean bounded below in terms of the rational list and is supported on this box. This localized statement permits an arbitrary incoming correlation, since the construction applies to every translate.
\subsection{Ideals of subgroup differences}
Use the integral Laurent ring \(R=\Z[X_1^{\pm1},\ldots,X_d^{\pm1}]\).
For \(H\le\Z^d\), let \(I(H)\) be the ideal generated by
\(X^v-1\), \(v\in H\); any fixed lattice basis of \(H\) suffices.
Write
\[
      I=\prod_i I(E_i),\qquad
      J=\bigcap_K I(K)^{m(K)} .
\]
\begin{lemma}\label{endpoint-lem:ideal}
There is an integer \(D\ge1\) depending only on the list such that
\(DJ\subseteq I\subseteq J\).
\end{lemma}
\begin{proof}
For the second containment, use the \(m(K)\) factors with
\(E_i\subseteq K\). To prove equality over \(\Q\), extend scalars
to \(\C\) and complete locally at each point
\(a\in(\C^\times)^d\). In the formal coordinates
\(X_j=a_j\exp(t_j)\), the ideal \(I(H)\) is the unit ideal
unless \(a^v=1\) for all \(v\in H\). Otherwise it is generated
by the linear forms \(v\cdot t\), because
\(\exp(v\cdot t)-1\) is such a form times a formal unit.
Over a polynomial ring the product of ideals generated by linear
forms equals the intersection, over nonempty subsets \(A\), of
the \(|A|\)-th powers of their sums \cite[Lemma 3.2]{CH}.
This identity persists after flat completion. Omit the unit
ideals in the local product; each subset containing one of them
also contributes a unit ideal to the intersection. For every
subset the sum of the original ideals is the ideal of the
corresponding subgroup sum. Repetitions of a sum \(K\) combine
at the largest exponent, namely \(m(K)\). This proves local
equality for all \(a\). Faithfully flat local completion and
field extension give equality over \(\Q\). Since \(J\) is a
finitely generated ideal, denominators can be cleared using one
integer \(D\). Zero subgroups give a zero factor and a zero
intersection, for which the identity also holds.
\end{proof}

A function \(P:\Z^d\to\T\) defines an additive functional on
\(R\) by \(\sum a_v X^v\mapsto\sum a_vP(v)\). If it annihilates
\(J\), it is a sum of phases \(P_K\) annihilating the respective
\(I(K)^{m(K)}\). Indeed the diagonal embedding
\(R/J\hookrightarrow\bigoplus_K R/I(K)^{m(K)}\) is injective,
and a homomorphism to the divisible group \(\T\) extends from
any subgroup. On each \(K\)-coset, \(P_K\) is a circle polynomial
of total degree at most \(m(K)-1\): all \(m(K)\)-fold differences
along a basis vanish, including mixed ones. In lattice coordinates
its multivariate Newton expansion has only terms of total degree
at most \(m(K)-1\). Each coefficient can be lifted to \(\mathbb R\).

\subsection{Periodic phases}
Write \(H_i=E_i\bmod p\), and suppose first that \(P\) is the
lift to \(\Z^d\) of an exact circle phase for this periodic
list. Then \(P\) annihilates \(I\), so \(DP\) is a sum of
the lattice polynomials \(P_K\). On the finite group define
\(S_i=\sum_{h\in H_i}T_h\) and \(n_i=|H_i|\). The operator
\(n_i-S_i\) is a sum of differences in direction \(H_i\).
Thus \(\prod_i(n_i-S_i)P=0\). Expanding gives
\((\prod_i n_i)P\) as a sum of \(H_i\)-invariant functions:
every other term contains some \(S_i\). For \(p\nmid D\), the
integer \(\prod_i n_i\) is coprime to \(D\). B\'ezout therefore
writes \(P\), on the unwrapped lattice, as a sum of the same
types of \(K\)-coset polynomials and of periodic \(H_i\)-invariants.
The potentially large integer multiplying a polynomial only
changes its coefficients.

Take a fixed integer \(M\) with \(M\sat(K)\subseteq K\) for all
\(K\), where \(\sat(K)=(K\otimes\Q)\cap\Z^d\).
Outside finitely many primes, scalar multiplication by \(M\) is
invertible, reductions preserve all rational subspace inclusions,
and \(\sat(K)\) has the same reduction as \(K\).
Work with \(P(My)\) in a box \(|y_j|<\rho p\) of centred integer
representatives. Choose \(\rho>0\) sufficiently small in terms
of the list. For two points in this box whose difference reduces
into \(K\bmod p\), all fixed basis annihilators of \(K\) evaluate
to multiples of \(p\) of absolute value less than \(p\). Their
difference thus belongs to \(\sat(K)\). On the small box every
physical \(K\bmod p\)-coset is consequently carried by \(M\) into
one genuine integer \(K\)-coset. Along its points the factor is
a single real polynomial on that affine subspace, reduced modulo
one.

Here are details of its periodic realization. Choose a basis of
the direct summand \(\sat(K)\) completed to a basis of \(\Z^d\).
For each participating finite coset choose one base point \(y_0\)
in the box. Parallel difference coordinates of \(y-y_0\) in this
basis lie in \([-C\rho p,C\rho p]\); modulo \(p\) they extend
to linear coordinates on the full finite coset. A real polynomial
of total degree \(s\) in these coordinates is a sum of boundedly
many one-variable polynomials of degree at most \(s\) in fixed
integral linear forms. This follows degree by degree from the
polarization identity for real homogeneous polynomials.
Shrinking \(\rho\) once makes the range of each of these forms
have length less than \(p/8\). By translation place the interval
in a fixed interior subinterval of \((0,p/2)\). Manners'
periodization theorem with a fixed smooth cutoff equal to one
on that subinterval realizes each exponential there by a genuinely
\(p\)-periodic degree-\(s\) nilsequence \cite[Theorem 1.5]{M}.
Its complexity is uniform in the polynomial, its coefficients,
and \(p\). Degree zero requires only the original constant.
Take the product of these sequences on the coset.

Multiply the factors for subgroups with the same reduction.
Their degrees do not exceed the physical multiplicity minus one.
The previously extracted invariants are among the allowed factors.
Place a nonnegative smooth torus cutoff of \(y/p\), supported on
this box and equal to one on its central half, in the full-sum
factor. It has degree one, available when \(k\ge2\), and mean
bounded below independently of \(p\). The combined test equals
the given phase times this cutoff and therefore gives the claimed
correlation. Return from \(y\) to \(My\bmod p\) by an affine
pullback. For bounded exceptional primes use a one-point torus
cutoff at bounded complexity; for \(k=1\) the phase is constant
on each coset. A zero direction permits an arbitrary zero-space
factor. This proves the localized factorization used in Section~\ref{ch:cover}.

\section{Transfer to lattice boxes}\label{ch:boxes}
There are two arithmetic issues in passing from a prime torus to the
integers. A torus cube might wrap around the boundary of the box, and
reduction at a large prime forgets the index of a lattice in its
saturation. For example, the reductions of $2\Z$ and $\Z$ agree at
every odd prime. Extending a function to a torus of modulus $2P$ first
keeps track of parity. Restricting to a residue class modulo $2$ then
leaves a prime torus where the finite inverse assertion applies. For
a fixed list one integer $D$ performs the same task for all the
directions at once. For coordinate directions and whole-space
increments, Leng's proof of \cite[Proposition~4.1]{LengStructured}
also passes from the box to a prime torus by zero extension.

For a list \(E_1,\ldots,E_k\) of subgroups of \(\Z^d\), let
\(\mathcal K\) be the collection of the distinct subgroup sums over
nonempty sets of indices, and \(m(K)=\#\{i:E_i\subseteq K\}\).
An admissible factor on each \(K\)-coset is a one-bounded nilsequence
of degree at most \(m(K)-1\), with bounded complexity and unrestricted
polynomial-orbit coefficients. The factors on distinct cosets may
be chosen independently. Use the same conventions for subgroups of
finite vector spaces, requiring the orbits there to be periodic.

\begin{proposition}\label{boxes-prop:box}
Fix \(d,k\) and a finite collection of subgroup lists in \(\Z^d\).
If the assertion for their reductions in \(\F_P^d\) holds uniformly
in prime \(P\), then the assertion for the original lists holds on
\([N]^d\), uniformly in \(N\). The norm on the box is the alternating
cube average normalized by the number of contained directional cubes,
with the usual \(2^k\)-th root. In particular this applies to a height
bound that gives only finitely many lattice lists at fixed \(d,k\).
\end{proposition}
\begin{proof}
It suffices to treat one list. Write \(F_i=\sat(E_i)=
\operatorname{span}_{\mathbb Q}(E_i)\cap\Z^d\) and choose a positive
integer \(D\) such that \(DF_i\subset E_i\) for all \(i\).
Choose prime \(P\) between \(cN\) and \(2cN\), with \(c\) fixed
large enough for the list. We may assume \(N\) exceeds a fixed
cutoff, \(P\nmid D\), and reductions modulo \(P\) preserve all ranks
of sums and inclusions of rational spans in the list. The latter
requires avoiding only finitely many primes, as follows by taking
minors of integral bases.

Extend \(f\) by zero on \(T=(\Z/DP)^d\), and take directions
\(\overline E_i\) there. For a vector \(v\in[-N,N]^d\) with
\(v\bmod DP\in\overline E_i\), every fixed integral annihilator of
\(F_i\) has value \(0\bmod P\) on \(v\). Choose \(c\) larger than
the \(\ell^1\) norms of a spanning list of these annihilators.
Then \(v\in F_i\). Its membership in \(E_i\bmod D\) gives
\(v=e+Dz\) with \(e\in E_i\), \(z\in\Z^d\). Saturation gives
\(z\in F_i\), whence \(v\in E_i\). If every vertex of a torus
cube is in the box, its parallel edge displacements therefore lift
to members of \(E_i\). They agree as integers since \(DP>2N\).
This is a bijection between torus cubes supported in the box and
contained integral cubes. Their number is at least a fixed multiple
of \(N^{d+\sum_i\operatorname{rk}E_i}\): choose a base point in the
middle third of the box and bounded integer combinations of fixed
basis vectors in each \(E_i\) with all increments of sup norm
\(\le N/(4k)\). The denominator for the torus average is at most a
fixed multiple of this power, since
\(|\overline E_i|\le(DP)^{\operatorname{rk}E_i}\).
Thus a box norm at least \(\epsilon\) yields torus norm
\(\gg_{E_1,\ldots,E_k}\epsilon\).

Replacing one finite direction subgroup by a smaller one increases
the cube seminorm: after fixing the other displacements, the remaining
average is \(\|\E(g\mid T/H)\|_2^2\) for the product \(g\) over the
other directions. Hence one may shrink \(\overline E_i\) to the image
of \(DF_i\), which lies in \(DT\cong\F_P^d\). The norm power is now
the mean of the powers on the \(DT\)-cosets. Fix one with large norm,
represented by \(a\bmod D\), and use the postulated periodic
conclusion for \(y\mapsto f(a+Dy)\) on \(\F_P^d\) (using the zero
extension). Its directions are \(F_i\bmod P=E_i\bmod P\), where
the equality follows from \(P\nmid D\).

For a sum in the finite theorem take its rational span \(W\)
before reduction. Use the integer sum
\[
 K^+(W)=\sum_{i:\,E_i\subset W}E_i .
\]
It reduces to the given sum, and has the same multiplicity by the
preservation of inclusions. Distinct rational spans stay distinct
after reduction. Pull its periodic factor back to the integers by
\(x\mapsto D^{-1}(x-a)\bmod P\), taking the inverse in \(\F_P\).
The restriction on any \(K^+(W)\)-coset is an affine pullback of
one admitted orbit and keeps its degree and host complexity.
Take all other integer-sum factors to be one. The mask
\(1_{x=a\bmod D}\) can be included in the factor for the full sum
when \(k\ge2\): the \(d\) linear coordinates \(x_j/D\bmod1\)
and a fixed one-bounded Lipschitz torus function realize it exactly
on the integer points. The finite correlation multiplied by \(P^d/N^d\)
is precisely the correlation of this test on the box, since the
support of the slice inside \(T\) is the embedded box in that
residue class.

For \(k=1\), let \(n_C=|C\cap[N]^d|\), summing over \(E_1\)-cosets.
The hypothesis gives
\[
   \sum_C\Big|\sum_{x\in C\cap[N]^d}f(x)\Big|^2
        \ge\epsilon^2\sum_C n_C^2.
\]
Each coset meets the box in
\(O_E(N^{\operatorname{rk} E_1})\) points. The preceding contained
pair count yields \(\sum_C n_C^2\gg_E N^{d+\operatorname{rk} E_1}\).
Choosing one constant phase on each coset therefore gives correlation
\(\gg_E\epsilon^2\). Finally, bounded \(N\) presents no issue:
for \(k\ge2\) a maximizing point, of amplitude at least \(\epsilon\),
can be selected by a linear torus-grid mask of complexity depending
on the cutoff. This proves the proposition.
\end{proof}


\begin{thebibliography}{99}
\bibitem{AustinThesis} T. Austin, \emph{Multiple recurrence and the structure of probability-preserving systems}, Ph.D. thesis, University of California, Los Angeles, 2010. \href{https://arxiv.org/pdf/1006.0491v2\#page=74}{arXiv:1006.0491v2, Ch.~6}.
\bibitem{AustinI} T. Austin, \emph{Partial difference equations over compact Abelian groups, I: modules of solutions} (2013). \href{https://arxiv.org/abs/1305.7269}{arXiv:1305.7269}.
\bibitem{AustinII} T. Austin, \emph{Partial difference equations over compact Abelian groups, II: step-polynomial solutions} (2013). \href{https://arxiv.org/abs/1309.3577}{arXiv:1309.3577}.
\bibitem{AM} T. Austin and C. C. Moore, \emph{Continuity properties of measurable group cohomology}, Math. Ann. \textbf{356} (2013), 885--937. \href{https://arxiv.org/abs/1004.4937}{arXiv:1004.4937}.
\bibitem{Brown} K. S. Brown, \emph{Cohomology of Groups}, Graduate Texts in Mathematics 87, Springer, 1982. \href{https://doi.org/10.1007/978-1-4684-9327-6}{Publisher's edition}.
\bibitem{Candela} P. Candela, \emph{Notes on nilspaces: algebraic aspects}, Discrete Anal. (2017), Paper No.~15. \href{https://arxiv.org/abs/1601.03693}{arXiv:1601.03693}.
\bibitem{CGS} P. Candela, D. Gonz\'alez-S\'anchez and B. Szegedy, \emph{The Jamneshan--Tao conjecture for finite abelian groups of bounded rank} (2026). \href{https://arxiv.org/abs/2601.08810}{arXiv:2601.08810}.
\bibitem{CGSall} P. Candela, D. Gonz\'alez-S\'anchez and B. Szegedy, \emph{A proof of the Jamneshan--Tao conjecture by embedding nilspaces in nilmanifolds} (2026). \href{https://arxiv.org/abs/2611.17567}{arXiv:2611.17567}.
\bibitem{CSreg} P. Candela and B. Szegedy, \emph{Regularity and inverse theorems for uniformity norms on compact abelian groups and nilmanifolds}. \href{https://arxiv.org/abs/1902.01098}{arXiv:1902.01098}.
\bibitem{CH} A. Conca and J. Herzog, \emph{Castelnuovo--Mumford regularity of products of ideals}, Collect. Math. \textbf{54} (2003), 137--152. \href{https://arxiv.org/abs/math/0210065}{arXiv:math/0210065}.
\bibitem{Dupont} J. L. Dupont, \emph{Simplicial de Rham cohomology and characteristic classes of flat bundles}, Topology \textbf{15} (1976), 233--245. \href{https://doi.org/10.1016/0040-9383(76)90038-0}{Publisher's edition}.
\bibitem{FHT} Y. F\'elix, S. Halperin and J.-C. Thomas, \emph{Rational Homotopy Theory}, Graduate Texts in Mathematics 205, Springer, 2001. \href{https://doi.org/10.1007/978-1-4613-0105-9}{Publisher's edition}.
\bibitem{Gowers} W. T. Gowers, \emph{A new proof of Szemer\'edi's theorem}, Geom. Funct. Anal. \textbf{11} (2001), 465--588. \href{https://doi.org/10.1007/s00039-001-0332-9}{Publisher's edition}.
\bibitem{GreenProblems} B. Green, \emph{100 open problems}, Problem~55, version of January 2026. \href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{Author's manuscript}.
\bibitem{GLP} B. Green, J. Leng and S. Peluse, \emph{Higher-order Gowers norms and squares in $\F_p^n\times\F_p^n$}, unpublished manuscript.
\bibitem{GTdist} B. Green and T. Tao, \emph{The quantitative behaviour of polynomial orbits on nilmanifolds}, Ann. of Math. (2) \textbf{175} (2012), 465--540. \href{https://arxiv.org/abs/0709.3562}{arXiv:0709.3562}.
\bibitem{GTerr} B. Green and T. Tao, \emph{On the quantitative distribution of polynomial nilsequences---erratum}, Ann. of Math. (2) \textbf{179} (2014), 1175--1183. \href{https://annals.math.princeton.edu/2014/179-3/p08}{Publisher's edition}.
\bibitem{GTZ} B. Green, T. Tao and T. Ziegler, \emph{An inverse theorem for the Gowers $U^{s+1}[N]$-norm}, Ann. of Math. (2) \textbf{176} (2012), 1231--1372. \href{https://arxiv.org/abs/1009.3998}{Author's version and erratum}.
\bibitem{Host} B. Host, \emph{Ergodic seminorms for commuting transformations and applications}, Studia Math. \textbf{195} (2009), 31--49. \href{https://arxiv.org/abs/0811.3703}{arXiv:0811.3703}.
\bibitem{JT} A. Jamneshan and T. Tao, \emph{The inverse theorem for the $U^3$ Gowers uniformity norm on arbitrary finite abelian groups: Fourier-analytic and ergodic approaches}, Discrete Anal. (2023), Paper No.~11. \href{https://arxiv.org/abs/2112.13759}{arXiv:2112.13759}.
\bibitem{KKL} N. Kravitz, B. Kuca and J. Leng, \emph{Quantitative concatenation for polynomial box norms}, Adv. Math. \textbf{489} (2026), article 110820. \href{https://doi.org/10.1016/j.aim.2026.110820}{Publisher's edition}.
\bibitem{Kuca} B. Kuca, \emph{True complexity of polynomial progressions in finite fields}, Proc. Edinb. Math. Soc. (2) \textbf{64} (2021), 448--500. \href{https://arxiv.org/abs/2001.05220}{arXiv:2001.05220}.
\bibitem{LengPeriodic} J. Leng, \emph{Efficient equidistribution of periodic nilsequences and applications} (2023). \href{https://arxiv.org/abs/2306.13820}{arXiv:2306.13820}.
\bibitem{LengCubic} J. Leng, \emph{Structured extensions of cubic measures}, manuscript (2024).
\bibitem{LengStructured} J. Leng, \emph{Structured extensions and multi-correlation sequences} (2025). \href{https://arxiv.org/abs/2504.07038v2}{arXiv:2504.07038v2}.
\bibitem{LSS} J. Leng, A. Sah and M. Sawhney, \emph{Quasipolynomial bounds on the inverse theorem for the Gowers $U^{s+1}[N]$-norm} (2024). \href{https://arxiv.org/abs/2402.17994}{arXiv:2402.17994}.
\bibitem{Loeb} P. A. Loeb, \emph{Conversion from nonstandard to standard measure spaces and applications in probability theory}, Trans. Amer. Math. Soc. \textbf{211} (1975), 113--122. \href{https://doi.org/10.1090/S0002-9947-1975-0390154-8}{Publisher's edition}.
\bibitem{M} F. Manners, \emph{Periodic nilsequences and inverse theorems on cyclic groups} (2014). \href{https://arxiv.org/abs/1404.7742}{arXiv:1404.7742}.
\bibitem{Milicevic} L. Mili\'cevi\'c, \emph{Inverse theorem for certain directional Gowers uniformity norms}, Publ. Inst. Math. (Beograd) (N.S.) \textbf{113} (2023), 1--56. \href{https://doi.org/10.2298/PIM2327001M}{Publisher's edition}.
\bibitem{PeluseSurvey} S. Peluse, \emph{Finite field models in arithmetic combinatorics---twenty years on}, in \emph{Surveys in Combinatorics 2024}, Cambridge University Press, 2024, 159--200. \href{https://doi.org/10.1017/9781009490559.007}{Publisher's edition}. \href{https://arxiv.org/abs/2312.08100}{arXiv:2312.08100}.
\bibitem{Reutenauer} C. Reutenauer, \emph{Free Lie Algebras}, London Mathematical Society Monographs, New Series 7, Oxford University Press, 1993. \href{https://academic.oup.com/book/53911}{Publisher's edition}.
\bibitem{TZ} T. Tao and T. Ziegler, \emph{Concatenation theorems for anti-Gowers-uniform functions and Host--Kra characteristic factors}, Discrete Anal. (2016), Paper No.~13. \href{https://arxiv.org/abs/1603.07815}{arXiv:1603.07815}.
\bibitem{unitary} \emph{A unitary reduction without a scalar weight}, private note, 14 November 2026.
\bibitem{Weibel} C. A. Weibel, \emph{An Introduction to Homological Algebra}, Cambridge Studies in Advanced Mathematics 38, Cambridge University Press, 1994. \href{https://doi.org/10.1017/CBO9781139644136}{Publisher's edition}.
\bibitem{Wrigley} N. Wrigley, \emph{On Green's Problem 55: a Gowers-type norm on $\F_p^n\times\F_p^n$}, preprint (2026). \href{https://hexagonmath.org/2611.00905v1}{Hexagon 2611.00905v1}.
\end{thebibliography}
\end{document}